\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.02in,top=.88in,bottom=.94in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype,mathtools,mathrsfs}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{arcink}{RGB}{20,79,110}
\definecolor{nodeink}{RGB}{135,65,29}
\definecolor{diagramgray}{RGB}{100,108,114}
\definecolor{diagramfaint}{RGB}{219,224,228}

\definecolor{navy}{RGB}{0,0,114}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,bookmarksnumbered=true,bookmarksdepth=3]{hyperref}
\hypersetup{pdftitle={A Cantor Family of Critical Heavy-Ball Tunings: Spectral Rigidity and the Quintic Dimension Law},pdfauthor={Peiyuan Ma},pdfsubject={Dimension dependence of the uniform convergence rate of the heavy-ball method}}
\newtheorem{mainthm}{Theorem}
\newtheorem{familythm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\newtheorem{theorem}[lemma]{Theorem}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathcal F_{\mu,L}}
\newcommand{\Sr}{\mathcal S_r}
\newcommand{\real}{\operatorname{Re}}
\newcommand{\imag}{\operatorname{Im}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\hH}{\widehat H}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\Rot}{\mathrm E}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Kamp}{93{,}526}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\DeclareMathOperator{\sinc}{sinc}

\begin{document}
\begin{center}
{\Large\bfseries A Cantor Family of Critical Heavy-Ball Tunings:\\[.18em]Spectral Rigidity and the Quintic Dimension Law\par}
\vspace{.35em}
{\normalsize Peiyuan Ma\par}
{\small School of Mathematics\\
East China University of Science and Technology, Shanghai, China\\
Corresponding author: \href{mailto:peiyuan0320@gmail.com}{\texttt{peiyuan0320@gmail.com}}\par}
\end{center}
\begin{abstract}
We construct a Cantor family of unit-step heavy-ball tunings for smooth strongly convex objectives. All quadratic modes are strictly Schur stable. The worst-case root rate across dimensions is one, yet convergence is uniformly geometric in each fixed dimension. At each tuning the rate gap in dimension $d$ has order $d^{-5}$ and the worst-case half-contraction time has order $d^5$. A rank bound on finite trajectories gives the upper bound on time. Rational rotation approximants yield matching infinite trajectories on static objectives. The distance to parameters admitting a cycle in dimension $d$ has order $d^{-5}$. Both convergence estimates persist in a smaller box of this order, even from rest. Decreasing the normalized height by $\delta$ gives a shortest period and a least cycle dimension of order $\delta^{-1/5}$ throughout a neighborhood of radius proportional to $\delta$. At each critical member a countably supported spectrum of positive mean satisfies all directed inequalities. No finite spectrum of positive mean does. At the golden member, a small symmetric contraction of the curvature interval makes the worst-case rate attainable in finite dimension. The least attaining dimension diverges as the contraction tends to zero.
\end{abstract}

\section{Critical convergence and the price of dimension}\label{sec:intro}
How long can a fixed two-step method take to reduce the norm of its state by half? We exhibit a family of heavy-ball tunings for which the answer grows as the fifth power of the dimension. The same exponent governs the distance to a cycle. Near the convergence threshold it also determines how many coordinates, and how many steps per period, a cycle requires.

Let $d\ge1$ be an integer, $0<\mu<L$, $\Delta=L-\mu$, and let $\F(\R^d)$ consist of differentiable $\mu$-strongly convex functions on $\R^d$ with $L$-Lipschitz gradient. Translate the minimizer to zero and normalize $f(0)=0$. With unit step size, the method queries the same objective at every iterate:
\begin{equation}\label{eq:hb}
 x_{k+1}=(1+\beta)x_k-\beta x_{k-1}-\nabla f(x_k),\qquad
 s_k=(x_k,x_{k-1}).
\end{equation}
Both initial positions are arbitrary. In the Euclidean product norm set $M_{0,d}=1$ and, for positive $N$, define
\begin{equation}\label{eq:rates}
 M_{N,d}=\sup_{\substack{f\in\F(\R^d),\,\nabla f(0)=0\\s_0\ne0}}
 \frac{\|s_N\|}{\|s_0\|},\quad
 M_N=\sup_{d\ge1}M_{N,d},\quad
 R_d=\lim_N M_{N,d}^{1/N},\quad R=\lim_N M_N^{1/N}.
\end{equation}
Restarting on the same objective gives submultiplicativity of both gain sequences. The uniform one-step Lipschitz bound makes their root limits finite and equal to the corresponding infima over $N\ge1$. The characteristic polynomial at scalar quadratic curvature $\ell$ is $D_\ell(z)=(z-1)(z-\beta)+\ell z$. Write $\rho_q$ for the largest root modulus over $\ell\in[\mu,L]$.

To describe critical spectra, put $\T=\{z\in\C:|z|=1\}$. For a Borel probability measure $\eta$ on $\T$ define
\begin{equation}\label{eq:rows}
 H=-D_L\overline{D_\mu},\qquad C_n(\eta)=\real\int_\T H(z)z^n\dd\eta(z),
 \qquad M_\eta=C_0(\eta).
\end{equation}
The directed interpolation inequalities are $C_n(\eta)\le M_\eta$ for all $n\in\Z$. The additional comparison with the minimizer is $M_\eta\ge0$.

\paragraph{A nonisolated critical family.}
Let $\tau_*=(3-\sqrt5)/2=[0;2,1,1,\ldots]$ and
\[
 \mathcal{C}_m=\{[0;2,\underbrace{1,\ldots,1}_{m},b_1,b_2,\ldots]:
                    b_i\in\{1,2\}\}.
\]
We use the term critical for the coexistence of a unit dimension-uniform root rate and strictly smaller fixed-dimensional rates. Unless we specify a start from rest, rates and half-times use arbitrary pairs and the complete state in~\eqref{eq:rates}.

\pdfbookmark[2]{Theorem A. Cantor family and matching quintic law}{FamilyLaw}
\begin{familythm}[Cantor family and matching quintic law]\label{th:cantor}
There exist an integer $m_*\ge1$ and a continuous injection
\[
 \Xi:\mathcal{C}_{m_*}\longrightarrow\R^3,\qquad
 \Xi(\tau)=(\beta_\tau,\mu_\tau,L_\tau)
\]
whose golden member $\Xi(\tau_*)$ is specified by~\eqref{eq:root} and~\eqref{eq:physical}.
For every fixed $\tau\in\mathcal{C}_{m_*}$, $0<\beta_\tau<1$, $0<\mu_\tau<L_\tau$ and $\rho_q<1$. There exists a Borel probability measure $\nu$ on $\T$, concentrated on a countable set, such that $M_\nu>0$ and $C_n(\nu)\le M_\nu$ for every $n\in\Z$. No finitely supported probability measure on $\T$ satisfies all these inequalities with positive mean.
For the corresponding class of static objectives and arbitrary complete initial states,
\[
 \sup_{N,d}M_{N,d}<\infty,\qquad R_d<1\ (1\le d<\infty),
 \qquad \sup_d R_d=R=1.
\]
With $Q_d=\min\{N\ge1:M_{N,d}<1/2\}$, there are constants $c_\tau,C_\tau>0$ such that, for all $d\ge1$,
\begin{align*}
 c_\tau(d+3)^5&\le Q_d\le C_\tau(d+3)^5,\\
 c_\tau(d+3)^{-5}&\le1-R_d\le C_\tau(d+3)^{-5}.
\end{align*}
In particular $D(\epsilon)=\min\{d\ge1:R_d\ge1-\epsilon\}
\asymp_\tau \epsilon^{-1/5}$ as $\epsilon\downarrow0$.
For every sufficiently large $d$ there exist a single centered static objective $f_d\in\F(\R^d)$, a nonzero complete initial state $s_0=(x_0,x_{-1})$ and a number $r_d\in(0,1)$ such that
\[
 \|s_i\|=r_d^i\|s_0\|\quad(i\ge0),\qquad 1-r_d\le C_\tau d^{-5}.
\]
The image of $\Xi$ is homeomorphic to the Cantor set; non-golden critical tunings accumulate at the golden member.
\end{familythm}

A common root in the rational box~\eqref{eq:root} defines the tuning. We continue the root and the strict inequalities in the relative topology of a bounded-type continued-fraction cylinder. This proves existence of the cylinder without giving its numerical depth. The constants in the dimension estimates are for a fixed member.

\paragraph{Why the exponent is five.}
For the upper bound on the half-time, we work with a finite prefix of the actual iteration whose terminal state has not contracted. A positive two-time average of its interpolation slacks gives an observation matrix at each anchor, an integer time index about which the observations are shifted. On a band of order $Q$ frequencies its complex rank is at most $2d$, yet the recovered reference diagonal has order $Q$ entries of size $Q^{-2}$ after averaging their common mass. For $Q$ a sufficiently large multiple of $d+3$, this leaves a trace-norm cost of order $Q^{-1}$ in the directions missed by the matrix. The recovery estimate matches that scale when $1/N\le\eta Q^{-5}$: after multiplication by $Q$, first widen the time-averaging window (the \emph{calendar}) by a fixed factor $A$, then make $\eta$ small with $A$ fixed. The rank test at each anchor precedes the final average. The resulting contraction is uniform over the objective class.

The reverse bound uses one objective and one complete initial state for the entire infinite orbit. A rational approximant $p/q$ on the correct side of the rotation displaces the contact edge by $\delta=|p/q-\tau|\asymp q^{-2}$. Its positive finite window fits inside the exact contact arc. For labels of size $S$ where leakage is possible, separation limits the number of affected terms to $O(1+S^2\delta)$, and the linear edge cost is $O(S\delta)$ per term before multiplying by the quartic lag weight. This gives $O(\delta/S^3+\delta^2/S)$ per dyadic shell, starting at $S\gtrsim q$, hence $O(q^{-5})$ in total. The decrease in radius absorbs that loss for every signed row. Finite positive Tur\'an polynomials provide the window~\cite{ivanov}; the bound on the signed rows and interpolation on one static objective give the matching rate.

\paragraph{Proof map.}
\begin{enumerate}
\setlength{\itemsep}{1pt}
\setlength{\parsep}{0pt}
\item \textbf{Exact tuning and criticality.} Sections~\ref{sec:construction} and~\ref{sec:state} give the golden root and the link between spectral inequalities and complete states. Section~\ref{sec:fixed} obtains the uniform peak and fixed-dimensional qualitative result.
\item \textbf{Uniform half-time upper bound.} Sections~\ref{sec:qhead}--\ref{sec:qrank} take an actual prefix through moving-node recovery to the per-anchor rank contradiction. Appendix~\ref{app:bank} gives the observation and calendar bounds; Appendix~\ref{app:bt} gives the bounded-type window and moving-node estimates.
\item \textbf{Matching static lower bound.} Appendix~\ref{app:qlower} constructs the rational window, verifies both signs at every lag and interpolates all dates on one objective.
\item \textbf{Nonisolated family.} Section~\ref{sec:cantor} continues the root and proves the physical injection; Appendix~\ref{app:cantorphysical} applies the two quantitative bounds to every fixed member.
\item \textbf{Perturbations and starts from rest.} Section~\ref{sec:discussion} gives the consequences for attainment, stability radii and cycles. Appendix~\ref{app:nearby} adapts the rank argument and the rational spectra to nearby parameters.
\end{enumerate}

\paragraph{The distinguished member.}
The golden member has stronger explicit information, including a dimension-independent numerical peak bound and rigidity of all finite feasible spectra. The next three theorems record these results in the same notation.

\pdfbookmark[2]{Theorem 1. Dimension separation}{T1}
\begin{mainthm}[Dimension separation]\label{th:main}
There is a triple $(\beta,\mu,L)$ for~\eqref{eq:hb} with $\rho_q<1$ and $R=1$. In every finite dimension $d\ge1$, the half-contraction time $Q_d=\min\{n\ge1:M_{n,d}<1/2\}$ is finite and
\begin{equation}\label{eq:main}
 M_{N,d}\le\Kamp\,2^{-\lfloor N/Q_d\rfloor}\quad(N\ge0),
 \qquad R_d\le 2^{-1/Q_d}<1 .
\end{equation}
For every $N\ge0$ there are a dimension $d\le N+2$, a static objective and an initial state for which $\|s_k\|=\|s_0\|>0$ for $0\le k\le N$.
\end{mainthm}

The triple specified by~\eqref{eq:root} and~\eqref{eq:physical} satisfies $.46268<\beta<.46272$, $.0122<\mu<.0125$ and $2.6061<L<2.6068$. Appendix~\ref{app:root} proves these bounds. The separation result uses the exact root. Every neighborhood of the resulting triple $(\beta,\mu,L)$ contains tunings with cycles by Corollary~\ref{cor:cycles}. Theorem~\ref{th:main} gives $R=1$ and $R_d<1$ for each finite $d$. The lower bound on $R_d$ in Theorem~\ref{th:quintic} then gives $\sup_d R_d=R=1$. The prefix dimension and objective can both depend on $N$. One infinite trajectory of constant norm will produce all these prefixes by restriction to their successive finite spans.

\pdfbookmark[2]{Theorem 2. Critical spectrum}{T2}
\begin{mainthm}[Critical spectrum]\label{th:spectrum}
At this tuning a countably atomic probability $\nu$ on $\T$ satisfies every directed inequality and $1.070<M_\nu<1.077$. Among all finitely supported probabilities on $\T$, with arbitrary real angles, the only one satisfying every directed inequality is $\delta_1$. Its mean is $-\mu L$. For every integer $d\ge1$ and every centered $f\in\F(\R^d)$, if a trajectory of~\eqref{eq:hb} satisfies $s_p=s_0$ for some integer $p\ge1$, then $s_i=0$ for all $i\ge0$.
\end{mainthm}

The obstruction acts on the frequencies themselves. A finite-dimensional nonlinear trajectory can have infinitely many frequencies. The proof of Theorem~\ref{th:main} must therefore also use the finite number of physical coordinates. In the other direction, increasingly many coordinates suffice to sustain a radius approaching one on a single objective for all time.

\pdfbookmark[2]{Theorem 3. Quintic dimension law}{T3}
\begin{mainthm}[Matching quintic dimension law]\label{th:quintic}
At the same exact tuning there are positive constants $c,C$, depending only on the tuning, such that for every $d\ge1$,
\[
 c(d+3)^5\le Q_d\le C(d+3)^5,\qquad
 c(d+3)^{-5}\le1-R_d\le C(d+3)^{-5}.
\]
Consequently, with $D(\epsilon)=\min\{d\ge1:R_d\ge1-\epsilon\}$,
\[
 D(\epsilon)=\Theta(\epsilon^{-1/5})\qquad(\epsilon\downarrow0).
\]
More strongly, for every sufficiently large $d$ there exist a single centered static objective $f_d\in\F(\R^d)$, a nonzero complete initial state $s_0$ and a number $r_d\in(0,1)$ such that
\[
 \|s_i\|=r_d^i\|s_0\|\quad(i\ge0),\qquad
 1-r_d\le C d^{-5}.
\]
The upper estimate on $Q_d$ is uniform over all objectives and complete initial states in dimension $d$.
\end{mainthm}

The rate and half-time bounds require different directions of proof. The upper bound on the half-time uses a finite prefix of the actual iteration. The lower bound uses the same objective and orbit at every horizon. The optimal multiplicative constants and the existence of a normalized limit remain open.

\paragraph{From an interpolation equality to a dimension bound.}
A probability on integer lags picks out the returns of an irrational rotation to a closed interval. Its weighted interpolation inequality has the opposite sign from every feasible directed inequality, so equality holds at every selected return. For a finite list of frequencies, analyticity on a torus extends these equalities to all odd lags. For a stationary trajectory with finite second moment the equalities determine a measure on the contact arcs of the multiplier. Each coordinate then has the same missing Fourier frequencies. In dimension $d$ the span of the coordinates has dimension at most $d$, which limits how often a function in that span can vanish on a whole interval. This is where physical dimension enters the proof.

\paragraph{Uniformity over objectives.}
To extract a stationary trajectory from a sequence of finite runs one must bound their intermediate states. Scherer's finite-horizon O'Shea--Zames--Falb constraints and amplitude estimates supply the multiplier background~\cite[(29), Theorem~11 and Corollary~12 in the preprint]{scherer}. Here the nonnegative Fourier weight $q=\real W_{\rm ca}$ in~\eqref{eq:q} vanishes on an arc. Each of two adjacent prefixes has a bounded weighted Fourier norm. Their difference is a single monomial, whose norm gives the terminal coefficient. The resulting bound on amplification is uniform in dimension. In a fixed dimension it yields compactness of the states, and local compactness of the normalized objectives gives one limiting objective for the stationary law.

\paragraph{Finite trajectories and cycles.}
Pasechnyuk-Vilensky and Takáč construct critical finite prefixes with dimension depending on the horizon~\cite[Appendix E.1]{pv2}. Their spectral closure theorem gives Hilbert trajectories and uses at most two real coordinates per atom. Appendix~\ref{app:criterion} adapts their finite-span argument~\cite[Remark~2.4 and Appendix~A]{pv1} to state-space realizations. At Polyak's tuning for $\kappa=9+4\sqrt5$, their uniform rate-one bound includes arbitrary initial states, and one three-dimensional objective admits a trajectory from rest approaching a three-cycle~\cite[Theorems~2.1--2.2 and Appendices~C.1 and~C.5]{pv2}. Badithela and Seiler give a scalar three-cycle at that Polyak tuning with an initial pair on the cycle~\cite[Section~III.B, Figs.~3--4]{bs19}. At our tuning every fixed dimension has a uniform strict rate. Goujaud, Taylor and Dieuleveut characterize the existence of a nonconstant $K$-periodic orbit by a linear program in nonnegative weights on roots-of-unity harmonics~\cite[Theorem~6.13 in the preprint]{gtd25}. Its least period need only divide $K$. Theorem~\ref{th:spectrum} allows arbitrary angles at any finite support size.

\paragraph{At and near the threshold.}
Every member lies on the convergence threshold and admits no nonconstant cycle, answering the question in~\cite[p.~16]{pv3}. At the golden member no finitely supported spectrum attains unit rate, even with arbitrary real angles. Section~\ref{sec:discussion} relates this obstruction to the questions in~\cite[Section~4]{pv2} and~\cite[Section~9]{pv1}. Corollary~\ref{cor:memory} answers a further question in the latter paper. Even at negative optimal exponents, the memory of the method alone cannot bound the dimension needed to attain the worst-case rate.

Theorem~\ref{th:radii} identifies the scale of perturbations for which the dimension law persists. A prefix of length $N$ can absorb a parameter error of order $1/N$. In the other direction the same rational spectrum that gives a slow trajectory can produce a cycle when the height drops by order $q^{-5}$. Corollary~\ref{cor:cycles} matches the period and dimension scales in a three-parameter neighborhood of this path. Corollary~\ref{cor:rest} shows how to start from rest while keeping more than half of the initial amplitude in the rotating coordinates.

\section{Two measures from one irrational window}\label{sec:construction}
The frequencies in the primal measure must be contact points of the dual symbol. We obtain a whole arc of contacts by prescribing the dual generating function there. The Fourier coefficients of a compactly supported positive definite function then serve twice. They place the primal atoms on that arc and specify which odd lag inequalities can be equalities.

\subsection{A kernel and an exact tuning}
Write $\Rot(v)=\exp(2\pi\ii v)$, $\tau=(3-\sqrt5)/2$, $J=[\tau,1-\tau]$, and $\|v\|_{\T}=\dist(v,\Z)$. For $m\ge1$ put $b_m=\lfloor m/\tau\rfloor$ and define
\begin{equation}\label{eq:product}
 Z=\{\pm b_m,\ \pm(b_m+1):m\ge1\},\quad S=\Z\setminus Z,\quad
 P(v)=\prod_{m\ge1}\left(1-\frac{v^2}{b_m^2}\right)
                  \left(1-\frac{v^2}{(b_m+1)^2}\right).
\end{equation}
Write $S^*=S\setminus\{0\}$ and $\{v\}=v-\lfloor v\rfloor$ for the fractional part of a real number $v$. Multiplying two consecutive integers straddling $m/\tau$ by $\tau$ locates their fractional parts on opposite sides of zero, each within $\tau$. Conversely, a nonzero integer in either open gap is one of those neighbors. Thus $k\in S^*$ exactly when $k\ne0$ and $\{k\tau\}\in J$, including $k=\pm1$. Write $b=1-2\tau$ for the length of $J$.

We use the periodic Turán kernel of Ivanov and Ivanov~\cite[Theorem 3, (15) and the product in Section~10]{ivanov}. In our normalization its even, continuous, nonnegative function $B$ has $B(0)=1$, is positive for $\|v\|_{\T}<\tau$, and vanishes on $J$. Its transform on the centered support interval is $G(s)=\alpha P(s)$ with $\alpha=G(0)>0$. At integer frequencies $G(j)>0$ precisely on $S$, and $B(v)=\sum_j G(j)\Rot(jv)$ with $\sum_jG(j)=1$. The admissible triangular kernel $(1-\|v\|_{\T}/\tau)_+$ in the extremal mean problem gives $\alpha\ge\tau$.

Use $z=\exp(\ii\pi u)$ on the upper semicircle. Set $x=\cos(\pi u)$, $s=\sin(\pi u)$, $e=a-d_0x^2$, $o=cx$, and $g=e+o$. We seek a heavy-ball symbol proportional to $\hH=g+\ii s$. The shape coefficient $d_0$ is independent of the spatial dimension $d$. On $J$, the trace $R_J$ is the lag generating function with its odd prefactor $z$ removed. We prescribe it to make the dual inequality an equality at both reflected arc points:
\begin{equation}\label{eq:trace}
 R_J(u)=z^{-1}\left(\frac{o}{e}-\ii\frac{e^2-o^2}{es}\right).
\end{equation}
Indeed $\real[\hH(1-zR_J)]=0$, including at the reflected point $1-u$. To take Fourier coefficients, extend this formula on $(1/4,3/4)$ with a smooth cutoff. Put
\begin{align*}
 y&=\min\{1,\max\{0,8(\min(u,1-u)-1/4)\}\},\\
 W(u)&=\sum_{j=45}^{89}\binom{89}{j}y^j(1-y)^{89-j}.
\end{align*}
Take $R_0=WR_J$ on that open interval (using the expression in~\eqref{eq:trace}), and zero elsewhere in one period. Since $\tau>3/8$, $W=1$ throughout $J$. The symmetry $R_0(1-u)=\overline{R_0(u)}$ makes its Fourier coefficients real. The corrected coefficient $l_k$ will be the weight of the directed lag $1+2k$. It is zero on the deleted frequency indices $Z$; the correction on $S$ restores the original contact trace on $J$, as shown below. Define
\begin{equation}\label{eq:green-coeff}
 r_n=\int_0^1R_0(u)\Rot(-nu)\dd u,\quad q_n=\frac{r_n}{P'(n)}\ (n\in Z),\quad
 l_k=\begin{cases}r_k-P(k)\displaystyle\sum_{n\in Z}\frac{q_n}{k-n},&k\in S,\\0,&k\in Z.\end{cases}
\end{equation}
We choose $(a,c,d_0)$ so that the leading tail cancels, the index zero carries no mass, and the remaining mass is one. More precisely, for $\xi=(a,c,d_0)$ let
\begin{gather}
 \xi_0=(.982999519082,.321811414668,1.327865594296),\qquad h_b=5\cdot10^{-7},\notag\\
 \sum_{n\in Z}q_n=0,\qquad l_0=0,\qquad \sum_{k\in\Z}l_k=1,\qquad
 \|\xi-\xi_0\|_\infty\le h_b\,.\label{eq:root}
\end{gather}
All terminating decimals in boxes and bounds denote rationals. Appendix~\ref{app:root} proves existence and uniqueness in this closed box by a contraction and bounds the infinite tails in~\eqref{eq:green-coeff}.

Choose the root $t\in(2.41397,2.41400)$ of $(t^2-1-2at)(1+2d_0t)=c^2t^2$. Set
\begin{align}
 K_0&=\sqrt{1+2d_0t},\quad m_0=ct/K_0,\quad \beta=(K_0-1)/(K_0+1),\notag\\
 \mu&=(1-\beta)(K_0-m_0-t),\qquad L=(1-\beta)(K_0-m_0+t)\,.\label{eq:physical}
\end{align}
The three strict Jury inequalities hold over the entire curvature interval (Appendix~\ref{app:root}). For $\ell=\mu,L$ respectively, $D_\ell(z)/z=(1-\beta)(K_0x-m_0\mp t+\ii s)$. Multiplication gives an exact identity on the unit circle,
\begin{equation}\label{eq:scale}
 H(z)=C_H\hH(z),\qquad C_H=2t(1-\beta)^2=4\beta/d_0>0\,.
\end{equation}
This step puts both measures back in the variables of the original recursion.

\subsection{A probability on directed lags}
Place weight $\lambda_{1+2k}=l_k$ on each odd lag and set $\lambda_{2k}=0$. Write $\phi(u)=\sum_k l_k\Rot(ku)$ and $\Phi(z)=\sum_n\lambda_nz^n=z\phi(u)$. The lag law has the following two properties:
\begin{align}
 &\lambda_{1+2k}>0\ \Longleftrightarrow\ k\in S^*,\qquad \sum_n n^2\lambda_n<\infty,\label{eq:law}\\
 &S_H(z):=\real[H(z)(1-\Phi(z))]\le0\quad(z\in\T),\qquad
 S_H(\ee^{\ii\pi u})=0\quad(u\in J).\label{eq:dual}
\end{align}
Here is the reason for the exact contact arc. For $\sigma\notin\Z$, the series $Y_\sigma(u)=\sum_{k\in S}P(k)\Rot(ku)/(k-\sigma)$ solves $(\partial_u-2\pi\ii\sigma)Y_\sigma=2\pi\ii B/\alpha$. Integrate the equation with its integrating factor from $u$ to $u+1$ for $u\in J$. Only the copy of the kernel centered at $1$ contributes. The transform of $B/\alpha$ on that translated support is $\Rot(-\sigma)P(\sigma)$. Periodicity yields
\begin{equation*}
 Y_\sigma(u)=\frac{2\pi\ii P(\sigma)\Rot(\sigma u)}{1-\Rot(\sigma)},\qquad
 Y_n(u)=-P'(n)\Rot(nu)\quad(n\in Z).
\end{equation*}
The second identity follows by taking the limit at a simple root. Substitution in~\eqref{eq:green-coeff} reproduces precisely the missing Fourier modes $r_n\Rot(nu)$ of $R_0$. Thus $\phi=R_J$ on $J$. Absolute summability follows from $\sum_k P(k)<\infty$, the simple integer spacing, and the bounds on $q_n$ in Appendix~\ref{app:root}.

The arc condition prescribes values of a complex function. Positivity of the lag coefficients and the sign off the arc are additional requirements. Appendix~\ref{app:sign} verifies~\eqref{eq:law} on a finite head and both infinite tails. A one-sided integral at each arc endpoint controls the sign where the gap tends to zero. Eight certified lower weights then bound the symbol over the two remaining closed bands. These estimates use~\eqref{eq:root} and preserve the term contributed by the cutoff $1-W$.

\subsection{A probability on frequencies}
Put $u_j=\{j\tau\}$, $z_j=\exp(\ii\pi u_j)$, $x_j=\cos(\pi u_j)$. For $j\in S^*$ define
\begin{equation}\label{eq:primal}
 b(x)=(1+c)x/(a-d_0x^2),\qquad p_j=G(j)(1-b(x_j)),\qquad
 \nu=\frac{1}{1-\alpha}\sum_{j\in S^*}p_j\delta_{z_j}\,.
\end{equation}
The band gives $|x_j|<.365$, $e>.80$ and $|b|<.61$. The points $j,-j$ have opposite cosines and equal $G$, so the unnormalized positive mass is $1-\alpha$. Use $\hH$ and these unnormalized weights for a moment. The two branches are related by $z_{-j}=-\overline z_j$. Pairing them in the real part gives the following odd and even coefficients, respectively:
\begin{align*}
 &\tfrac12 z\big[(1-b)(e+o+\ii s)-(1+b)(e-o-\ii s)\big]=z(-x+\ii s)=-1,\\
 &V(u)=\tfrac12\big[(1-b)(e+o+\ii s)+(1+b)(e-o-\ii s)\big]
       =e-ob-\ii bs .
\end{align*}
In particular $V(1-u)=\overline{V(u)}$. Write $\widetilde C_n=(1-\alpha)C_n(\nu)/C_H$. For every integer $k$ this yields
\begin{align}
 \widetilde C_{1+2k}&=\alpha-B(k\tau),\notag\\
 \widetilde C_{2k}&=Q(k\tau),\qquad Q(v)=\sum_{j\in S^*}G(j)V(u_j)\Rot(jv)\,.\label{eq:pairs}
\end{align}
Every $z_j$ is a contact point in~\eqref{eq:dual}, so $\widetilde C_0=\sum_n\lambda_n\widetilde C_n$. On the support of the lag law, $B(k\tau)=0$. Thus $Q(0)=\alpha$, and the nonnegativity of $B$ proves every odd row at once. The even rows require a different estimate. Appendix~\ref{app:even} proves $Q(0)>Q(v)$ for $0<\|v\|_{\T}\le1/2$ by bounding both signs of the sine contribution. Irrationality gives strictness at every nonzero even lag. The zero lag is equality by definition. Finally,
\begin{equation}\label{eq:mass}
 M_\nu=C_H\,\frac{\alpha}{1-\alpha}\in(1.070,1.077)
\end{equation}
by the integer-sample normalization in Appendix~\ref{app:even}. Conjugate symmetrization leaves every $C_n$ unchanged.

Let $\nu_0$ be the conjugate symmetrization of $\nu$ and put $M_0=C_0(\nu_0)$.
Its atoms, each of positive mass, are
\begin{equation}\label{eq:atoms}
 \exp(\ii\pi\{j\tau\})\quad\text{and its conjugate},\qquad j\in S^* .
\end{equation}
Write $\Gamma=\{z\in\T:z^2=\Rot(u),\,u\in J\}$ and $K=1-\Phi$.
The strict exterior bounds in Appendix~\ref{app:sign} and the exact contact
identity give the full zero set
\begin{equation}\label{eq:sign}
 \{z\in\T:\real(HK)=0\}=\{1\}\cup\Gamma,\qquad \real(HK)\le0 .
\end{equation}
On $\Gamma$, $|\cos\theta|<.365$ and $a-d_0\cos^2\theta>.80$;
hence $\real H>.68C_H$ by~\eqref{eq:scale}. At $1$ the mean contribution
has the opposite sign, $H(1)=-\mu L$.

\subsection{What the equalities force on a finite spectrum}\label{sec:rigidity}
The number of atoms will play no role. A finite sum of frequencies can be evaluated on a finite-dimensional torus, where a frequency identity that holds on an open set extends over its connected component. We record the elementary form needed here. The same implication follows from Lech's zero-set theorem for recurrence sequences~\cite{lech}.

\begin{lemma}[Return times to an interval]\label{lem:window}
Let $\omega$ be irrational, $U\subset\R/\Z$ a nonempty open interval, and $\theta_1,\ldots,\theta_s\in\T$. If $\real\sum_{j=1}^s h_j\theta_j^k=b$ for every $k\in\Z$ with $\{k\omega\}\in U$, then the identity holds for every $k\in\Z$.
\end{lemma}
\begin{proof}
Close the cyclic group generated by $(\Rot(\omega),\theta_1,\ldots,\theta_s)$ in $\T^{s+1}$. Its identity component is a torus of finite index, as follows from the integer character relations for a closed subgroup of a torus. The full group's projection on the first circle is onto. The identity component also projects onto that circle, since a trivial projection would give only finitely many projected points for the whole group. Hence each component meets the inverse image of $U$ in a nonempty relative open set. The powers of the generator are dense there. The real analytic function $\real\sum h_j t_j-b$ vanishes on that set, hence on the connected component. This covers every power.
\end{proof}

Alternatively, expand the real part into exponentials and their conjugates,
and include the constant term. Lech's lemma for two-sided exponential
polynomials over a field of characteristic zero~\cite[pp.~417--418]{lech}
writes the integer zero set as finitely many congruence classes and a finite
exceptional set. In each residue class modulo a common multiple of the
periods, the rotation by $\omega$ returns to $U$ infinitely often. Every
such class must therefore be in the zero set.

Let $\eta=\sum_{j=1}^s w_j\delta_{\zeta_j}$ with $w_j>0$ satisfy all the rows, allowing any angles. The full-circle sign and feasibility give
\begin{equation}\label{eq:slack}
 0\le\sum_n\lambda_n(M_\eta-C_n(\eta))
   =\int_\T S_H\dd\eta\le0\,.
\end{equation}
Every positive-weight row is an equality and every atom is a contact. Since $\lambda$ is supported on the odd integers, $\Phi(-1)=-1$. The strict Jury signs give $H(-1)<0$, excluding any mass at $-1$.

Apply Lemma~\ref{lem:window} with $\omega=\tau$, $U=(\tau,1-\tau)$, $\theta_j=\zeta_j^2$ and $h_j=w_j H(\zeta_j)\zeta_j$. Equation~\eqref{eq:law} makes $C_{1+2k}(\eta)=M_\eta$ on the prescribed return times. The lemma therefore gives equality on all odd rows. Ces\`aro averaging these rows kills each frequency for which $\zeta_j^2\ne1$. Only the possible atom at $1$ remains, so
\begin{equation}\label{eq:onlyone}
 M_\eta=H(1)\eta\{1\}=-\mu L\,\eta\{1\}\le0\,.
\end{equation}
To include the case $M_\eta=0$ and identify the measure, close the group generated by $(\zeta_1,\ldots,\zeta_s)$. The continuous function $M_\eta-\real\sum_j w_jH(\zeta_j)t_j$ is nonnegative there by density. Nontrivial coordinate characters have zero Haar mean. Its Haar integral is thus zero by~\eqref{eq:onlyone}, forcing the function to vanish everywhere. This gives equality on the even rows as well. For the conjugate symmetrization $\eta_s$ all complex moments $\int H(z)z^n\dd\eta_s$ are real, hence equal to $M_\eta$. Fourier uniqueness for finite complex measures gives $H\eta_s=M_\eta\delta_1$. Strict Schur stability makes $H$ nonzero on $\T$, and positivity of the original weights now forces $\eta=\delta_1$. Conversely $\delta_1$ gives equality on every row. Its strictly negative mean violates the minimizer test.

\paragraph{Periodic trajectories.}
Suppose a trajectory has period $P_0$. Set $\Delta=L-\mu$, $h=f-\mu\|\cdot\|^2/2$, $p_k=\nabla h(x_k)$ and $v_k=x_k-p_k/\Delta$. Smooth convexity gives $v_k\in\partial\varphi(p_k)$ for the convex function $\varphi=h^*-\|\cdot\|^2/(2\Delta)$, and $0\in\partial\varphi(0)$. Summing the subgradient inequalities over time modulo $P_0$ cancels all potential differences. Thus $\sum_k\langle v_k,p_k-p_{k+n}\rangle\ge0$ for every signed $n$, and comparison with zero gives $\sum_k\langle v_k,p_k\rangle\ge0$. In the periodic discrete Fourier transform with modes $\zeta^k$, the recursion reads
\begin{equation*}
 x_\zeta=-\frac{\zeta}{D_\mu(\zeta)}p_\zeta,\qquad
 v_\zeta=-\frac{D_L(\zeta)}{\Delta D_\mu(\zeta)}p_\zeta,\qquad \zeta^{P_0}=1\,.
\end{equation*}
If some $p_\zeta\ne0$, Parseval gives a probability on these roots proportional to $\|p_\zeta\|^2/|D_\mu(\zeta)|^2$. The summed comparisons are exactly $M_\eta\ge0$ and $M_\eta-C_{-n}(\eta)\ge0$, up to a common positive factor. The finite-spectrum conclusion rules it out. If $p\equiv0$, the Schur recurrence $D_\mu$ admits only the zero periodic solution.

Together with~\eqref{eq:mass}, these conclusions prove Theorem~\ref{th:spectrum}.

\section{From spectra to trajectories and rates}\label{sec:state}
We now connect circle probabilities with the uniform rate of an algorithm. A feasible spectral measure gives a trajectory by static interpolation. A strict combination of interpolation inequalities controls every initial memory through the free response of the state matrix. These two directions use different parts of the realization.

Let $m\ge1$ be fixed. Take real matrices $A,B,C$ of sizes $m\times m,m\times1,1\times m$ acting coordinatewise on $(\R^d)^m$. Consider
\begin{equation}\label{eq:model}
 s_{k+1}=As_k-B\nabla f(y_k),\qquad y_k=Cs_k\,.
\end{equation}
Use the Euclidean product norm on all $m$ state components, any initial state, and the dimension-uniform rate in~\eqref{eq:rates}. The centered model has $\nabla f(0)=0$. A general minimizer $x_\star$ can be translated to zero by subtracting $e_\star\otimes x_\star$ from the state if $Ae_\star=e_\star$ and $Ce_\star=1$. With $A_\mu=A-\mu BC$, the $\mu$-quadratic gives $R\ge\rho(A_\mu)$. At a radius $r>\rho(A_\mu)$ set $z=rw$, $w\in\T$ and
\begin{equation}\label{eq:transfers}
 X(z)=-(zI-A_\mu)^{-1}B,\qquad Y(z)=CX(z),\qquad T(z)=Y(z)-1/\Delta\,.
\end{equation}

A finite directed cycle $c$ has vertices in $\{0,1,\ldots\}\cup\{\star\}$, where $\star$ denotes the minimizer. Sum the following contributions over its edges to obtain the Laurent polynomial $K_c$:
\begin{equation}\label{eq:edges}
 i\to j:\ r^{2i}-r^{i+j}w^{j-i},\qquad i\to\star:\ r^{2i},\qquad
 \star\to j:\ 0\,.
\end{equation}
Set $Q_c(w)=\real[\overline{T(rw)}K_c(w)]$. Let $\Sr$ consist of the conjugate-symmetric circle probabilities $\sigma$ with $\int Q_c\dd\sigma\ge0$ for every $c$. At $r=1$ the ordinary cycles vanish at $w=1$. The cycle through $0,\star,0$ still tests $\real T(1)$ there.

\begin{theorem}[Strict full-state threshold]\label{thm:A}
For~\eqref{eq:model} and each $r>\rho(A_\mu)$ the following are equivalent:
\begin{enumerate}
\item $R<r$.
\item $\Sr$ is empty.
\item For finitely many cycles $c_j$ and some $\lambda_j\ge0$, $\varepsilon>0$, one has
\begin{equation*}\sum_j\lambda_jQ_{c_j}(w)\le-\varepsilon \qquad(w\in\T).\end{equation*}
\end{enumerate}
If $\Sr$ is nonempty, one static objective on a real Hilbert space admits a trajectory with $\|s_N\|=r^N\|s_0\|>0$ at every horizon. For each $N$ a static Euclidean instance of dimension at most $m+N$ realizes that prefix.
\end{theorem}

Theorem~4.7 of~\cite{pv1} already treats arbitrary fixed-degree latent-polynomial recurrences $y=u(E)w$, $\nabla f(y)=v(E)w$, with the shift $E$, $\deg u<\deg v$, $u(1)=1$, $v(1)=0$, and unrestricted initial memory. It includes common polynomial factors. Its part~(c) uses the quadratic radius at the midpoint curvature as a baseline. In a companion realization, if $\rho(A_\mu)<r$ lies at or below that midpoint radius, continuity of $\rho(A-\ell BC)$ supplies an intermediate curvature with an eigenvalue of modulus $r$. Its eigenvector has nonzero query (otherwise it would be a mode of $A_\mu$), hence a nonzero residual gradient and a feasible single realified frequency. Above the midpoint baseline the strict conclusion is already present in that theorem. The proof in Appendix~\ref{app:criterion} supplies the cycle multiplier for arbitrary matrices and retains the complete initial-state response. For example, an autonomous coordinate $v^+=av$ that neither drives nor sees the query leaves $Y$ unchanged while contributing $|a|$ to the full-state baseline.

\subsection{The class rate at the constructed tuning}\label{sec:rate}
The frequency measure lives in the physical coordinates of the characteristic polynomials. To interpolate a trajectory we need its residual-gradient amplitudes. At the unit radius the change of coordinates is multiplication by a strictly positive density.

\begin{prop}[Unit-radius reweighting]\label{prop:bridge}
For the heavy-ball method with $D_\mu$ strictly Schur and a symmetric circle probability $\eta$, let
\begin{equation}\label{eq:bridge}
 Z_\mu=\int_\T|D_\mu|^2\dd\eta,\qquad \dd\sigma=|D_\mu|^2\dd\eta/Z_\mu\,.
\end{equation}
Then $\sigma\in\mathcal S_1$ if and only if $M_\eta\ge0$ and $C_n(\eta)\le M_\eta$ for all $n\in\Z$. The map is bijective on symmetric probabilities and preserves supports.
\end{prop}
\begin{proof}
In~\eqref{eq:model} take the companion matrix with top row $(1+\beta,-\beta)$, $B=(1,0)^\top$, $C=(1,0)$. Directly $Y=-z/D_\mu$, $T=-D_L/(\Delta D_\mu)$, and $H=\Delta|D_\mu|^2T$ on $\T$. The inverse of~\eqref{eq:bridge} multiplies by $|D_\mu|^{-2}$ and normalizes. An ordinary edge $i\to j$ has integral $(M_\eta-C_{i-j}(\eta))/(\Delta Z_\mu)$. An edge into $\star$ has integral $M_\eta/(\Delta Z_\mu)$ and one out of $\star$ contributes zero. Adding edges proves cycle feasibility under the stated inequalities.

Conversely, the cycle $\star\to0\to\star$ forces $M_\eta\ge0$. For a signed $n\ne0$ take the cycle through $\star,i,i-n,\ldots,i-kn,\star$, choosing $i$ so that all time indices are nonnegative. Its integral times $\Delta Z_\mu$ is $k(M_\eta-C_n(\eta))+M_\eta$. Let $k\to\infty$ to recover this single directed row. Both directions follow with the same argument.
\end{proof}

\begin{prop}[Constant-norm prefixes and the radial upper bound]\label{prop:allrate}
At the tuning~\eqref{eq:root}--\eqref{eq:physical}, one static Hilbert-space objective has a nonzero orbit of constant full-state norm. Each $N$-step prefix has a Euclidean realization in dimension at most $N+2$. At each fixed $r>1$ a finite strict cycle certificate exists, and $R=1$.
\end{prop}
\begin{proof}
The exact root and the Jury margins give $\rho_q<1$. Symmetrize the probability in~\eqref{eq:primal} and apply Proposition~\ref{prop:bridge}. Its positive mean gives compatible minimizer data, and all its directed rows hold. Theorem~\ref{thm:A} at $r=1$ now gives a single static Hilbert trajectory of constant nonzero state norm. Its restriction to the span of $x_{-1},x_0$ and the first $N$ gradients gives, for each $N$, a dimension $1\le d\le N+2$ with $M_{N,d}\ge1$. Thus $M_N\ge1$ for every $N$, and $R\ge1$.

For the opposite inequality retain the very same $D_L,D_\mu$ and put $F_{\rm tr}=D_L/D_\mu$. Both $F_{\rm tr}$ and its inverse are analytic on the closed exterior of the unit disk, including infinity, where they equal one. By~\eqref{eq:dual} the probability $\lambda$ satisfies $\real[F_{\rm tr}(1-\Phi)]\ge0$ on the circle, and~\eqref{eq:law} gives its second moment. The radial construction of Appendix~\ref{app:radial} turns this boundary sign into a finite nonnegative combination of cycle tests with a strictly negative symbol at every fixed $r>1$. Stability ensures $r>\rho(A_\mu)$. Theorem~\ref{thm:A} therefore gives $R<r$ for each such $r$. Letting $r$ decrease to one proves the upper bound.
\end{proof}

\begin{cor}[A fixed atom budget near the unit rate]\label{cor:budget}
Fix the tuning~\eqref{eq:root}--\eqref{eq:physical}. For every $K\ge1$ there exists $\epsilon_K>0$ such that, for all $1-\epsilon_K<r\le1$, $\Sr$ is nonempty and contains no probability supported on at most $K$ points.
\end{cor}
\begin{proof}
Restrict to $r>\rho(A_\mu)$. Nonemptiness follows from Theorem~\ref{thm:A} and $R=1$. Otherwise, along radii tending to one there would be feasible probabilities with at most $K$ atoms. Pad with zero weights and pass to a subsequence in the product of $K$ circles and the closed simplex. Its limit is symmetric and supported on at most $K$ points. Each fixed $Q_c$ is jointly continuous in radius and angle near one, so the same limit satisfies every cycle at one. Applying the inverse in~\eqref{eq:bridge} contradicts Theorem~\ref{th:spectrum}.
\end{proof}
Here the tuning is fixed while the test radius varies. The conclusion concerns the size of spectral witnesses. The finite-horizon restrictions in the lower bound allow the objective and dimension to depend on the horizon.

\section{Uniform geometric convergence in fixed dimension}\label{sec:fixed}
A bounded transient across all dimensions lets us pass to one limiting
objective in a prescribed dimension. We first bound the last state of every
true prefix, and then classify the stationary laws that a failure of decay
would produce.
\subsection{The direction of the lag factorization}
Let $F_{\rm tr}=D_L/D_\mu$, so $H=-|D_\mu|^2 F_{\rm tr}$ on the circle.
The ladder decomposition~\eqref{eq:wh}, proved in Appendix~\ref{app:radial},
writes $K=c_0(1-A_{\rm lad}(z))(1-B_{\rm lad}(z^{-1}))$. Both factors use nonnegative
subprobability coefficients on the positive integers with finite first
moment, and at least one has total mass one. Here $B_{\rm lad}(z)$ denotes the
descending ladder generating function. The sign of the signed drift
selects the factor whose inverse acts causally on a prefix.
The signed first moment of this particular lag law satisfies $-.309152<m_1:=\sum_n n\lambda_n<-.307439$ (Appendix~\ref{app:arith}). Differentiating \eqref{eq:wh} along the circle at one and canceling the angular factor $\ii$ gives
\[
 -m_1=c_0\{-A_{\rm lad}'(1)(1-B_{\rm lad}(1))+(1-A_{\rm lad}(1))B_{\rm lad}'(1)\}.
\]
The positive left side forces $g:=1-A_{\rm lad}(1)>0$, and hence $B_{\rm lad}(1)=1$ and $c_0g B_{\rm lad}'(1)=|m_1|$. This selects the causal orientation of the finite-prefix multiplier.

\subsection{A bound from two adjacent prefixes}\label{sec:prefix}
Subtract the lower quadratic from the objective. For $h=f-\mu\norm{\cdot}^2/2$ set
\begin{equation}\label{eq:graph}
 p_i=\nabla h(x_i),\qquad v_i=x_i-p_i/\Delta,\qquad
 \varphi=h^*-\norm{\cdot}^2/(2\Delta).
\end{equation}
The quadratic shift leaves $h$ convex with $\Delta$-Lipschitz gradient~\cite[Theorem~3]{thg}. Convex conjugacy~\cite[Theorem~2]{thg} makes $h^*$ $1/\Delta$-strongly convex on its domain, so $\varphi$ is proper closed convex. The corresponding finite interpolation criterion is \cite[Theorem~4]{thg}. Conjugacy gives $v_i\in\partial\varphi(p_i)$. Adjoin the minimizer $(p_\star,v_\star)=(0,0)$, where $\varphi(0)=0$. In particular every sampled potential is finite, with $0\le\varphi(p_i)\le\ip{v_i}{p_i}$.

\begin{lemma}[Directed truncation]\label{lem:hard}
On times $0,\ldots,T$ let $\mathsf S$ be the lower shift with zero fill, $L_A=I-A_{\rm lad}(\mathsf S)$ and $L_B=I-B_{\rm lad}(\mathsf S)$. For every trajectory of \eqref{eq:hb} and every $T\ge0$,
\begin{equation}\label{eq:hard}
 \sum_{i=0}^T\ip{(L_Bv)_i}{(L_Ap)_i}\ge0 .
\end{equation}
\end{lemma}
\begin{proof}
Let $a_j$ and $b_j$ be the coefficients of $z^j$ in $A_{\rm lad}(z)$ and $B_{\rm lad}(z)$, respectively, in~\eqref{eq:wh}. Index the rows of $D=L_B^\top L_A$ by observations $v_i$ and its columns by $p_j$. Extend $a_j,b_j$ by zero at nonpositive indices. For $i\ne j$ the two linear terms of $D_{ij}$ are $-a_{i-j}-b_{j-i}$. The product contributes $\sum_{\max(i,j)<k\le T}b_{k-i}a_{k-j}$. Adding the two linear terms to the sum extended through infinity gives the coefficient of $z^{i-j}$ in $K/c_0$. Consequently
\[
 D_{ij}=-\lambda_{i-j}/c_0-\sum_{k>T}b_{k-i}a_{k-j}\le0 .
\]
At the left boundary, put $u_i=(L_A\mathbf1)_i=1-\sum_{j=1}^i a_j$. The $u_i$ are nonnegative and nonincreasing. Thus each row sum
\[
 (D\mathbf1)_i=u_i-\sum_{j=1}^{T-i} b_j u_{i+j}\ge0 .
\]
Interchanging $A_{\rm lad},B_{\rm lad}$ gives $(D^\top\mathbf1)_i\ge0$ by the same formula with their coefficients exchanged.

Place weight $-D_{ij}$ on the edge $i\to j$ for $i\ne j$. Add an edge $i\to\star$ of weight $(D\mathbf1)_i$ and an edge $\star\to i$ of weight $(D^\top\mathbf1)_i$. At $i$ the total outgoing and incoming weights both equal $D_{ii}$. At $\star$ the two totals both equal $\mathbf1^\top D\mathbf1$. Multiply
\[
 \ip{v_i}{p_i-p_j}\ge\varphi(p_i)-\varphi(p_j)
\]
by the weight on each edge, including those incident to $\star$. Every potential cancels by balance. On the left the minimizer data vanish, leaving $\sum_{i,j}D_{ij}\ip{v_i}{p_j}$, which is the left side of \eqref{eq:hard}.
\end{proof}

To use the same inequality when the terminal time varies, view $\mathsf S$ also as the causal delay on one-sided sequences. Its restrictions agree through the last time in each prefix. The free response retains both initial positions. Write
\[
 A_\mu=\begin{pmatrix}1+\beta-\mu&-\beta\\1&0\end{pmatrix},
 \quad b_s=(1,0)^\top,\quad c_s=(1,0),\qquad y^0_k=c_sA_\mu^ks_0 .
\]
All matrices act identically on each spatial coordinate. The recursion
$s_{k+1}=A_\mu s_k-b_s p_k$ gives the forced transfer $-z/D_\mu(z)$ from $p$ to $x$. Because $D_L=D_\mu+\Delta z$, the causal identity is $v=y^0-F_{\rm tr}p/\Delta$, with a rational transfer written for its convolution operator. Define
\[
 w=L_Ap,\qquad e=L_By^0,\qquad
 W_{\rm ca}(z)=F_{\rm tr}(z)\frac{1-B_{\rm lad}(z^{-1})}{1-A_{\rm lad}(z^{-1})}.
\]
The Neumann series for $L_A^{-1}$ has absolute coefficient sum $1/g$. Strict Schur stability and \eqref{eq:wh} now give a real, causal, absolutely summable impulse response for $W_{\rm ca}$ and $L_Bv=e-W_{\rm ca}w/\Delta$. On the circle,
\begin{equation}\label{eq:q}
 q=\real W_{\rm ca}=\frac{\real(F_{\rm tr}K)}{c_0|1-A_{\rm lad}(z^{-1})|^2}\ge0,\qquad
 \int_\T q\dd m=1 ,
\end{equation}
where $m$ is normalized Haar measure. The constant coefficient is $W_{\rm ca}(\infty)=1$, proving the normalization. On the interior of $\Gamma$ the weight vanishes.

\begin{proposition}[Endpoint of a prefix]\label{prop:end}
For every $T\ge0$ one has
\[
 \max_{0\le t\le T}\norm{w_t}\le4\Delta\norm e_{\ell^1}.
\]
\end{proposition}
\begin{proof}
For $t\ge0$ let $P_t(z)=\sum_{k=0}^tw_k z^{-k}$, $E_t=\int q\norm{P_t}^2\dd m$, and set $P_{-1}=0$, $E_{-1}=0$. Extend the input through time $t$ by zeros. Causality preserves its output up to $t$, and in the inner product all later inputs vanish. Parseval and Lemma~\ref{lem:hard} on this particular prefix give
\begin{equation}\label{eq:supply}
 E_t=\sum_{k=0}^t\ip{(W_{\rm ca}w)_k}{w_k}
 \le\Delta\sum_{k=0}^t\ip{e_k}{w_k}.
\end{equation}
The real part in Parseval produces $q$. The truncated input is a polynomial even if the full trajectory has no known summability.

By \eqref{eq:q}, the squared norm of $P_t-P_{t-1}=w_t z^{-t}$ in $L^2(q\,dm)$ is exactly $\norm{w_t}^2$. The triangle inequality yields
\begin{equation}\label{eq:adj}
 \norm{w_t}\le \sqrt{E_t}+\sqrt{E_{t-1}} .
\end{equation}
Fix $T$ and put $X_T=\max_{0\le k\le T}\norm{w_k}$. Applying \eqref{eq:supply} for each $0\le t\le T$ bounds each energy by $\Delta\norm e_{\ell^1} X_T$. Taking the maximum in \eqref{eq:adj} gives $X_T\le2\sqrt{\Delta\norm e_{\ell^1}X_T}$ and the assertion, including $X_T=0$.
\end{proof}

The estimate controls each of two polynomials because each is a prefix of the same static trajectory. A single weighted quadratic form with symbol $q$ has no positive uniform lower bound for its symbol on the circle. The proof uses only the norm of the monomial separating the two polynomials.

\begin{proposition}[Uniform transient]\label{prop:peak}
For all $d\ge1$ and $N\ge0$, $M_{N,d}\le\Kamp$.
\end{proposition}
\begin{proof}
Recovering $p=L_A^{-1}w$ costs at most $g^{-1}$ in the supremum norm on every prefix. Let $G_*=\sum_{k\ge0}\norm{A_\mu^kb_s}$ and $J_*=\sup_{k\ge0}\norm{A_\mu^k}$. Variation of constants on the original state equation yields
\[
 \norm{s_N}\le J_*\norm{s_0}+G_*\,4\Delta\norm e_{\ell^1}/g .
\]
Schur stability makes $G_*,J_*$ finite, and $y^0$ is absolutely summable with norm bounded by a constant times $\norm{s_0}$. To retain the numerical bound we use $B_{\rm lad}(1)=1$, which extracts a first difference from $e$. Appendix~\ref{app:arith} gives $J_*<241$, $G_*<164$, $g>.158$ and $\norm e_{\ell^1}\le1.95(4.42)\norm{s_0}$. Substitution gives the rational bound $4617841261/49375<\Kamp$.
\end{proof}

\subsection{From bounded amplification to contraction}\label{sec:compact}
To pass from a bound to decay, fix the dimension. A trajectory that starts at unit norm and ends away from zero cannot pass close to zero on the way, since restarting there would contradict the bound on amplification. This observation allows a compactness argument over both the objectives and the trajectories.

\begin{theorem}[Stationary exclusion]\label{th:stationary}
For the tuning~\eqref{eq:root}--\eqref{eq:physical}, a fixed finite $d$, and any $f\in\F(\R^d)$ centered at zero, the only invariant probability for the full-state map in \eqref{eq:hb} with finite second moment is $\delta_{(0,0)}$.
\end{theorem}
Section~\ref{sec:stat} proves this statement directly from the circle data. The second moment makes both coordinates and the gradient square integrable. Finite dimension will bound the number of independent functions that can vanish on a critical interval.

\begin{proof}[Proof of Theorem~\ref{th:main}]
Write $F_f$ for the state map in \eqref{eq:hb} and take $K_*=\Kamp$. For $a>0$ put $f_a(x)=a^{-2}f(ax)$. It lies in the same class and $F_{f_a}(s)=a^{-1}F_f(as)$. If $M_{N,d}$ fails to tend to zero, there are $N_j\to\infty$, scaled objectives $f_j$ and unit initial states with $\norm{s_{j,N_j}}\ge\varepsilon>0$. Restarting on $f_j$ bounds the final norm by $K_*\norm{s_{j,k}}$. Applying Proposition~\ref{prop:peak} from the initial state as well gives
\begin{equation}\label{eq:annulus}
 \varepsilon/K_*\le\norm{s_{j,k}}\le K_* \qquad(0\le k\le N_j).
\end{equation}

The centered gradients are uniformly Lipschitz and bounded on each ball. Arzelà--Ascoli and a diagonal subsequence give local uniform convergence to a vector field. The line-segment integration formula for $f_j(y)-f_j(x)$ passes to the limit, giving a differentiable function $f$ with that gradient and $f(0)=0$. The strong convexity inequality and Lipschitz bound pass to the limit as well. Hence $F_{f_j}\to F_f$ uniformly on compact sets. The same argument gives compactness of the objective class in the metrizable topology of locally uniform gradient convergence.

On the compact annulus \eqref{eq:annulus} the empirical laws
$\eta_j=N_j^{-1}\sum_{k=0}^{N_j-1}\delta_{s_{j,k}}$ have a weakly convergent subsequence. For any bounded continuous $\phi$,
\[
 \int(\phi\circ F_{f_j}-\phi)\dd\eta_j
   =\frac{\phi(s_{j,N_j})-\phi(s_{j,0})}{N_j}\longrightarrow0.
\]
The maps take the annulus into a common compact ball, where $\phi$ is uniformly continuous. Thus the weak limit is invariant for the one limiting objective $f$. It has finite second moment and gives full mass to \eqref{eq:annulus}, contradicting Theorem~\ref{th:stationary}. This proves $M_{N,d}\to0$.

The first $Q_d$ with $M_{Q_d,d}<1/2$ therefore exists. Write $N=lQ_d+j$, $0\le j<Q_d$. Then $M_{N,d}\le M_{Q_d,d}^{\,l}M_{j,d}\le2^{-l}K_*$. Taking $N$th roots gives the fixed-dimensional rate. The equal-norm prefixes from Section~\ref{sec:rate} give $\sup_d M_{N,d}\ge1$ at each horizon, while Proposition~\ref{prop:peak} bounds this supremum by $K_*$. Taking roots gives $R=1$ by this second route. The strict quadratic margin is proved in Appendix~\ref{app:root}, and Proposition~\ref{prop:allrate} gives the constant-norm realization through the entire prefix.
\end{proof}

If $n\le d-2$, append independent $\mu$-quadratic coordinates initialized at zero to the Euclidean prefix of Section~\ref{sec:rate}. This gives $M_{n,d}\ge1$ for every such $n$, whence $Q_d\ge d-1$ for $d\ge3$. The bound on $Q_d$ alone compares finite horizons and does not determine $\sup_d R_d$. The fixed-instance construction in Appendix~\ref{app:qlower} gives $\sup_d R_d=R=1$, despite $R_d<1$ at every fixed $d$.

\subsection{Why an invariant law must sit at the minimizer}\label{sec:stat}
A stationary trajectory supplies all the directed spectral inequalities. Equality on the return times of an irrational rotation determines its spectrum, including the frequencies missing from each coordinate. In fixed dimension the coordinates span a finite-dimensional space of functions with those missing frequencies. This forces more equalities than the determined spectrum can satisfy.

\subsubsection{The spectrum of a stationary trajectory}
Suppose Theorem~\ref{th:stationary} fails. Ergodic decomposition gives a nontrivial ergodic invariant probability $\rho$ with finite second moment, since the integral of the conditional second moments is finite and the complement of the zero state has positive mass. Since $\beta>0$, $F_f$ has a continuous inverse, obtained by solving for the previous position. The shift $U\xi=\xi\circ F_f$ on complex $L^2(\rho)$ is unitary. For the first and second position coordinates $x,x_-$ one has $Ux_-=x$ and $Ux=(1+\beta-\mu)x-\beta x_--p$. Thus
\begin{equation}\label{eq:op}
 D_\mu(U)x=-Up,\qquad x=-U D_\mu(U)^{-1}p,\qquad
 v=-\frac{D_L(U)}{\Delta D_\mu(U)}p .
\end{equation}
All these coordinates are in $L^2$ by the moment assumption and the gradient bound. Since $D_\mu$ has no unit-circle zero, $p=0$ would give $x=x_-=0$ almost surely. Write $\sigma$ for the sum of the scalar spectral measures of the coordinates of $p$, so $\sigma\ne0$. Define
\begin{equation}\label{eq:spec}
 Z_p=\int |D_\mu|^{-2}\dd\sigma>0,\qquad
 \dd\eta=Z_p^{-1}|D_\mu|^{-2}\dd\sigma .
\end{equation}
The real coordinates and real shift give conjugate symmetry. With the first slot of the complex inner product conjugated, the spectral theorem gives
\begin{equation}\label{eq:orientation}
 \real\ip{v}{U^n p}_{L^2}=(Z_p/\Delta)\real\int\overline H z^n\dd\eta
                         =(Z_p/\Delta)C_{-n}(\eta).
\end{equation}
For $\psi=\varphi(p)$ the bounds after \eqref{eq:graph} give $\psi\in L^1$. The subgradient inequality between the present state and its $n$th iterate reads $\psi\circ F_f^n-\psi\ge\ip{v}{U^np-p}$ pointwise. Its integral, and the inequality $\ip{v}{p}\ge0$, make $\eta$ feasible. Integrating \eqref{eq:sign} yields
\begin{equation}\label{eq:equality}
 0\le\sum_n\lambda_n(M_\eta-C_n(\eta))
   =\int\real(HK)\dd\eta\le0.
\end{equation}
Consequently $\eta$ is supported on $\{1\}\cup\Gamma$, and $C_{1+2k}(\eta)=M_\eta$ for \emph{every} $k\in S^*$. We next identify the distribution on $\Gamma$.

\begin{lemma}[Uniqueness on the closed window]\label{lem:jensen}
A finite complex measure $\xi$ supported on $J$ whose moments $\int\ee^{2\pi\ii ku}\dd\xi(u)$ vanish for $k\in S^*$ is zero.
\end{lemma}
\begin{proof}
Translate $J$ to $[-b/2,b/2]$. The Fourier transform $G(s)=\int\ee^{2\pi\ii su}\dd\xi_{\rm tr}(u)$ is entire with $|G(s)|\le\norm{\xi}_{\rm TV}\exp(\pi b|\imag s|)$ and the same integer zeros. If it is nonzero, choose a real center $v\in(-1/2,1/2)$ with $G(v)\ne0$. Jensen's formula and the circle average of $|\sin\theta|$ bound the sum of $\log_+(R/|k-v|)$ over the prescribed zeros by $2bR+O(1)$, where $\log_+x=\max(0,\log x)$.

We count the zeros to logarithmic accuracy. In a symmetric set of nonzero integers, replacing $v$ by zero changes the sum by $O(1)$. Indeed each interior pair $\pm k$ changes it by $O_v(k^{-2})$, and at the cutoff only boundedly many terms of size $O_v(1/R)$ change status. Stirling's formula gives $2R-\log R+O(1)$ for all nonzero integers. Put $q_0=1/\tau$. The pairs $b_j,b_j+1$ in~\eqref{eq:product} are disjoint since $q_0>2$. Counting initially a double zero at $q_0j$ and its negative gives $4\tau R-2\log R+O(1)$. Moving them to their actual integer positions changes this count by
\[
 -2\sum_{1\le j\le R/q_0}\log\frac{b_j(b_j+1)}{(q_0j)^2}+O(1)
 =-\frac{2}{q_0}\sum_{1\le j\le R/q_0}\frac{1-2\{q_0j\}}{j}+O(1).
\]
Taylor remainders sum absolutely. Irrational equidistribution gives partial sums $o(m)$ through $m$ of $1-2\{q_0j\}$, so summation by parts gives $o(\log R)$ for the weighted sum. Subtracting the count of $Z$ leaves $2bR+\log R+o(\log R)$ on $S^*$. The linear terms agree with Jensen's bound; the positive logarithmic excess is what gives the contradiction. Hence $G$ vanishes identically, and uniqueness of integer Fourier coefficients gives $\xi=0$.
\end{proof}

Let $t_0=\eta\{1\}$ and $\eta'=\eta-t_0\delta_1$. Since $H(1)<0$ and $M_\eta\ge0$, $t_0<1$. The removed atom contributes the same number to every row. For the map $z\mapsto z^2=\ee^{2\pi\ii u}$, consider the complex pushforward of $Hz\,\eta'$ onto $J$. Its $k$th positive-sign moment is $\int Hz^{1+2k}\dd\eta'$, real by symmetry and equal to $C_0(\eta')$ for $k\in S^*$. The corresponding pushforward for $\nu_0$ has moments $M_0$ there, by \eqref{eq:equality} applied to $\nu_0$. Lemma~\ref{lem:jensen} shows that the first pushforward equals $C_0(\eta')/M_0$ times the second.

This fold retains both real branch measures. Write $z=\ee^{\ii\pi u}$, $x=\cos(\pi u)$, and $s=\sin(\pi u)>0$ on $J$. If $\alpha_+,\alpha_-$ denote branch measures above $z^2$ at $z,-z$, divide the folded complex measure by $zC_H$. Its real and imaginary parts are, by~\eqref{eq:scale},
\[
 g(x)\alpha_+-g(-x)\alpha_-,\qquad s(\alpha_++\alpha_-).
\]
The determinant is $2s(a-d_0x^2)>0$ on the closed interval, so multiplication by the continuous inverse recovers both measures. Taking total masses now yields
\begin{equation}\label{eq:class}
 \eta=t_0\delta_1+(1-t_0)\nu_0,\qquad t_0<1.
\end{equation}

This classification used only conjugate symmetry, all the directed rows and the minimizer comparison. Every symmetric feasible probability consequently has this form, with $t_0H(1)+(1-t_0)M_0\ge0$.

\subsubsection{Rotation coordinates and a window of zero slack}
Set $\gamma=\exp(\ii\pi\tau)$. Each atom $z_j$ in \eqref{eq:atoms} equals $\gamma^j(-1)^{\lfloor j\tau\rfloor}$. By \eqref{eq:spec} and \eqref{eq:class} every such atom has positive mass in $\sigma$, so occurs in at least one coordinate of $p$. In particular $j=1,4$ give the eigenvalues $\gamma,-\gamma^4$. In an ergodic system the modulus of an eigenfunction is constant, and any two eigenfunctions at the same eigenvalue are proportional (divide after normalizing the modulus). Choose an eigenfunction $E$ of modulus one at $\gamma$. Dividing one at $-\gamma^4$ by $E^4$ gives an eigenfunction $D$ at $-1$, which can be rescaled so $D^2=1$. The joint law of $(E,D)$ is invariant under $(z,e)\mapsto(\gamma z,-e)$, whose even powers are dense on the first circle. Translation invariance extends by continuity to the closed group, giving Haar law on the product.

All coordinates of $p$ are sums in $L^2$ of spectral projections on the atoms in \eqref{eq:class}. The eigenspaces there are one-dimensional and spanned by $E^j D^\ell$, $\ell\in\{0,1\}$. Formula \eqref{eq:op} and $x_-=U^{-1}x$ express the whole state in these coordinates. Conversely $(E,D)$ are measurable functions of the state. Thus we may use the Haar coordinates $(t,e)$, with $E=\exp(2\pi\ii t)$, in which one step is $(t,e)\mapsto(t+\tau/2,-e)$. The eigenvalues $\gamma^j(-1)^\ell$ are distinct for distinct $(j,\ell)$ by irrationality. On each branch $e$, every component of $p_e(t)$ and $v_e(t)$ has zero Fourier coefficient at each $j\in Z$ because neither character with that $j$ occurs in their spectral measures.

For two opposite branches define the subgradient slack
\[
 B_e(t,s)=\psi_{-e}(s)-\psi_e(t)
        -\ip{v_e(t)}{p_{-e}(s)-p_e(t)} .
\]
Use representatives satisfying the graph relation at every point of a common full-measure set. Then each comparison of two such points is nonnegative. For odd $n=-(1+2k)$, $k\in S^*$, its mean at displacement $n\tau/2$ is zero by \eqref{eq:orientation} and \eqref{eq:equality}. This mean averages two nonnegative branch integrals. The displacements with $\{k\tau\}\in(\tau,1-\tau)$ are dense in $I_{\rm sh}=-\tau/2-(\tau,1-\tau)$ modulo one. For each $e$, $u\mapsto\int B_e(t,t+u)\dd t$ is continuous. Only a correlation of $L^2$ functions depends on $u$, and translations are strongly continuous there. Both integrals therefore vanish throughout $I_{\rm sh}$. Nonnegativity and Fubini imply
\begin{equation}\label{eq:window}
 B_e(t,s)=0\quad\text{for a.e. }s\in t+I_{\rm sh},\quad\text{for a.e. }t.
\end{equation}

\subsubsection{Finite dimension extends the equalities}
The interval in \eqref{eq:window} has length $b$. Finite dimension will make the restriction map on the branch-coordinate span injective on all but finitely many such windows. A nonzero function with the branch Fourier gaps can vanish on an interval of at most this length. We need to control how many starting points attain that length in one finite-dimensional space.

\begin{lemma}[Critical zero intervals]\label{lem:gaps}
Suppose $V$ is a finite-dimensional subspace of $L^2(\R/\Z)$ and every member has vanishing Fourier coefficients on $Z$. Only finitely many $u$ admit a nonzero $w\in V$ vanishing almost everywhere on $(u,u+b)$.
\end{lemma}
\begin{proof}
No nonzero such $w$ vanishes on a longer open interval. Otherwise its essential support fits, after translation, in an interval of length $a'<2\tau$. Its entire Fourier transform is bounded by $\norm{w}_1\exp(\pi a'|\imag z|)$. Jensen at a real point where it is nonzero gives a bound $2a'R+O(1)$. The number of prescribed zeros in a radius $r$ about that point is $4\tau r+O(1)$ by the disjoint integer pairs in \eqref{eq:product}. Integrating this count against $\dd r/r$ from a fixed positive radius gives $4\tau R+O(\log R)$, a contradiction.

Within any interval of starting points shorter than $b$ lift finitely many exceptional starts $u_1<\cdots<u_m$ to the line, with witnesses $w_i$. On $(u_1+b,u_2+b)$ all $w_i$ with $i\ge2$ vanish almost everywhere, since $u_m<u_1+b$. The first witness cannot vanish there also, by the longer-interval exclusion. A linear dependence must therefore have first coefficient zero. Induction eliminates the remaining coefficients, since the last witness is nonzero. They are linearly independent, so $m\le\dim V$. A finite cover gives the assertion.
\end{proof}

Fix $e$ and take $V=\operatorname{span}_{\R}\{1,(p_{-e})_1,\ldots,(p_{-e})_d\}$. Differences of the sections $B_e(t,\cdot)$ lie in $V$ because the common $\psi_{-e}$ cancels. At any nonexceptional start the restriction of $V$ to some compact subinterval of the open window is injective. Indeed the kernels on an increasing exhaustion by compact intervals are decreasing finite-dimensional spaces with zero intersection. Nearby windows contain this same compact subinterval. For any two good phases there, \eqref{eq:window} makes the restriction of the difference zero. Injectivity gives equality of the sections as measurable functions on the whole circle. Consequently $B_e(t,\cdot)-\psi_{-e}$ is locally almost everywhere constant as a $V$-valued function of $t$, off a finite set of translated exceptional starts. A countable cover by overlapping intervals gives constancy almost everywhere on each connected component.

Write $E_{-e}$ for the linear span of the essential range of $p_{-e}-\int p_{-e}$. For $\xi\in E_{-e}$ the map $\xi\mapsto[\ip{\xi}{p_{-e}}]\in V/\R$ is injective since a constant pairing makes $\xi$ orthogonal to the centered essential range. Modulo constants the section just obtained is $-[\ip{v_e(t)}{p_{-e}}]$. Therefore the orthogonal projection of $v_e(t)$ onto $E_{-e}$ is a step function with finitely many jumps. It inherits every Fourier gap in $Z$.

Such a step function must be constant. For each coordinate its distributional derivative has finitely many atoms, so its integer Fourier coefficients are a finite exponential sum $Q(j)=\sum_{l=1}^m c_l\exp(-2\pi\ii jt_l)$. They vanish on $Z$. In particular $Q(j)=0$ whenever $j>0$ and $\{j\tau\}>1-\tau$. Indeed an integer $\ell$ lies strictly between $j\tau$ and $(j+1)\tau$, giving $j=b_\ell$. Close the cyclic subgroup generated by $(\ee^{2\pi\ii\tau},\ee^{-2\pi\ii t_1},\ldots,\ee^{-2\pi\ii t_m})$ in the finite product torus. Its positive powers are dense (compactness gives positive powers tending to the identity). Its identity component is a torus of finite index and projects onto the first circle, since the full projection is dense and closed and finitely many points cannot cover a circle. Every component thus meets the inverse image of the open return interval. The linear combination of coordinate characters defining $Q$ vanishes on that relatively open set by density. Real analyticity on the component extends zero to the entire component. Hence $Q(j)=0$ for every integer. Fourier uniqueness annihilates the derivative and proves the asserted constancy.

It follows that $\int\ip{v_e(t)}{p_{-e}(t+u)}\dd t$ is independent of $u$. Indeed, subtract the mean of $p_{-e}$, project $v_e$ onto $E_{-e}$ in the remaining term, and integrate against the resulting constant vector. The centered integral vanishes. Both branches have this property, so all odd lags have the same expected slack. One is zero, hence all are zero. By \eqref{eq:orientation}, $C_{1+2k}(\eta)=M_\eta$ for all $k$. Ces\`aro averaging over $k$ kills $z^{1+2k}$ except where $z^2=1$, by dominated convergence. Only $1$ carries mass there, by \eqref{eq:class}. The mean would have to equal $t_0H(1)$, whereas \eqref{eq:class} gives
\[
 M_\eta=t_0H(1)+(1-t_0)M_0>t_0H(1).
\]
This contradiction proves Theorem~\ref{th:stationary}. The argument applies to $C^{1,1}$ objectives, including those whose gradient has no derivative at the minimizer.

\section{Quantitative estimates at the critical tuning}\label{sec:quintic}
\subsection{Inputs and conventions}\label{sec:qinputs}
To prove Theorem~\ref{th:quintic}, we need a quantitative version of the obstruction in Section~\ref{sec:stat}. A finite prefix yields an approximate diagonal matrix. Its diagonal entries come from the irrational rotation, while its rank is limited by the position dimension. The proof bounds the error in trace norm to compare these two pieces of information. We work first at the exact root~\eqref{eq:root} with the physical parameters~\eqref{eq:physical}. The two measures and the uniform gain bound come from Sections~\ref{sec:construction} and~\ref{sec:fixed}. Write $e(t)=\Rot(t)$ and $u_n=\{n\tau\}$, with $\mathcal K=S^*$ and $\mathcal Z=Z$. For any real $v$, the centered representative is $\operatorname{center}(v)=v-\lfloor v+1/2\rfloor\in[-1/2,1/2)$. On the folded circle, $I=[-\tau,\tau]$ and $J=[\tau,1-\tau]$; set $b=1-2\tau$. The product used in recovery is $\mathscr S(z)=z^2P(z)$. In the physical symbol put $E=a-d_0x^2$, $O=cx$, $y=\sin(\pi u)$, $x=\cos(\pi u)$, and $z=\ee^{\ii\pi u}$, and write $b_X(x)=b(x)$ from~\eqref{eq:primal}. Appendix~\ref{app:bank} supplies the supporting product, positivity, slope, and residue estimates.

The constants may depend on the exact tuning and the fixed kernel orders, but are independent of dimension, horizon, anchor, and frequency scale. Fix the orders and $M/T$ before choosing $A=T/Q$. Dependence on a fixed $A$ is indicated explicitly, for example by $C_A$; the constants used to choose $A$ are uniform in $A$. A restart in an upper estimate uses a tail of the same orbit, and each witness uses one static objective at every date.

The observation matrix $\mathcal A_{\rm obs}$ and reference diagonal $\mathcal D_{\rm ref}$ are compared in~\eqref{eq:q62}. Section~\ref{sec:qrank} uses their pointwise comparison before averaging. The notation below also applies to the supporting arguments in Appendices~\ref{app:bank}--\ref{app:cantorphysical}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.66\textwidth}@{}}
\toprule
Symbol & Role \\
\midrule
$F_{\rm tr}$, $A_{\rm lad},B_{\rm lad}$ & Transfer $D_L/D_\mu$ and the two ladder factors. The Tur\'an kernel is $B$ (or $B_\tau$). \\
$T$, $T_{\rm B}$ & Calendar scale, with $A=T/Q$; Bernstein polynomial of Appendix~\ref{app:sign}. \\
$Q_d$, $Q$ & Complete-state half-time; frequency scale for the rank test. \\
$F_{\rm G}$, $F_{\rm raw}$, $F_\tau$ & Golden window ($F_{\rm G}(1/2)=1$); bounded-type window in product normalization; its normalization at $1/2$. \\
$F_{q,\mathrm{rat}}$, $F_j(n)$ & Finite rational window; observed two-time Fourier coefficient. The signed spectral row is $F_l^{\rm row}$. \\
$\mathcal R_j$, $R_0$ & Contact-window Fourier integral; cutoff used to construct the tuning. \\
$O_*$, $O_{\rm raw}$ & Odd primitives for the golden and product-normalized windows. The physical symbol uses $O=cx$. \\
$D_{\rm G}$, $m_{\rm bank}$, $m_*$ & Golden window normalization; positive calendar-mass bound; depth of the Cantor cylinder. \\
$J_{\rm pre}$, $J_{\rm nar}$ & Rational preconditioner matrix; interior phase interval for the bounded-type rank test. \\
\bottomrule
\end{tabular}
\end{center}

For clarity, collect the estimates from the preceding analysis and their quantitative forms used below:
\begin{itemize}
\item \textbf{Physical tuning.} The common root, strict Schur stability over \([\mu,L]\), and original physical identity \(H=C_H(E+O+\ii  y)\), \(C_H=4\beta/d_0>0\) on the upper semicircle. In particular the original parameter enclosures are \(.46268<\beta<.46272,\ .0122<\mu<.0125,\ 2.6061<L<2.6068\).
\item \textbf{Dual estimates.} \(l_k>0\) precisely on \(\mathcal{K}\), \(l_k\asymp (1+|k|)^{-4}\) there, total mass one, and strict negative first signed lag moment. \(\mathcal{D}=-\real[H(1-\Phi)]\ge0\), with zero set exactly \(\{1\}\cup\Gamma\), \(\Gamma=\{z:z^2=e(u),u\in J\}\). Moreover \(H(1)=-\mu L\), \(\real H>c\) and \(-\real(Hz)>c\) on \(\Gamma\). The near-edge Volterra identity in Appendix~\ref{app:sign} yields \(\mathcal{D}(z)\ge c\,{\rm dist}(u,J)^3\) in a fixed small folded neighborhood, and the quadratic synchronous bound \(\mathcal{D}(z)\ge c|z-1|^2\) near 1. For the cubic bound use the positive integrand coefficient in Appendix~\ref{app:sign}, where the cutoff is one near either edge, and the linear edge estimate for $B$ in Appendix~\ref{app:bank:green}. Near $1$ the Bernstein bound of Appendix~\ref{app:sign} gives
\[
 -\widehat S\ge U-\rho\sqrt{\bar g^2+1-x^2}
 =\frac{(1-x)T_{\rm B}}{U+\rho\sqrt{\bar g^2+1-x^2}},
\]
with a positive lower bound on $T_{\rm B}$ and a bounded positive denominator. Since $1-x=|z-1|^2/2$, this gives the required quadratic defect by~\eqref{eq:scale}. 
\item \textbf{Uniform gain.} \(M_{N,d}\le K_*=\Kamp\) for every \(N,d\), by Proposition~\ref{prop:peak}. Only finiteness of this uniform cap is used.
\item \textbf{Continuous even-row analytic and directed certificate (only for the lower construction).} Put \(b_X(x)=(1+c)x/(a-d_0x^2)\), \(V(u)=E-O b_X-\ii  b_X y=A(u)+\ii  I_1(u)\). The continuous even-row estimate gives, with \(G(k)=\alpha P(k)=C_{\rm G} F_{\rm G}(u_k)/k^2\) for \(k\ne0\) and \(C_{\rm G}=\alpha/D_{\rm G}\),
\end{itemize}
\[
\begin{aligned}
 &\mathcal{Q}(v)=\sum_{k\ne0}G(k)V(u_k)e(kv),\\
 &\quad 
 \mathcal{Q}(0)-\mathcal{Q}(v)\ge c_e\|v\|_{\mathbb T},\\
 &\quad 
 \pi^2\!\int F_{\rm G} A-2\pi\left|\sum_{k\ge1}F_{\rm G}(u_k)I_1(u_k)/k\right|>1/10.
\end{aligned}
\]
Here $\mathcal Q$ is the even symbol $Q(v)$ in~\eqref{eq:pairs}; the new letter distinguishes it from the frequency scale used below. The continuous-phase estimate of Appendix~\ref{app:even} is needed only on the lower side.

For the quartic lag tail, the expansion \(k^2l_k/P(k)=-\sum n q_n+O(1/|k|)\) follows by cancellation of \(\sum q_n\) and absolute high moments. Appendix~\ref{app:sign} establishes the strictly negative tail moment and positivity. For the finite arithmetic checks see \nolinkurl{anc/m1/ancillary/README.md} and the scripts \nolinkurl{local_lag_sign_exact.js} and \nolinkurl{local_drift_exact.js} in \nolinkurl{anc/certificates/} (Section~\ref{sec:discussion}).

For the reference probability \(\nu_0\) from~\eqref{eq:primal} and~\eqref{eq:atoms}, take the positive masses \(G(k)(1-b_X(\cos\pi u_k))/(1-\alpha)\) at \(\ee^{\ii \pi u_k}\), \(k\in\mathcal{K}\), and symmetrize under complex conjugation. At reflected labels the identity
\[
 \tfrac12 z[(1-b_X)(E+O+\ii  y)-(1+b_X)(E-O-\ii  y)]=-1
\]
implies \(C_{1+2k}(\nu_0)=C_0(\nu_0)-c_B B(k\tau)\) where \(C_l(\sigma)=\real\int H(z)z^l\,d\sigma(z)\), and \(c_B=C_H/(1-\alpha)>0\). Indeed the equality at the contact points and the lag law give \(C_0(\nu_0)=c_B\alpha>0\). The complex pushforward of \(Hz\,d\nu_0\) by \(z^2=e(u)\) is exactly \(-c_B\alpha\sum_{k\in\mathcal{K}}P(k)\delta_{u_k}\). This uses only the odd-row reference identity, not the continuous even-row certificate.

\subsection{A positive average of observations from a finite prefix}\label{sec:qhead}

For $N\ge2$, suppose a trajectory has \(\|s_0\|=1,\ \|s_N\|\ge1/3\). Applying the peak bound to each tail gives \(1/(3K_*)\le\|s_i\|\le K_*\) for \(0\le i\le N\). Let \(h=f-\mu\|\cdot\|^2/2\), \(p_i=\nabla h(x_i)\), \(v_i=x_i-p_i/\Delta\), \(\psi_i=(h^*-\|\cdot\|^2/(2\Delta))(p_i)\). The convex shifted conjugate supplies every directed inequality
\[
 b_{ij}=\psi_j-\psi_i+v_i\cdot(p_i-p_j)\ge0,\qquad
 0\le\psi_i\le v_i\cdot p_i .
\]
The data are uniformly bounded. The observed dates are the $N$ gradient-query times $0,\ldots,N-1$. For $j\in\Z$, write $[j]$ for the unique integer in this range congruent to $j$ modulo $N$. Circular subscripts reuse these observations; the orbit need not be periodic.

Write \(\varepsilon=1/N\). The estimates in Appendices~\ref{app:bank:head}--\ref{app:bank:mass} give the following bounds for \(T\ge Q\), \(M/T\) a sufficiently large fixed ratio, and \(\varepsilon\le Q^{-5}\). Write $\sinc(t)=\sin(\pi t)/(\pi t)$, with $\sinc(0)=1$. Let $\omega_l$ be the normalized nonnegative $\sinc^{2s}(l/M)$ weights and $K_T$ the strictly positive averaged Fej\'er-power kernel of fixed order. At each integer anchor \(k\in\{0,\ldots,N-1\}\), form
\[
\begin{aligned}
 &\mathcal{B}_0(t,u)=\sum_{l,l'\in\mathbb Z}\omega_l\omega_{l'}K_T(t-l\tau)K_T(u-l'\tau)b_{[k+2l+1],[k+2l']},\\
 &\quad 
 \mathcal{B}=(\mathcal{B}_0+\mathcal{B}_0^{\mathsf T})/2.
\end{aligned}
\]
Let \(b(t,v)=\mathcal{B}(t,t+v)\), \(h_j(v)=\int b(t,v)e(-jt)dt\), \(F_j(n)=\int h_j(v)e(-nv)dv\), \(g=h_0,\ m=\int g,\ w=\int_J g\). Write \(\mathbb E\) for the uniform average over these anchors. With \(H_b\le C T\) the true phase bandwidth, set \(w_n=(V_n,P_n^{\rm obs})\), where \(V_n,P_n^{\rm obs}\) are the Fourier coefficients of the two vector observations. These average $v_{[k+2l+1]}$ and $p_{[k+2l]}$ with weights $\omega_l K_T(t-l\tau)$, which sum to one by Appendix~\ref{app:bank:calendar}. The coefficients vanish outside the bandwidth. For \(n,m'=j-n\ne0\),
\begin{equation}\label{eq:q31}
\begin{aligned}
 &F_j(n)=-\tfrac12(V_{m'}\cdot P_n^{\rm obs}+V_n\cdot P_{m'}^{\rm obs}),\\
 &\quad 
 |F_j(n)|\le\|w_n\|\|w_{m'}\|,\\
 &\quad 
 h_j(-v)=e(-jv)h_j(v),\quad F_j(n)=F_j(j-n).
\end{aligned}
\end{equation}
Here the dot is the bilinear extension of the real physical inner product. Set \(\gamma_n={\rm dist}(u_n,\{0\}\cup J)\) for \(n\in\mathcal{Z}\) and \(h_n={\rm dist}(u_n,\partial J)\) for \(n\in\mathcal{K}\). The actual estimates are
\begin{equation}\label{eq:q32}
\begin{aligned}
 &\sum_{n\ne0}\|w_n\|^2=Y^2\le C,\\
 &\quad 
 \mathbb E\sum_{n\in\mathcal{Z}}\gamma_n^3\|w_n\|^2\le C\varepsilon,\\
 &\quad 
 \mathbb E X_R^2\le C\varepsilon(1+R)^3,\\
 &\quad  X_R^2=\sum_{n\in\mathcal{Z},|n|\le R}\|w_n\|^2,\ X=X_{H_b},
\end{aligned}
\end{equation}
\begin{equation}\label{eq:q33}
\begin{aligned}
 &\mathbb E\|w_n\|^2\le C[R^{-2}+\varepsilon^{2/5}+\varepsilon R^3(1+h_n\log(\ee +Rh_n))]\\
 &\quad (n\in\mathcal{K}\setminus\{\pm1\},\ R\le|n|<2R),
\end{aligned}
\end{equation}
\begin{equation}\label{eq:q34}
\begin{aligned}
 &\mathbb E Y_{\rm hi}^2\le C_A/Q,\\
 &\quad 
 Y_{\rm hi}^2=\sum_{|n|>Q/8}\|w_n\|^2,\quad T=AQ,\quad A\ge1.
\end{aligned}
\end{equation}
Finally, with \(\Gamma_0=T^{-2}+\varepsilon^{2/5}+\varepsilon T^3+\varepsilon^{2/3}T\),
\[
\begin{aligned}
 &\mathbb E m\ge m_{\rm bank}-CM^2\varepsilon,\quad \mathbb E w\le C\Gamma_0,\\
 &\quad 
 |\partial_v b|\le CT b,\quad
 \mathbb E g(v)=\sum_{n\in\mathbb Z}a^{\rm cal}_n\nu_T(v-u_n),
\end{aligned}
\]
\begin{equation}\label{eq:q35}
\begin{aligned}
 &a^{\rm cal}_n\ge0,\quad \nu_T(v)\le CT(1+T\|v\|)^{-p_0},\ p_0\ge6,\\
 &\quad 
 \sum_{n\in\mathcal{K}}a^{\rm cal}_n\le C\varepsilon M^3,\\
 &\quad 
 \sum_{n\notin\mathcal{K}}a^{\rm cal}_n(1+T\,{\rm dist}(u_n,J))^{-3}\le C\Gamma_0.
\end{aligned}
\end{equation}
In~\eqref{eq:q35}, $C$ is independent of $A$; in~\eqref{eq:q34}, $C_A$ may depend on fixed $A$. The final estimate counts the weighted aliases over all integer labels, including both signs. The integrated contact-mass estimate is a separate bound.

Choose \(E_Q=\mathcal{K}\cap[Q/2,Q]\), so \(cQ\le |E_Q|\le CQ\) for sufficiently large \(Q\), and select \(Q\) a sufficiently large fixed multiple of \(d+3\) so that \(|E_Q|\ge4d\). Define
\[
 \mathcal A_{\rm obs}=[F_{q-p}(q)]_{p,q\in E_Q},\qquad
 \mathcal D_{\rm ref}={\rm diag}_{q\in E_Q}((m-w)P(q)).
\]
By~\eqref{eq:q31}, $\operatorname{rank}_{\mathbb C}\mathcal A_{\rm obs}\le2d$ at each anchor. We apply this bound at that anchor before averaging. The reference diagonal $\mathcal D_{\rm ref}$ is positive semidefinite because $m-w\ge0$.

For a scalar sequence \(z_j\), write \(\mathscr T(z)=[z_{q-p}]\). Fourier integration against diagonal unitary phases gives
\begin{equation}\label{eq:q36}
\begin{aligned}
 &\|\mathscr T(z)\|_*\le |E_Q|\|\sum_j z_j e(jt)\|_1\le CQ\|z\|_2,\\
 &\quad 
 \|\mathscr T(z)\|_{\rm Schur,1}\le\|z\|_2.
\end{aligned}
\end{equation}
The second norm is the operator norm of entrywise multiplication acting on nuclear norm. Smooth phase cutoffs of width \(h\) have Fourier \(\ell^1\) norm \(O(1)\). Removing the diagonal costs at most two, and row/column factors cost their sup norms. If \(n\) and \(m'\) are restricted independently and the weight \(a_n\) is bounded, \eqref{eq:q31}, Parseval and Cauchy--Schwarz yield
\begin{equation}\label{eq:q37}
 \|\mathscr T(\sum_n a_n F_j(n))\|_*\le CQ\|a\|_\infty
 \left(\sum_{n\ {\rm allowed}}\|w_n\|^2\right)^{1/2}
 \left(\sum_{m'\ {\rm allowed}}\|w_{m'}\|^2\right)^{1/2}.    
\end{equation}
The zero coordinate is excluded only in such true-vector convolutions; its analytic double pole is retained next.

\subsection{Exact moving-node recovery}\label{sec:qrecovery}

The recovery samples move with the signed difference scale. Figure~\ref{fig:folded-window} illustrates the geometry for the narrow bounded-type window used in Appendix~\ref{app:bt:returns}; the same two-edge calculation will be used below at the golden seed.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, font=\small, line cap=round, line join=round,
  indicator/.style={line width=1.15pt, diagramgray, -{Latex[length=2mm]}},
  guide/.style={line width=1.1pt, diagramgray, dash pattern=on 2pt off 2pt}]
\path[use as bounding box] (-.15,-.10) rectangle (15.40,4.37);
\node[anchor=west,font=\small\bfseries] at (0,4.08) {(a) Folded circle};
\node[anchor=west,font=\small\bfseries] at (6.55,4.08) {(b) Opposite edges, positive sign};
\draw[line width=1.1pt,diagramfaint] (5.95,.13) -- (5.95,4.19);
\coordinate (O) at (2.72,1.93);
\draw[diagramgray,line width=1.1pt] (O) circle[radius=1.42];
\draw[arcink,line width=1.5pt] ([shift={(47.5:1.42)}]O) arc[start angle=47.5,end angle=132.5,radius=1.42];
\draw[nodeink,line width=1.4pt,dash pattern=on 2.8pt off 1.6pt] ([shift={(76:1.55)}]O) arc[start angle=76,end angle=104,radius=1.55];
\foreach \a in {13,154,184,207,232,251,283,319,344}
 {\draw[nodeink,line width=1.1pt,fill=white] ([shift={(\a:1.42)}]O) circle[radius=1.65pt];}
\node[anchor=south,font=\small] at (2.72,3.55) {$J_{\mathrm{nar}}$};
\node[anchor=west,arcink] at (4.05,3.49) {$J$};
\draw[indicator,arcink] (4.02,3.44) -- ([shift={(59:1.46)}]O);
\node[anchor=west] at (3.40,.58) {$\Rot(u_n),\ n\in\mathcal Z$};
\draw[indicator] (3.65,.81) -- ([shift={(319:1.40)}]O);
\node[anchor=east] at (1.62,2.77) {$-\tau$};
\node[anchor=west] at (3.76,2.78) {$+\tau$};
\node[anchor=north] at (2.72,.38) {$0$};
\fill (O) ++(270:1.42) circle[radius=1.35pt];
\node[anchor=center,diagramgray] at (2.72,1.91) {$u\mapsto\Rot(u)$};

\draw[diagramgray,line width=1.1pt] (6.95,2.88) -- (14.65,2.88);
\draw[arcink,line width=1.7pt] (10.0,2.88) -- (14.65,2.88);
\draw[diagramgray,line width=1.1pt] (6.95,1.25) -- (14.65,1.25);
\draw[arcink,line width=1.7pt] (6.95,1.25) -- (10.0,1.25);
\draw[guide] (10,3.30) -- (10,2.58);
\draw[guide] (10,1.65) -- (10,.83);
\fill[arcink] (11.40,2.88) circle[radius=2pt];
\draw[nodeink,fill=white,line width=1.15pt] (12.74,1.25) circle[radius=2pt];
\node[anchor=south,arcink] at (11.96,3.08) {$u_s=\tau+\delta$};
\node[anchor=north] at (10,2.58) {$+\tau$};
\node[anchor=north] at (10,.84) {$-\tau$};
\node[anchor=south,nodeink] at (12.41,1.40) {$\operatorname{center}(u_{j-s})=-\tau+\theta_j-\delta$};
\node[anchor=north,arcink] at (14.16,2.76) {inside $J$};
\node[anchor=north,arcink] at (7.57,1.13) {inside $J$};
\draw[nodeink,line width=1.1pt,{Latex[length=1.5mm]}-{Latex[length=1.5mm]}] (10.10,.46) -- (12.62,.46)
  node[midway,below=1pt] {$\theta_j-\delta>0$};
\draw[arcink,line width=1.1pt,{Latex[length=1.5mm]}-{Latex[length=1.5mm]}] (10.10,2.17) -- (11.29,2.17)
  node[midway,above=1pt] {$\delta$};
\end{tikzpicture}
\caption{Folded-circle geometry of bounded-type recovery (schematic, not to scale). The solid arc is the contact interval $J$; the dashed outer trace marks the fixed sampling interval $J_{\rm nar}$. Open marks on the full circle are selected images $\Rot(u_n)$ of bad labels $n\in\mathcal Z$. For a positive signed difference $\theta_j$, the return places $u_s$ inside $J$ by $\delta$, whereas the centered phase of $j-s$ lies outside the opposite edge by $\theta_j-\delta>0$. Both local axes increase to the right; $J$ lies to the right of $+\tau$ and to the left of $-\tau$. The negative-sign case is the reflection.}
\label{fig:folded-window}
\end{figure}

The contact-window Fourier integral is denoted by $\mathcal R_j$. Put \(d_n=1/\mathscr S'(n)\) on \(\mathcal{Z}\), zero elsewhere, \(a_j=\int_I h_j\), \(b_j=\partial_z(\int_I h_j(v)e(-zv)dv)|_{z=0}\), \(\mathcal R_j(z)=\int_J h_j(v)e(-zv)dv\). Let
\[
\begin{aligned}
 &U_j(x)=\sum_{n\in\mathcal{Z},n\ne j}\frac{d_n F_j(n)}{x-n},\\
 &\quad 
 U_j=\sum_{n\in\mathcal{Z},n\ne j}d_nF_j(n),\\
 &\quad 
 T_j(x)=\sum_{n\in\mathcal{Z}}\frac{d_n\mathcal R_j(n)}{x-n}.
\end{aligned}
\]
All these sums use finitely many observations except \(T_j\), the infinite tail of the contact-window integral. For every nonzero difference \(j=q-p\) one has \(j\in\mathcal{Z}\) and \(\theta_j=\operatorname{center}(j\tau)=u_q-u_p\in[-b,b]\setminus\{0\}\). The arithmetic lemma in Appendix~\ref{app:bank} gives the exact Green and signed jump identities, for good nonzero \(x\),
\begin{equation}\label{eq:q41}
\begin{aligned}
 &F_j(x)/\mathscr S(x)=a_j/x^2+b_j/x+c_j/(x-j)+U_j(x)-T_j(x)+\mathcal R_j(x)/\mathscr S(x),\\
 &\quad c_j=d_j(a_j+\mathcal R_j(0)),\\
 &\quad  b_j+c_j=-U_j+W_j,
\end{aligned}
\end{equation}
\[
 W_j=A_*\langle F_{\rm G}',h_j\rangle/(2\pi \ii )-2\pi \ii  A_*\int_J O_*(v)h_j(v)dv .
\]
Here $F_{\rm G}$ is the golden complementary window and $O_*$ is the odd mean-zero primitive of $F_{\rm G}-1/A_*$ (Appendix~\ref{app:bank:green}). The first pairing tests the distribution $F_{\rm G}'$ against the smooth function $h_j$ on the whole circle; only the ordinary primitive is integrated over $J$. The full tail $T_j$ retains the term $n=j$. For $j=0$, evenness gives
\begin{equation}\label{eq:q42}
 F_0(q)=(m-w)P(q)+\mathscr S(q)U_0(q)-\mathscr S(q)T_0(q)+\mathcal R_0(q).             
\end{equation}

For any good nonzero node \(s\), define
\[
\begin{aligned}
 &C_{j,s}=1+sj d_j/(s-j),\ H_{pq}=P(q)+\mathscr S(q)j d_j/(qp),\ M^s=H_{pq}/C_{j,s},\\
 &\quad L^s=\mathscr S(q)/q-sM^s .
\end{aligned}
\]
Assuming \(C_{j,s}\ne0\), substitute \(x=s\) into \eqref{eq:q41}, multiply by \(s^2\), and eliminate \(a_j\) using \(b_j+c_j\). The coefficient of \(\mathcal R_j(0)\) is exactly
\((1-C_{j,s})M^s+\mathscr S(q)j d_j/(qp)=M^s-P(q)\). Thus
\begin{equation}\label{eq:q43}\begin{aligned}
 F_j(q)={}&M^ss^2[F_j(s)/\mathscr S(s)-U_j(s)+T_j(s)-\mathcal R_j(s)/\mathscr S(s)]\\
 &-L^sU_j+\mathscr S(q)U_j(q)+L^sW_j\\
 &+(M^s-P(q))\mathcal R_j(0)-\mathscr S(q)T_j(q)+\mathcal R_j(q).                    
\end{aligned}
\end{equation}
This exact identity includes the full zero double pole, the exceptional simple pole, and the whole infinite tail.

Partition nonzero actual differences by smooth dyadic weights \(\chi_h^\sigma(\theta)\), supported on \(h/2\le\sigma\theta\le2h\), \(\sigma=\pm1\), \(h=2^{-\ell}\), with sum one. Only \(h\ge c/Q\) occur. Golden separation yields at most \(CQh\) actual \(j\) in a layer and \(\sum_{\rm layer}|j|^{-2}\le Ch^2\). With $F_0=0,F_1=1$, take on each layer the first even-indexed Fibonacci number $k=F_{2m}\ge L_{\rm ret}\max(h^{-1},\sqrt Q,20)$, for fixed sufficiently large $L_{\rm ret}$, and put \(s=\sigma(1+k),\ r=|s|\). Then $\delta=\{k\tau\}=((1+\sqrt5)/2)^{-2m}\asymp1/r$ and $0<\delta<h/16$. Thus \(s\in\mathcal{K}\), \(h_s=\delta\), and \(j-s\) is bad with \(\gamma_{j-s}\ge ch\). All choices are independent of \(A\). The dyadic sums obey
\begin{equation}\label{eq:q44}
\begin{aligned}
 &\sum r\le CQ,\quad\sum r^{3/2}\le CQ^{3/2},\\
 &\quad 
 \sum r^{5/2}h\le CQ^{3/2},\quad\sum h^{-3/2}\le CQ^{3/2}.
\end{aligned}
\end{equation}

\textbf{Finite-difference adapter.} The analytic arithmetic bounds supply \(|d_j|\ge c_d>0\) rather than a particular decimal bound. For \(|j|\ge j_{\rm fin}\), with \(j_{\rm fin}>4/c_d+4\) and \(r\ge j_{\rm fin}\), \(|sj d_j/(s-j)|>2\), whence \(|1/C_{j,s}|\le C(1/r+1/|j|)\). For the finitely many possible nonzero \(|j|<j_{\rm fin}\), choose once and for all a good \(s_j\) just inside the edge with sign \(\theta_j\), with \(j-s_j\) a nonzero bad index, and avoid the at most one root of \(s-j+sj d_j=0\). Equidistribution supplies infinitely many candidates. For these fixed \(s_j\) the coefficients satisfy \(|M^{s_j}|\le C/Q^2,\ |M^{s_j}s_j^2|\le C/Q^2,\ |L^{s_j}|\le C/Q\). Each single-difference diagonal projection has Schur norm at most one; finite omissions from the common formulas cost only fixed constants. The argument requires no explicit value of the lower bound on $|d_j|$ and no fixed-edge recovery estimate.

For the large differences the actual scalar sequence \(\chi_h^\sigma/C_{j,s}\) has \(\ell^2\) norm bounded by \(C(\sqrt{Qh}/r+h)\le C(\sqrt h+h)\). By \eqref{eq:q36} the sum of its Schur norms is \(O(1)\). Crucially,
\[
 sM^s=\frac{\mathscr S(q)}{qp}\left[s-j+\frac{j(1-s/q)}{C_{j,s}}\right].
\]
We combine the common \(-j\) term over all layers before estimating its Schur norm. The identities \(\sum\chi=1\) and \(j=q-p\) separate it into row/column factors. The \(s\) term costs \(\sum r/Q^2\), the remaining term costs \(C/Q\) times the sum of the bounded Schur norms. Including the finitely many small differences,
\begin{equation}\label{eq:q45}
\begin{aligned}
 &\|\overline L\|_{\rm Schur,1}+\|\sum\chi sM^s\|_{\rm Schur,1}\le C/Q,\\
 &\quad 
 \|\chi M^ss^2\|_{\rm Schur,1}\le Cr/Q,\quad
 \|\chi M^s\|_{\rm Schur,1}\le C/(Qr).
\end{aligned}
\end{equation}
Here \(\overline L=\sum\chi L^s\), with the appropriate finite diagonals included and zero main diagonal. The common coefficients act on the same actual matrix, not on independently chosen samples. No constant in \eqref{eq:q44}--\eqref{eq:q45} depends on \(A\).

\subsection{Bounding the Fourier coefficients of the observations}\label{sec:qpayment}

The two exceptions to the near-root estimate are important. With \(s=\sigma(1+k)\), \(r=|s|\) as above,
\begin{equation}\label{eq:q51}
 \sum_{\substack{n\in\mathcal{Z},\, |n|\le2r\\ n\ne s-\sigma,s-2\sigma}}\frac{\gamma_n^{-3}}{(s-n)^2}\le Cr.        
\end{equation}
Indeed write \(v=s-n\). The three distances to the synchronization point and edges are the norms of \((\sigma-v)\tau+\sigma\delta,\ -v\tau+\sigma\delta,\ (2\sigma-v)\tau+\sigma\delta\). For \(1\le|v|\le c_1r\) excluding the two exceptions, golden separation dominates the perturbation by \(c/(1+|v|)\). In a shell of \(|v|\asymp B\), sorted distances to the three targets are bounded below by \(c\ell/B\); hence the sum of inverse cubes is \(O(B^3)\). Divide by \(B^2\) and sum shells. For \(|v|\ge c_1r\), the full \(|n|\le2r\) bad set similarly has sum \(O(r^3)\) and denominator \(\gtrsim r^2\). This proves \eqref{eq:q51}.

The exceptional bad indices \(n_0=s-\sigma,\ n_1=s-2\sigma\) have \(\gamma_{n_i}=\delta\). The actual partner \(j-n_0\) is nonzero bad; \(j-n_1\) is strictly interior good, not \(\pm1\), and within \(2h\) of an edge. The node \(s\) itself satisfies \(\mathbb E\|w_s\|^2\le C/r^2\) by \eqref{eq:q33} and \(r\delta=O(1)\), or is zero outside the bandwidth. Also
\begin{equation}\label{eq:q52}
 Y_h^2=\sum_{\substack{m'\in\mathcal{K},\,|m'|\ge2\\h_{m'}\le2h}}\|w_{m'}\|^2,\qquad
 \mathbb E Y_h^2\le C_A h^2.                                  
\end{equation}
For a shell \(R\le|m'|<2R\), \(R\gtrsim1/h\) by separation from \(\pm1\), and there are at most \(CRh\) labels. Multiplying \eqref{eq:q33} by this count gives \(C[h/R+\varepsilon^{2/5}Rh+\varepsilon R^4 h+\varepsilon R^4 h^2\log(\ee +2Rh)]\). Sum \(R\le C T\) geometrically, use \(h\gtrsim1/Q,\ \varepsilon\le Q^{-5},T=AQ\). The logarithm in the last term is divided by \(Q\), giving the claimed uniform bound.

We now bound every finite-data term of \eqref{eq:q43}, including its diagonal counterpart \eqref{eq:q42}.

\medskip\noindent 1. \textbf{Node data.} The actual layer's sequence \(F_j(s)\) has \(\ell^2\) norm at most \(C\|w_s\|(\sum_{j\ {\rm layer}}\|w_{j-s}\|^2)^{1/2}\). Multiplication by \eqref{eq:q45} costs \(Cr\) after \eqref{eq:q36}; \eqref{eq:q32} bounds the energy of the bad partners by \(C\varepsilon h^{-3}\). The expected contribution of one layer is at most \(C\sqrt\varepsilon h^{-3/2}\). Sum using~\eqref{eq:q44}.

\medskip\noindent 2. \textbf{Generic near roots of \(U_j(s)\).} For each fixed bad \(n\ne j\), the sequence at the same anchor has \(\ell^2\) norm \(\le C\|w_n\|Y\); the denominator and coefficient cost \(Cr/|s-n|\). Weighted Cauchy--Schwarz with \eqref{eq:q32},\eqref{eq:q51} gives \(C\sqrt\varepsilon r^{3/2}\) per layer, hence \(C\sqrt\varepsilon Q^{3/2}\). For far shells \(|n|\asymp R>2r\), use \eqref{eq:q37} and the denominator \(O(1/R)\): cost at most \(Cr X_{2R}Y/R\), expected \(C\sqrt\varepsilon r\sqrt R\). Sum shells \(R\le CT\) then layers using \(\sum r\le CQ\).

\medskip\noindent 3. \textbf{Exceptional roots.} When both labels for \(n_0\) are bad, the bound is \(Cr X^2\) per layer. Summing and averaging gives \(C_A\varepsilon Q^4\). The contribution of \(n_1\) at the interior edge is bounded by \(Cr\|w_{n_1}\|Y_h\); \eqref{eq:q32},\eqref{eq:q52} give \(C_A\sqrt\varepsilon r^{5/2}h\), summable by \eqref{eq:q44}. These are separate contributions of the two roots at the same anchor.

\medskip\noindent 4. \textbf{Common \(U_j\).} Apply \(\overline L\) \emph{after} assembling \(\mathscr T(U)\) by \eqref{eq:q37}: its trace norm is at most \(CQXY\), so the expected cost is at most \(C\mathbb E X\le C_A\sqrt\varepsilon Q^{3/2}\).

\medskip\noindent 5. \textbf{Direct \(U_j(q)\).} Split the two frequency indices into three regions. For \(|n|\le Q/8\), expand \((q-n)^{-1}=q^{-1}\sum_{k\ge0}(n/q)^k\), separating the column and bad slot, and use \eqref{eq:q37}; cost \(CX\). For \(|n|>Q/8, |m'|\le Q/8\), use \(q-n=p+m'\) and expand in \(-m'/p\), separating the row and the good index. The bound is again \(CX\). If both slots are high, the discrete Hilbert operator with kernel \(1/k\) on integer sequences has \(\ell^2\) norm at most \(\pi\) (its Abel Fourier multiplier is bounded). For each \(j\) apply it to the finite input \(d_n F_j(n)\). The map \((p,q)\mapsto(j,q)\) is injective, so the resulting Frobenius norm squared is at most \(C X^2Y_{\rm hi}^2\). The trace norm is bounded by \(\sqrt{|E_Q|}\) times the Frobenius norm; \eqref{eq:q32} and~\eqref{eq:q34} bound its expectation by \(C_A\sqrt\varepsilon Q^{3/2}\). The estimate includes the diagonal, where $m'=-n\ne0$. It uses the Hilbert transform for the joint high-frequency term and rectangular restrictions for the other two terms.

For the finitely many small differences of the adapter, node data have expected magnitude \(O(\sqrt\varepsilon)\) because the partner is a fixed bad frequency. The finite \(U_j(s_j)\) is bounded by \(CXY\) by Cauchy--Schwarz and integer separation; the coefficient is \(O(Q^{-2})\), and a single difference has at most \(CQ\) entries. Thus their contribution is covered by the same bounds. Together these estimates give
\begin{equation}\label{eq:q53}
 \mathbb E\|\mathcal{E}_{\rm data}\|_*\le C_A(\sqrt\varepsilon Q^{3/2}+\varepsilon Q^4).                       
\end{equation}

\subsection{Infinite tails, full jump distribution and all aliases}\label{sec:qtail}

The complete Green kernel \(\mathcal K_x(v)=\sum_{n\in\mathcal{Z}}d_ne(-nv)/(x-n)\), with its \(L^2\) interpretation, obeys (proved in Appendix~\ref{app:bank})
\begin{equation}\label{eq:q61}
 {\rm ess\,sup}_v\sum_{q\in E_Q}|\mathcal K_q(v)|^2\le CQ,
 \qquad {\rm ess\,sup}_{v\in J}|\mathcal K_s(v)|\le C             
\end{equation}
for the special moving nodes, with the latter bound uniform in \(r\). To see the second point, the kernel solves the distributional first-order equation in Appendix~\ref{app:bank}. The high-jump primitive after removing labels \(|l|\le r\) has oscillation \(O(1/r)\) in each interval of length \(1/r\); its pairing with \(e(sv)\) costs \(O(1/r)\) per cell by integration by parts, hence \(O(1)\) overall. The finite low-jump staircase has bounded \emph{signed} primitive on \(J\) by adding the local oscillations. Its pairing with \(e(\sigma v)\) is bounded. At each actual low jump \(e(su_l)=e(\sigma u_l)e(\sigma l\delta)\); replacing this with \(e(\sigma u_l)\) costs at most \(C\sum_{1\le |l|\le r}|l|^{-1}|l|\delta\le Cr\delta=O(1)\). The bounded ordinary derivative remainder and the correct interior edge trace pay the initial value. The bound uses the oscillation of the signed primitive and the interior trace. The finitely many fixed nodes $s_j$ also have finite bounds.

For each anchor the integral with positive density \(b(t,v)\) has a rank-one phase integrand. Thus direct \(T_j(q)\) has trace cost \(CQw\) by the first inequality of \eqref{eq:q61}, and \(\mathcal R_j(q)\) likewise. For each moving node, the unsliced Toeplitz matrix of \(T_j(s)\) or \(\mathcal R_j(s)/\mathscr S(s)\) costs at most \(CQw\); \eqref{eq:q45} and \(\sum r\le CQ\) give total \(CQw\). The \(\mathcal R_j(0)\) coefficient sums to a Schur price \(O(1/Q)\), and the finite small differences cost \(O(w/Q)\). The \(O_*\) part of \(W_j\) has price \(Cw\) after \(\overline L\). These estimates keep all infinite roots including \(n=j\).

For \(F_{\rm G}'\), subtract exactly the true full jumps \(\Delta_lF_{\rm G}=2D_{\rm G}lP(l)\) at all \(0<|l|\le Q\) good labels, including both contact edges. The remaining distribution has a primitive of local oscillation \(C/Q\). On \(O(Q)\) cells of length comparable to \(1/Q\), subtract the starting trace of the primitive. Distributional integration by parts, with artificial cuts at continuity points, gives a terminal trace term and the integral against \(h_j'\). For the Toeplitz matrix the costs of these are at most \(C Q/Q\) times respectively \(\sum g(\text{cell end})\) and \(\int_J\int|\partial_v b|\). The derivative inequality in \eqref{eq:q35} bounds the latter by \(CTw\) and the former by \(C(T+Q)w\) by integrating within each cell at distance \(O(1/(T+Q))\) of its terminal point. Before the recovery multiplier the cost is \(CQ(1+T/Q)w\); after the common \(\overline L\) it is \(C(1+T/Q)w\). The large-label jumps enter only through that signed primitive.

With the golden normalization in Appendix~\ref{app:bank:green}, put
\[
 \kappa_{\rm G}=\frac{A_*D_{\rm G}}{\pi}
 =4\pi\int_0^\tau v a_{\rm G}(v)\dd v>0 .
\]
Pairing the finite jumps with their full edge weights and using \(h_j(-v)=e(-jv)h_j(v)\) gives
\[
 W_j^{\rm low}=-\ii\kappa_{\rm G}\sum_{l\in\mathcal{K},\,1\le l\le Q}
 lP(l)(1-e(-l\theta_j))h_j(u_l).
\]
For a fixed \(l\), \(1-e(-l(q-p)\tau)\) is a difference of two diagonal unitary conjugations (Schur cost at most 2). The positive Toeplitz integral at \(u_l\) has trace norm \(|E_Q|g(u_l)\). Hence \eqref{eq:q45} gives
\[
 \|\overline L\odot\mathscr T(W^{\rm low})\|_*\le C\sum_{l\in\mathcal{K},1\le l\le Q}lP(l)g(u_l). 
\]
Use \(lP(l)\le C\). Golden separation gives \(\sum_{l\in\mathcal K,\,1\le l\le Q} \nu_T(u_l-u_n)\le CT\) for every label \(n\). When \(n\notin\mathcal{K}\) every distance is at least \({\rm dist}(u_n,J)\). Sorting at spacing \(c/Q\), the sum is at most \(CT(1+T{\rm dist}(u_n,J))^{-(p_0-1)}\le CT(1+T{\rm dist}(u_n,J))^{-3}\). Tonelli and \eqref{eq:q35} therefore bound the expected trace norm of the low-jump matrix by \(CT(\Gamma_0+\varepsilon M^3)\). This includes the bad-to-edge alias, active self-labels, all cross-labels and arbitrarily distant resonances. The full signed alias sum uses one lag-law budget, and the joint estimate uses the moving-node formula~\eqref{eq:q43}.

Combining \eqref{eq:q42},\eqref{eq:q43}, \eqref{eq:q53} and the tail bounds gives
\begin{equation}\label{eq:q62}
 \boxed{\mathbb E\|\mathcal A_{\rm obs}-\mathcal D_{\rm ref}\|_*
 \le C_A(\sqrt\varepsilon Q^{3/2}+\varepsilon Q^4)
       +CT(\Gamma_0+\varepsilon M^3).}                         
\end{equation}
This is the joint moving-node trace estimate with the analytic small-difference adapter. The coefficient \(C\) multiplying the calendar terms is independent of \(A=T/Q\). 

\subsection{From the rank bound to the dimension law}\label{sec:qrank}

Figure~\ref{fig:anchor-rank} separates the rank test at a fixed anchor from the final scalar average. The same comparison is used in Appendix~\ref{app:cantorphysical} for each fixed member of the family.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round,line join=round,
  arrow/.style={line width=1.15pt,diagramgray,-{Latex[length=2.4mm]}}]
\path[use as bounding box] (-.10,-.04) rectangle (15.46,3.9);
\node[anchor=west,font=\small\bfseries] at (.02,3.58) {1. Fix an actual anchor};
\node[anchor=west,font=\small\bfseries] at (5.03,3.58) {2. Test the right kernel};
\node[anchor=west,font=\small\bfseries] at (10.42,3.58) {3. Average the bounds};
\draw[arcink,line width=1.2pt] (.02,3.24) -- (3.85,3.24);
\draw[arcink,line width=1.2pt] (5.03,3.24) -- (9.13,3.24);
\draw[nodeink,line width=1.2pt,dash pattern=on 3pt off 1.6pt] (10.42,3.24) -- (15.19,3.24);
\node[align=left,anchor=north west] at (.02,3.0)
  {$\mathcal A_{\rm obs}=[F_{q-p}(q)]$\\[4pt]
   Complex rank $\le 2d$\\[4pt]
   Choose $|E_Q|\ge4d$.};
\node[align=left,anchor=north west] at (5.03,3.0)
  {$\mathcal A_{\rm obs}\Pi=0$\\[4pt]
   $\operatorname{rank}\Pi\ge |E_Q|-2d$};
\node[align=left,anchor=north west] at (10.42,3.0)
  {$\displaystyle \mathbb E\|\mathcal A_{\rm obs}-\mathcal D_{\rm ref}\|_*$\\[4pt]
   $\displaystyle \quad\ge c\,\mathbb E(m-w)/Q$};
\draw[arrow] (4.00,2.40) -- (4.91,2.40);
\draw[arrow] (9.28,2.40) -- (10.27,2.40);
\draw[diagramgray,line width=1.05pt] (5.06,1.71) -- (5.06,.35);
\node[align=left,anchor=west,inner sep=0pt] at (5.30,1.05)
  {$\mathcal D_{\rm ref}\succeq0$ retains the projected mass:\\[4pt]
   $\operatorname{tr}(\mathcal D_{\rm ref}\Pi)\ge c(m-w)/Q$.};
\end{tikzpicture}
\caption{The rank test acts on one anchor at a time. Here $d$ is physical dimension, $E_Q$ is the tested frequency set, and $m-w$ is the observed mass off the contact arc. The observation matrix $\mathcal A_{\rm obs}$ has complex rank at most $2d$; it is the reference diagonal $\mathcal D_{\rm ref}$ that is positive semidefinite. Choose $|E_Q|\ge4d$ and use $P(q)\ge c_0/Q^2$ on $E_Q$. For sufficiently large $Q$, the chosen set also satisfies $|E_Q|\ge c_E Q$ (Section~\ref{sec:qhead}). The orthogonal projection $\Pi$ onto the right nullspace at that anchor then has rank at least $|E_Q|/2$. The last step averages the resulting scalar lower bounds on nuclear norm $\|\cdot\|_*$.}
\label{fig:anchor-rank}
\end{figure}

At each actual anchor let \(\Pi\) be the orthogonal projection onto the right nullspace of \(\mathcal A_{\rm obs}\). Its rank is at least \(|E_Q|-2d\ge |E_Q|/2\). Since \(P(q)\ge c/Q^2\) and \(m-w\ge0\),
\[
 c(m-w)/Q\le {\rm tr}(\mathcal D_{\rm ref}\Pi)
 \le \|(\mathcal D_{\rm ref}-\mathcal A_{\rm obs})\Pi\|_*
 \le\|\mathcal A_{\rm obs}-\mathcal D_{\rm ref}\|_*.
\]
Take actual anchor averages and multiply by \(Q\). With \(T=AQ\) rounded to an integer, \(M/T\) fixed, \(\varepsilon\le\eta Q^{-5}\), the right side of \eqref{eq:q62} is bounded after multiplication by \(Q\) by
\[
 C_A(\sqrt\eta+\eta)+C[A^{-1}+A\eta^{2/5}+A^4\eta+A^2\eta^{2/3}Q^{-1/3}].
\]
The left side is bounded below by a fixed positive number for sufficiently large \(Q\) using \eqref{eq:q35}. First fix \(A\) large to make the sole \(\eta\)-independent baseline \(C/A\) small; then fix \(\eta>0\) small with \(A\) fixed; finally enlarge \(Q\) to absorb vanishing terms. These choices are independent of the physical dimension. This contradicts the bad-head assumption for \(N=\lceil\eta^{-1}Q^5\rceil\). Select \(Q\) a sufficiently large fixed multiple of \(d+3\) from the outset, including the analytic threshold. Thus \(M_{N,d}\le1/3\), even if the supremum is not attained, and \(Q_d\le C(d+3)^5\).

For every same-source orbit the tail after \(m\) dates is a legitimate initial state; consequently \(M_{m+n,d}\le M_{m,d}M_{n,d}\). Fekete's lemma (or directly the infimum definition) gives \(R_d\le M_{N,d}^{1/N}\le3^{-1/N}\), so \(1-R_d\ge c/N\ge c'(d+3)^{-5}\). The inequality \(1-\ee^{-x}\ge x/2\) for sufficiently small \(x\) is enough here. The finite-horizon contraction gives the half-time bound before we pass to the root rate.

By the permanent construction in Appendix~\ref{app:qlower}, for every sufficiently large \(d\) one static function and state give \(M_{n,d}\ge r_d^n\) for \emph{every} \(n\ge1\). Then \(R_d\ge r_d\), and for \(n\le \log 2/(-\log r_d)\) one has \(M_{n,d}\ge1/2\). Hence \(Q_d\ge \lfloor\log 2/(-\log r_d)\rfloor+1\). This proves the two matching sides. For finitely many small dimensions enlarge \(C\) and reduce \(c\); \(Q_d\ge1\), \(R_d<1\), and the upper bound ensures a uniform positive gap there. Zero-coordinate padding with the original \(\mu\)-quadratic keeps the class and gives monotonicity of \(R_d\). Finally \(R_d\ge1-\epsilon\) implies \(d+3\ge(c/\epsilon)^{1/5}\), while a sufficiently large integer \(d\ge(C/\epsilon)^{1/5}\) guarantees \(R_d\ge1-\epsilon\). The dimension law follows. \(\square\)

\section{Continuation to a Cantor family}\label{sec:cantor}
We now vary the irrational rotation itself. Three estimates require more than pointwise continuity. Infinitely many positive weights tend to zero, the contact arc moves, and the even-row gap closes at zero phase. We control these quantities along a bounded-type cylinder. Section~\ref{sec:radius} will vary the physical parameters in all directions around each resulting exact tuning.

\subsection{Arithmetic continuity}
Write $e(t)=\exp(2\pi\ii t)$, $J_\tau=[\tau,1-\tau]$, $I_\tau=[-\tau,\tau]$ on the circle, $u_n=\{n\tau\}$, and
\[
 \mathcal{K}_\tau=\{n\ne0:u_n\in J_\tau\},\qquad
 \mathcal{Z}_\tau=\Z\setminus(\mathcal{K}_\tau\cup\{0\}).
\]
We omit subscripts at fixed $\tau$. Put
\[
 P_\tau(w)=\prod_{j\ge1}
 \left(1-\frac{w^2}{\lfloor j/\tau\rfloor^2}\right)
 \left(1-\frac{w^2}{(\lfloor j/\tau\rfloor+1)^2}\right),\qquad
 \mathscr S_\tau(w)=w^2P_\tau(w).
\]
The diameter of a continued-fraction cylinder is bounded by the inverse square of its prefix denominator. The compact sets $\mathcal C_m$ shrink to $\tau_*$; their partial quotients are at most $2$, as are those of the fractional part of $1/\tau$. Restrict to a cylinder with $3/8<\tau<2/5$ and $\cos(\pi\tau)<.4$. Distinct infinite binary tails give distinct irrational numbers; the cylinder diameter bound and compactness identify the binary sequence space homeomorphically with the cylinder.

The bounded-type estimates of Appendix~\ref{app:bt} have uniform constants on this cylinder: block discrepancy depends only on the partial-quotient bound, reference products and half-integer contours use a fixed compact subinterval of $(0,1/2)$, the paired first-order Abel tails are controlled by $\sum_j\log(\ee j)/j^2$, and second-order tails converge absolutely. In particular,
\begin{equation}\label{eq:ct-products}
 c_1\le n^2P_\tau(n)\le C_1\ (n\in\mathcal{K}),\qquad
 c_1\le n^2|P_\tau'(n)|\le C_1\ (n\in\mathcal{Z}).
\end{equation}
Set $\alpha_\tau=(\sum_nP_\tau(n))^{-1}$, $G_\tau(n)=\alpha_\tau P_\tau(n)$ and $B_\tau(u)=\sum_nG_\tau(n)e(nu)$. The reciprocal-window identity gives the weak derivative $B_\tau'=-(2\pi\alpha_\tau/\kappa_\tau)a_\tau$, with $\kappa_\tau=4\pi\int_0^\tau va_\tau(v)\,dv$ and $0<c\le a_\tau\le C$ on $(0,\tau)$. Thus
\begin{equation}\label{eq:ct-window}
 B_\tau(0)=1,\quad B_\tau\ge0,\quad B_\tau^{-1}(0)=J_\tau,\quad
 B_\tau(u)\asymp \dist(u,J_\tau)\ (u\in I_\tau).
\end{equation}
Distances are circular. Arithmetic estimates can be uniform on the cylinder; the physical dimension estimates will be stated for each fixed member.

For fixed $j$, the floor of $j/\tau$ is locally constant at any irrational $\tau$. The compact product tail is $O_R(\sum_{j>H}j^{-2})$ uniformly on $|w|\le R$. Consequently $P_\tau$ and its derivatives vary continuously on compact sets. Fixed integer labels retain their status eventually, and $\pm1$ are always endpoints. By~\eqref{eq:ct-products} integer samples vary continuously in $\ell^1$ and $B_\tau$ in the supremum norm.

For the unnormalized complementary window $F_{\rm raw}$ of Appendix~\ref{app:bt:complement}, set $F_\tau=F_{\rm raw}/F_{\rm raw}(1/2)$. Then $P_\tau(j)=c_\tau^P F_\tau(u_j)/j^2$ for $j\ne0$ with continuous $c_\tau^P>0$. The window is zero off $J_\tau$ and uses actual endpoint values. Finite logarithmic jump tables normalized at $1/2$ (not an irrational rotation point) have stable finite-label ordering, and the point correction follows the same label. The uniform high-label tail is $O(\log(\ee H)/H)$. This gives convergence almost everywhere and at each fixed moving actual sample. The normalization is continuous by the product estimate at $1/2$. For a uniformly smooth bounded multiplier $U$ on a common neighborhood of the contact intervals, extend $F_\tau U$ by zero. The finite step approximation with cutoff $H=N$ has total variation $O(\log(\ee N))$ and actual values between its traces. Integrating against the rotation discrepancy bound costs $O(\log^2(\ee N))$ and the high-label tail costs $O(N\log(\ee N)/N)$. Hence
\begin{equation}\label{eq:ct-discrepancy}
 \left|\sum_{j=1}^N F_\tau(u_j)U(u_j)
      -N\int_\T F_\tau U\right|\le C_U\log^2(\ee N).
\end{equation}
Short arcs use the local discrepancy estimate in Appendix~\ref{app:bt}.

\subsection{The exact common root}
Let $\mathcal B=\{\xi:\norm{\xi-\xi_0}_\infty\le h_b\}$ be the rational box of~\eqref{eq:root}, $\xi=(a,c,d_0)$. On the upper semicircle put $z=\exp(\ii\pi u)$, $x=\cos\pi u$, $y=\sin\pi u$, $E=a-d_0x^2$, $O=cx$, $g=E+O$. Use the trace and fixed cutoff from Section~\ref{sec:construction}:
\[
 R_J=z^{-1}(O/E-\ii(E^2-O^2)/(Ey)).
\]
On $(1/4,3/4)$ set
\[
 t_u=\min(1,\max(0,8(\min(u,1-u)-1/4))),\quad
 W=\sum_{j=45}^{89}\binom{89}{j}t_u^j(1-t_u)^{89-j},
 \quad R_0=WR_J .
\]
Extend $R_0$ by zero. Both $E$ and $y$ are separated from zero on the support uniformly on the box; $W=1$ on a fixed neighborhood of all contact intervals. Integration by parts $44$ times gives $r_n=\widehat R_0(n)$ and its first shape derivatives the uniform envelope $O((1+|n|)^{-44})$. Reflection conjugacy makes $r_n$ real. For $n\in\mathcal{Z}$ let $q_n=r_n/P_\tau'(n)$, and zero otherwise; let $l_k=0$ on $\mathcal Z$ and for $k\in\mathcal{K}\cup\{0\}$ define
\[
 l_k=r_k-P_\tau(k)\sum_{n\in\mathcal{Z}}\frac{q_n}{k-n},\quad
 D_j=\sum_n n^jq_n,\quad
 \mathcal{E}_\tau(\xi)=(D_0,l_0,\sum_k l_k-1).
\]
By~\eqref{eq:ct-products} the $q_n$ and first derivatives are $O((1+|n|)^{-42})$. Distinct integer denominators in the correction for $l_k$ give $l_k$ and its first derivatives an $O((1+|k|)^{-2})$ envelope before imposing the root equations. Fixed-label continuity and summable domination give continuity of $\mathcal E_\tau$ in $C^1(\mathcal B)$ and of $D_j$ for $0\le j\le3$.

The invertible rational preconditioner $J_{\rm pre}$ of Appendix~\ref{app:root} makes $T_*=\mathrm{id}-J_{\rm pre}\mathcal{E}_{\tau_*}$ contract with derivative norm less than $.000376$ and relative image radii less than $(.102,.323,.562)$. By $C^1$ continuity, for a sufficiently deep cylinder the maps $T_\tau=\mathrm{id}-J_{\rm pre}\mathcal{E}_\tau$ have derivative norm less than $1/2$ and relative image radius less than $.8$. Each has a unique fixed point $\xi(\tau)$ solving all three equations exactly. Moreover
\[
 \norm{\xi(\tau)-\xi(\tau')}_\infty
 \le2\sup_{\xi\in\mathcal B}\norm{T_\tau(\xi)-T_{\tau'}(\xi)}_\infty .
\]
Use the physical inverse~\eqref{eq:physical} at this root. Throughout the box the equation for $t$ has derivative greater than $20$ on its prescribed interval and strictly opposite signs at the endpoints. Its root and the physical triple depend continuously on $\tau$. The bounds
\[
 .46268<\beta<.46272,\qquad .0122<\mu<.0125,\qquad
 2.6061<L<2.6068
\]
give strict Jury tests on the whole curvature segment. The identity $H=C_H(g+\ii y)$, $C_H=4\beta/d_0>0$, holds exactly on the upper semicircle. Thus the continued root determines a true unit-step tuning.

\subsection{The quartic lag law and the moving contact}
At the new root $D_0=0$. For $k\in\mathcal{K}$,
\begin{align*}
 k^2l_k/P_\tau(k)
 &=k^2r_k/P_\tau(k)-\sum_{n\in\mathcal{Z}}knq_n/(k-n)\\
 &=-D_1+O(1/|k|).
\end{align*}
The estimate is uniform: the first term is $O(|k|^{-40})$, and $kn/(k-n)=n+n^2/(k-n)$. For $|n|\le|k|/2$ the error is at most $2\sum n^2|q_n|/|k|$; the remaining labels use the fast tail and distinct-integer denominator bound. Since $D_1<-1.6320$ at the seed, its sign persists. Large good labels are uniformly positive; finitely many remaining good labels retain positivity by strict seed bounds and fixed-label continuity. The exact mass and zero-mode equations yield a probability
\begin{equation}\label{eq:ct-lag}
 \lambda_{1+2k}=l_k,\quad \lambda_{2k}=0,\quad
 l_k\asymp(1+|k|)^{-4}\ (k\in\mathcal{K}),\quad
 l_k=0\ (k\notin\mathcal{K}).
\end{equation}
The tail gives continuity in second-moment weighted $\ell^1$, preserving the strictly negative signed drift. Consequently $\Phi(z)=\sum_n\lambda_nz^n$ is $C^2$ in angle with continuous dependence in that norm.

For $\sigma\notin\Z$ the function $Y_\sigma(u)=\sum_{k\notin\mathcal{Z}}P_\tau(k)e(ku)/(k-\sigma)$ solves $(\partial_u-2\pi\ii\sigma)Y_\sigma=2\pi\ii B_\tau/\alpha_\tau$. Integration from $u$ to $u+1$ for $u\in J_\tau$, using the compact window transform, gives
\[
 Y_\sigma(u)=\frac{2\pi\ii P_\tau(\sigma)e(\sigma u)}{1-e(\sigma)},
 \qquad Y_n(u)=-P_\tau'(n)e(nu)\quad(n\in\mathcal{Z}).
\]
The second equality is the removable limit at a simple root. The absolutely convergent correction defining $l_k$ then gives $\phi(u)=\sum_k l_ke(ku)=R_J(u)$ on $J_\tau$. Since $\Phi(z)=z\phi(u)$, direct substitution shows $\real[(g+\ii y)(1-\Phi(z))]=0$ on the moving arc.

Let $\widehat H=g+\ii y$ and $\widehat S=\real[\widehat H(1-\Phi)]$. At either endpoint $b$ the Green equation with initial value there gives, for exterior $u$,
\begin{align}
 \widehat S&=(1-W)g
 -4\pi^2\int_b^u(B_\tau(v)/\alpha_\tau)(u-v)
 \real[\widehat H(u)z(u)\mathcal{L}(u-v)]\,dv,\label{eq:ct-volterra}\\
 \mathcal{L}(t)&=\sum_n n q_n\int_0^1e(ntw)\,dw.\notag
\end{align}
Indeed variation of constants gives
$\phi-R_0=-2\pi\ii\int_b^u(B_\tau(v)/\alpha_\tau)\sum_nq_ne(n(u-v))\,dv$;
the zero moment $D_0$ removes the constant term. The measure $(u-v)\,dv$ has nonnegative outward orientation at both endpoints. Absolute first-moment convergence gives $\mathcal L(0)=D_1<0$ and uniform continuity. The strict seed inequality $\real(\widehat H z)<-1/3$ at the endpoints persists. On a sufficiently narrow exterior neighborhood $W=1$ and the real product in the integrand is bounded below by a positive constant. The linear window bound~\eqref{eq:ct-window} gives a cubic exterior defect $-\widehat S\ge c|u-b|^3$.

At $z=1$ the mass equation gives $\widehat S=0$ and conjugation symmetry makes its first angular derivative zero. The strict lower bound on the polynomial $T_{\rm B}$ in Appendix~\ref{app:sign} implies, near $z=1$ at the seed, $-\widehat S\ge c(1-\cos\theta)$: the squared difference is bounded below by $c(1-x)$ and the sum in its rationalization is bounded above. The second angular derivative at zero is strictly negative. The $C^2$ continuity of the lag series preserves a strictly negative second derivative on a smaller synchronous neighborhood, yielding a quadratic defect. Choose the small edge and synchronous neighborhoods first, then shrink the cylinder. Any newly exterior point of the old contact arc belongs to a new edge neighborhood; all other exterior points outside those neighborhoods are separated from the old contact set. Uniform continuity transfers the strict compact-set margin. Conjugation covers the lower semicircle. Hence
\begin{equation}\label{eq:ct-defect}
 \mathcal{D}(z)=-\real[H(z)(1-\Phi(z))]\ge0,\qquad
 \mathcal{D}^{-1}(0)=\{1\}\cup\Gamma_\tau,\quad
 \Gamma_\tau=\{z:z^2=e(u),\,u\in J_\tau\}.
\end{equation}
The cubic edge, quadratic synchronous and strict exterior estimates hold at every member. The strict seed bounds $\real H>c$ and $-\real(Hz)>c$ on the contact band persist, and $H(1)=-\mu L<0$.

\subsection{The positive critical spectra and the even-row gap}
Put $b_X(x)=(1+c)x/E$ and $V=E-Ob_X-\ii b_X y=A+\ii I_1$. The multiplier $A$ is reflection-even, $I_1$ reflection-odd, both smooth on a common fixed neighborhood of the contact intervals. The box and band give $|b_X|<.7$. Products of $A$ or $I_1$ with a window supported on $J_\tau$ are extended by zero off that interval. At $z_j=\exp(\ii\pi u_j)$ for $j\in\mathcal{K}$ take weight $G_\tau(j)(1-b_X(\cos(\pi u_j)))$, then conjugate-symmetrize and normalize to a probability $\nu$. Pairing $j,-j$ gives unnormalized mass $1-\alpha_\tau>0$. Conjugate symmetrization leaves all real rows unchanged.
The identity
\[
 \tfrac12 z[(1-b_X)(E+O+\ii y)-(1+b_X)(E-O-\ii y)]=-1
\]
gives, in the unnormalized weights and with symbol $\widehat H$,
\begin{align*}
 C'_{1+2k}&=\alpha_\tau-B_\tau(k\tau),\\
 C'_{2k}&=\mathcal{Q}_\tau(k\tau),\qquad
 \mathcal{Q}_\tau(v)=\sum_{j\in\mathcal K}G_\tau(j)V(u_j)e(jv).
\end{align*}
Contact and the mass-one lag law imply $C'_0=\sum_k l_k C'_{1+2k}=\alpha_\tau$. Thus all odd rows are feasible. For even rows including arbitrarily small phases, let
\[
 c_\tau^G=\alpha_\tau c_\tau^P,\qquad
 m_A=\int_\T F_\tau A,\qquad d_I=\sum_{j\ge1} F_\tau(u_j)I_1(u_j)/j.
\]
The mean is continuous by almost-everywhere convergence and uniform bounds. The odd multiplier has mean zero, so~\eqref{eq:ct-discrepancy} and Abel summation give the uniform tail $O(\log^2(\ee K)/K)$ for $d_I$. Fixed actual-point continuity gives continuity of $d_I$.

For $s=|v|\in(0,1/2]$ we have
\begin{align*}
 \frac{\mathcal{Q}_\tau(0)-\mathcal{Q}_\tau(v)}{2c_\tau^G}
 &=\sum_{j\ge1}\frac{F_\tau(u_j)}{j^2}
  [A(u_j)(1-\cos(2\pi jv))+I_1(u_j)\sin(2\pi jv)]\\
 &=\pi^2m_A s(1-s)+2\pi d_Iv+o(s).
\end{align*}
For the second equality use the cosine series $\sum_{j\ge1}(1-\cos(2\pi jv))/j^2=\pi^2s(1-s)$, subtract the even mean and the odd linear term, and apply Abel summation. The two compensated kernels
\[
 \frac{1-\cos(2\pi xv)}{sx^2},\qquad
 \frac{\sin(2\pi xv)-2\pi xv}{sx^2}
\]
are bounded by $C/x$ and their $x$ derivatives by $C/x^2$, using Taylor for $xs\le1$ and elementary trigonometric bounds otherwise. Centered partial sums are $O(\log^2(\ee N))$. Compensated tails beyond $K$ are thus $O(\log^2(\ee K)/K)$ uniformly; each fixed head tends to zero as $s\downarrow0$. First increasing $K$ and then decreasing $s$ proves the uniform $o(s)$.

The seed certificate of Appendix~\ref{app:even} has a strictly positive cusp margin $\pi^2m_A-2\pi|d_I|$ in its window normalization, and a strict positive gap on every compact phase set separated from zero. Multiplying the window by a positive constant preserves this strict sign. Continuity preserves the cusp margin; the uniform small-phase expansion gives a positive linear gap. Away from zero, actual-sample continuity and the inverse-square envelope give uniform phase convergence and preserve the compact margin. Therefore
\begin{equation}\label{eq:ct-even}
 \mathcal{Q}_\tau(0)-\mathcal{Q}_\tau(v)\ge c\|v\|_\T
 \quad(v\in\T).
\end{equation}
The continuous even-phase estimate, rather than only the integer rows, is essential. In the physical normalization $M_\nu=C_H\alpha_\tau/(1-\alpha_\tau)>0$, and all directed rows are feasible.

\subsection{Injection and exclusion of finite positive spectra}
Suppose $\tau_1<\tau_2$ had the same physical triple and hence the same $H$. Applying the lag probability of the narrower arc to the feasible spectrum of the wider arc gives
\[
 0\le\sum_n\lambda_n^{(2)}(C_0(\nu_1)-C_n(\nu_1))
 =\int\real[H(1-\Phi_2)]\,d\nu_1\le0.
\]
By density of the irrational rotation, the wider arc has positive-mass atoms in the open region exterior to the narrower arc. There the integrand is strictly negative by~\eqref{eq:ct-defect}, a contradiction. This proves injectivity. Compactness and continuity give a homeomorphism onto the image.

For a finitely supported feasible spectrum with positive mean, the same averaged equality forces its support into $\{1\}\cup\Gamma_\tau$ and forces $C_{1+2k}=C_0$ for every $k\in\mathcal{K}$. Consider the closed cyclic subgroup of a finite torus generated by $e(\tau)$ and all finitely many squared spectral frequencies. It has finitely many connected components, each projecting onto the whole first circle, because the full projection is the circle and the component group is finite. Orbit density gives equality on the nonempty open-window subset of each component; the real-analytic identity principle for finite trigonometric sums extends it to the whole component. Thus all odd lags equal $C_0$. Ces\`aro averaging retains only $z^2=1$. The point $-1$ is not in the contact set, and the contribution of $1$ is $H(1)\nu\{1\}\le0$, contradicting positive mean.

All strict neighborhoods can be fixed before choosing $m_*$. We may increase the depth to ensure $m_*\ge1$, since the cylinders are nested. The resulting cylinder includes the golden point and, for instance, $[0;2,1^m,\overline{2}]$ for all sufficiently large $m$. Appendix~\ref{app:cantorphysical} proves the peak bound and matching physical estimates at each member, completing Theorem~\ref{th:cantor}. The stronger explicit seed results remain Theorems~\ref{th:main}--\ref{th:quintic}.

\section{Dimension at and near the convergence threshold}\label{sec:discussion}
\subsection{Critical spectra and finite-dimensional attainment}\label{sec:attainment}
Ren and Zheng~\cite[Theorems~1.1--1.2]{renzheng} show that the minimum dimension for a nonconstant cycle is four at one tuning and six at another. Our upper bound covers all trajectories, including those with infinite time spectra. The matching construction uses orthogonal rotation planes. The sharp constants and possible limits of $d^5(1-R_d)$ and $Q_d/d^5$ remain open. Appendix~\ref{app:finite} tests contraction on a finite block.

\paragraph{Threshold points without cycles.}
In the notation of Pasechnyuk-Vilensky and Takáč~\cite{pv3}, take $\rho=\mu/L$, $s=L/(1+\beta)$ and height $h=(1-\beta)/(1+\beta)$. At each member of Theorem~\ref{th:cantor}, $R_d<1$ rules out nonconstant cycles even in Hilbert space. The recurrence puts the gradients on a cycle in the finite span of its positions, so restricting the objective to that span preserves the cycle. By~\cite[Theorem~3.10]{pv3}, $h<D_\rho(s)$ would give a cycle and $h>D_\rho(s)$ would give $R<1$. Thus $h=D_\rho(s)$, answering the question in~\cite[Section~4.3, p.~16]{pv3} in the negative.

\paragraph{A boundary point without a periodic extremal.}
In~\cite[Section~4 and Appendix~G]{pv2} the golden tuning $q=(L/\mu,L,\beta)$ is quadratically stable by Theorem~\ref{th:main}. On the open upper semicircle their Definition~3.1 gives $\Theta=\arg H$, so $\sin\omega\cot\Theta=g(x)$ for $x=\cos\omega$ by~\eqref{eq:scale}. The dip $\Theta\le\omega/2$ is $g(x)\ge1+x$. At $x=-1/2,-1/4,0$ the box~\eqref{eq:root} puts $g(x)-(1+x)$ in $(-.011,-.009)$, $(.068,.071)$ and $(-.018,-.016)$, respectively. By strict concavity the dip has interior and lies strictly between $\pi/2$ and $2\pi/3$, giving $q\in I_3$ by their Theorem~3.10(III).

Fold a conjugate-symmetric probability $\eta$ onto $[0,\pi]$ and multiply by $|H|$ to obtain $w$. Since $H$ never vanishes there, division, symmetric unfolding and normalization invert this correspondence up to scale and preserve finite support. Their Definition~3.6 gives
\[
 \int\Lambda_n\dd w=M_\eta-C_{-n}(\eta)\quad(n\ne0),
 \qquad \int\cos\Theta\dd w=M_\eta .
\]
The symmetrized measure of Theorem~\ref{th:spectrum} precludes the strict certificate in their Theorem~3.15(i). A feasible measure on a periodic grid would yield a finite spectrum with $M_\eta\ge0$, whereas the only finite solution of the directed inequalities is $\delta_1$ with negative mean. This rules out (ii), leaving (iii), $q\in\mathcal B_3$. By their Theorem~G.4(c) neither regular nor singular periodic points remain possible. Hence $q\in\mathcal B_3\setminus\mathcal P$, answering their Section~4 question. Even finite spectra with irrational atoms, allowed as a possibility in Theorem~G.4(d), are excluded.

\paragraph{Finite spectra at zero exponent.}
In~\cite[(13)--(15), (17)--(19)]{pv1}, write $U,V$ for the two method polynomials. Unit step and zero extrapolation give $U(z)=z$, $V(z)=-(z-1)(z-\beta)$. With $w_k=x_{k-1}$ their state has norm $\|s_k\|$. Restricting each Hilbert prefix to the span of its initial pair and queried gradients preserves it, so the unrestricted rates agree. At the golden tuning Theorem~\ref{th:main} and their Theorem~4.7(b) give $T=\log R=0>\log\rho_q$.

At $T=0$ their symbols satisfy $g_{\rm PV}-2\ii s_{\rm PV}=4\overline H/\Delta^2$. For symmetric $\eta$ folded onto $[0,\pi]$ their lower and upper slacks are $4(M_\eta-C_{-n}(\eta))/\Delta^2$ and $4(M_\eta-C_n(\eta))/\Delta^2$, respectively, for $n\ge1$. The function-value scalar disappears from the lag tests and can be zero exactly when $M_\eta\ge0$. Their Theorem~4.7(e) gives finite support for $T>\log\rho_q$, $T\ne0$, using the strip $|\imag\omega|<|T|/2$ in Lemma~C.8. Here Theorem~\ref{th:spectrum} excludes finite support for every nonnegative mean, answering the finite-spectrum question in~\cite[Section~9]{pv1} in the negative. By Theorem~\ref{th:main} no fixed dimension attains unit rate.

\paragraph{How large must a worst case be?}
Away from zero exponent, finite-dimensional attainment still leaves a question of size. Pasechnyuk-Vilensky and Takáč ask whether the memory of the method bounds the required dimension~\cite[Section~9, third item]{pv1}. The answer is negative even for one fixed two-step recurrence. We vary only the curvature interval.

\pdfbookmark[3]{Corollary 7.1. Dimension of an attaining trajectory}{memorybound}
\begin{cor}[Dimension of an attaining trajectory]\label{cor:memory}
Fix the golden triple of Theorem~\ref{th:main}. Keep the unit step and momentum $\beta$ fixed and write
\[
 b_*=(L-\mu)/2,\qquad \mu_u=\mu+b_*u,\qquad L_u=L-b_*u .
\]
Denote the rates for $[\mu_u,L_u]$ by $R_d(u),R(u),\rho_q(u)$, with arbitrary initial pairs as in~\eqref{eq:rates}. If $0<u<(1-\rho_q(0))/4$, then
\[
 \rho_q(u)<1-4u\le R(u)<1.
\]
In some finite dimension a single static objective and a nonzero initial state satisfy $\|s_N\|=R(u)^N\|s_0\|$ for every $N\ge0$. Every $d$ with $R_d(u)=R(u)$ satisfies
\[
 d+3\ge\left(\frac{c_*}{4u}\right)^{1/5},
\]
where $c_*$ is the lower rate-gap constant of Theorem~\ref{th:quintic}.
\end{cor}

\begin{proof}
Class inclusion gives $R_d(u)\le R_d(0)$, $R(u)\le R(0)=1$ and $\rho_q(u)\le\rho_q(0)$. Put $\gamma=1-u$. In the notation of Appendix~\ref{app:qlower:radius} the midpoint is unchanged and the half-width becomes $\gamma b_*$. Hence
\[
 m_{r,u}=m_r/\gamma,\qquad g_{r,u}=1-|m_{r,u}|^2,\qquad s_{r,u}=\imag m_{r,u}.
\]
Indeed for $z=r\ee^{\ii\theta}$ we have $b_*m_r=z+\beta/z-1-\beta+(L+\mu)/2$. Thus $((L+\mu)U/2-V)/(\gamma b_*)=z m_{r,u}$ in~\cite[(14)]{pv1}. The symbols in~\cite[(17)]{pv1} are therefore $r^2g_{r,u}$ and $r^2s_{r,u}$.

First exclude unit rate. On the unit circle,
\[
 H_u=-D_{L_u}\overline{D_{\mu_u}}
     =\gamma^2 b_*^2(g_{1,u}+2\ii s_{1,u})=\gamma H-u b_*^2(\gamma+|m_1|^2).
\]
By~\eqref{eq:law}--\eqref{eq:dual}, $\lambda_{-1}>0$ and $1-\real\Phi\ge\lambda_{-1}(1-\cos\theta)$. Thus $\real[H_u(1-\Phi)]<0$ except at $z=1$. If $R(u)=1$, Theorem~4.7(a,b) of~\cite{pv1} gives a feasible pair at exponent zero. Averaging its directed inequalities with the probabilities $\lambda_n$ (the rows are uniformly bounded at exponent zero) gives a nonnegative integral of $\real[H_u(1-\Phi)]$. This forces all mass to lie at $1$, contradicting the minimizer inequality since $H_u(1)=-\mu_u L_u<0$.

For the lower bound set $r=1-4u>\rho_q(0)\ge\sqrt\beta$. Use the probability $\nu$ of~\eqref{eq:primal}, identified with its angles in $[0,\pi]$. On its support Appendix~\ref{app:qlower:radius} gives $g_r>1/2$, $s_r=k s_1$ and $g_r-k g_1\ge(1-r)/2$ for $k=(r-\beta/r)/(1-\beta)\in[0,1]$. Since $\gamma>1/2$,
\[
 \gamma(g_{r,u}-k g_1/\gamma)
 =g_r-k g_1-u(1+|m_r|^2/\gamma)
 \ge (1-r)/2-2u=0.
\]
Since $g_1>1/2$, this gives $g_{r,u}\ge0$. The function-value scalar $C=0$ therefore satisfies both minimizer inequalities in~\cite[(19)]{pv1}. With this choice the lag integrands divided by $r^2$ are
\[
 g_{r,u}(\cosh(n\log r)-\cos n\theta)\pm2s_{r,u}\sin n\theta
 \qquad(n\ge1).
\]
For either sign, subtracting $k/\gamma$ times the integrand at $(r,u)=(1,0)$ leaves
\[
 (g_{r,u}-k g_1/\gamma)(1-\cos n\theta)+g_{r,u}(\cosh(n\log r)-1)\ge0 .
\]
The original integrals are nonnegative by Section~\ref{sec:construction}. Thus $\log r$ is feasible and $R(u)\ge r$ by~\cite[Theorem~4.7(b)]{pv1}.

The optimal exponent $\log R(u)$ now lies strictly between $\log\rho_q(u)$ and zero. Finite-dimensional attainment follows from~\cite[Theorem~4.7(a,d,e)]{pv1} at this optimal exponent. If $R_d(u)=R(u)$, Theorem~\ref{th:quintic} gives
\[
 c_*(d+3)^{-5}\le1-R_d(0)\le1-R_d(u)=1-R(u)\le4u .\qedhere
\]
\end{proof}

Here $d$ counts position coordinates. The condition numbers $L_u/\mu_u$ remain bounded and tend to $L/\mu$. The same argument also bounds the size of every optimal spectrum. For any pair feasible at $\log R(u)$, let $J_*$ be its number of atoms and $M_*$ its largest active lag, which exists by~\cite[Lemma~C.10]{pv1}. Theorem~4.7(d,e) of~\cite{pv1} gives attainment in dimension $2J_*$ and $2J_*\le 2+M_*$. Hence
\[
 M_*+5\ge 2J_*+3\ge(c_*/(4u))^{1/5}.
\]
Both the number of atoms and the largest active lag diverge as $u\downarrow0$.

\paragraph{The regime of dimension growth.}
Hernanz~\cite{hernanz} optimizes over tunings as the condition number grows, with a two-dimensional spiral obstruction. In Theorem~\ref{th:cantor} the tuning and condition number are fixed as dimension grows. Appendix~\ref{app:qlower} uses the positive polynomial of Ivanov and Ivanov~\cite[Lemma~1 and Theorem~1, pp.~226--228]{ivanov} in product form. Controlling the leakage against the original signed lag law yields the lower bound on $Q_d$. The converse uses rank.

\subsection{How far is a fixed dimension from instability?}\label{sec:radius}
Fix a member $P=(\beta,\mu,L)$ of Theorem~\ref{th:cantor}. The unit step stays fixed. We vary all three coordinates in
\[
 \mathcal U=\{(\beta',\mu',L'):\ 0<\beta'<1,\quad 0<\mu'<L'<2(1+\beta')\}.
\]
For $P'\in\mathcal U$ we use the corresponding objective class $\mathcal F_{\mu',L'}$ and write $M_{N,d}(P'),R_d(P'),Q_d(P')$ as in Section~\ref{sec:intro}. An empty set of half-contraction times has infimum $+\infty$. A cycle is a nonconstant periodic orbit of~\eqref{eq:hb} on a single objective. Its period will always mean its least positive period.

There are two natural distances from $P$ in position dimension $d$,
\begin{align*}
 a_d&=\inf\{\|P'-P\|_\infty:P'\in\mathcal U,\ R_d(P')\ge1\},\\
 b_d&=\inf\{\|P'-P\|_\infty:P'\in\mathcal U,\ \text{a cycle exists in }\R^d\}.
\end{align*}
A cycle implies $R_d(P')\ge1$ by taking multiples of its period. The comparison below uses neither equality nor attainment of the two infima. Put $D_d=d+3$. In this section $\asymp_P$ allows positive comparison constants depending only on the fixed member, uniformly over the indicated parameter sets.

\pdfbookmark[3]{Theorem 7.2. Stability radii}{radii}
\begin{theorem}[Stability radii and a uniform quintic law]\label{th:radii}
There are constants $\alpha,C_0>0$ depending only on $P$ such that for all sufficiently large $d$,
\[
 a_d\asymp_P b_d\asymp_P D_d^{-5}.
\]
Throughout the closed box $\mathcal B_d=\{P'\in\mathcal U:\|P'-P\|_\infty\le\alpha D_d^{-5}\}$ one has
\begin{equation}\label{eq:box-block}
 N_d=\lceil C_0 D_d^5\rceil,\qquad M_{N_d,d}(P')\le 1/3,
\end{equation}
and
\[
 1-R_d(P')\asymp_P D_d^{-5},\qquad Q_d(P')\asymp_P D_d^5 .
\]
\end{theorem}

The finite block in~\eqref{eq:box-block} is the main estimate. Iterating it on the same objective proves convergence from every initial pair. Continuity at any one fixed horizon alone would leave the size of $\mathcal B_d$ undetermined.

\subsection{The dimension and period of nearby cycles}\label{sec:cycles}
Keep the ratios $\rho=\mu/L$ and $s=L/(1+\beta)$ fixed along the central path. Use the height coordinate of~\cite{pv3} and set
\begin{equation}\label{eq:height-path}
 h_*=\frac{1-\beta}{1+\beta},\qquad
 \beta_h=\frac{1-h}{1+h},\qquad
 L_h=s(1+\beta_h),\qquad P_h=(\beta_h,\rho L_h,L_h).
\end{equation}
Thus $P_{h_*}=P$. At $P'$ write $d_{\rm cyc}(P')$ for the least position dimension admitting a cycle and $K_{\rm cyc}(P')$ for the shortest period over all finite dimensions. The two minima are taken separately.

\pdfbookmark[3]{Corollary 7.3. Dimension and period of cycles}{cycles}
\begin{cor}[Dimension and period below the threshold]\label{cor:cycles}
There is an $\eta>0$ depending only on $P$ such that, for every sufficiently small $\delta>0$ and every
\[
 P'\in\mathcal W_\delta
 =\{P'\in\mathcal U:\|P'-P_{h_*-\delta}\|_\infty\le\eta\delta\},
\]
one has
\begin{equation}\label{eq:cycle-scale}
 d_{\rm cyc}(P')\asymp_P\delta^{-1/5},\qquad
 K_{\rm cyc}(P')\asymp_P\delta^{-1/5}.
\end{equation}
One cycle meets both upper bounds. For a sufficiently small $c_P>0$, one has $R_d(P')<1$ for every $d\le c_P\delta^{-1/5}$, with arbitrary initial pairs.
\end{cor}

For every fixed dimension $d$, there are open sets where $R_d<1$ and a higher dimension admits a cycle. The same holds in relative neighborhoods at condition number $1/\rho$.

On the central path, \cite[Theorems~3.10(i) and 4.5]{pv3} gives cycles of each least period $N\ge C/\delta$ and spectral localization. Here we bound the \emph{shortest} period. For dimension we test rank at each anchor, since cyclic averaging can raise Gram rank from one to six on a scalar orbit~\cite[pp.~3--4]{tangrobust}. See also~\cite[Section~5]{fotopoulos} for mixed harmonics, \cite{tangrobust} for robust minimum dimensions four and six, and~\cite{tangphase} for phase behavior at a period-$21$ threshold.

\subsection{Starting from rest}\label{sec:rest}
Suppose now that $x_{-1}=x_0\ne0$. For each $P'$ define
\[
 \begin{aligned}
 A^x_{n,d}&=\sup\frac{\|x_n\|}{\|x_0\|},&
 A^s_{n,d}&=\sup\frac{\|s_n\|}{\|s_0\|},\\
 R^v_d&=\limsup_{n\to\infty}(A^v_{n,d})^{1/n},&
 Q^v_d&=\inf\{n\ge1:A^v_{n,d}<1/2\}
 \end{aligned}
\]
for $v\in\{x,s\}$, with the suprema over the corresponding centered objectives and starts from rest. All times are integers. A later pair need not be at rest, so we use upper root limits. Convergence in phase to a cycle $(y_i)$ of period $K$ means $x_{nK+i}\to y_i$ for each $0\le i<K$.

\pdfbookmark[3]{Corollary 7.4. Starting from rest}{fromrest}
\begin{cor}[A common lower bound at all times from rest]\label{cor:rest}
For all sufficiently large $d$ and all $P'\in\mathcal B_d$, both $v=x$ and $v=s$ satisfy
\[
 1-R^v_d(P')\asymp_P D_d^{-5},\qquad Q^v_d(P')\asymp_P D_d^5.
\]
For each such $d,P'$ there are a single objective, a start from rest and a radius $0<r<1$ with $1-r\le C_P D_d^{-5}$ such that
\begin{equation}\label{eq:rest-bound}
 \min\left\{\frac{\|x_j\|}{\|x_0\|},\frac{\|s_j\|}{\|s_0\|}\right\}
 \ge\frac{r^j}{\sqrt{3.97}}\qquad(j\ge0).
\end{equation}
For small $\delta>0$, uniformly over $\mathcal W_\delta$, the least dimension allowing nonconvergence to the minimizer from rest is $\asymp_P\delta^{-1/5}$. The order is unchanged if we require~\eqref{eq:rest-bound} with $r=1$ and convergence in phase to a cycle on the same objective.
\end{cor}

For a finite feasible spectrum, Pasechnyuk-Vilensky and Takáč~\cite[Corollary~4.8]{pv1} give a realization from rest with a positive prefactor. Applied to the slow spectra of Appendix~\ref{app:qlower}, this already gives the root-rate order at the exact tuning. A prefactor below $1/2$ gives no lower bound on the first half-contraction time. We use their additional scalar coordinate~\cite[Lemma~A.8]{pv2} with a uniform estimate at the initial query. The strict inequality $1/\sqrt{3.97}>1/2$ is what permits the same trajectory to control every time up to a fixed multiple of $D_d^5$.

\subsection{How the two scales arise}
The direction in which one chooses the denominator matters. To bound the distance $b_d$, first fix the available dimension and take the largest admissible upper denominator $q$ with $2(q-1)+1\le d$. A height change of order $q^{-5}$ then suffices for a cycle. To bound $K_{\rm cyc}$, first fix the height change $\delta$ and take the first upper denominator above a sufficiently large multiple of $\delta^{-1/5}$. The period divides $2q$. Bounded ratios of successive upper denominators make both choices sharp in order.

We reserve one dimension in the choice of $q$ so that the slow orbit can also start from rest. The first two rows use a superposition of rotations. The last row changes the initial gradient on those planes and adds a scalar coordinate that decays to zero.
\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lll@{}}
\toprule
Trajectory & Radius on each plane & Dimension at most\\
\midrule
Slow orbit in $\mathcal B_d$ & $1-A_0(\|P'-P\|_\infty+q^{-5})$ & $2(q-1)$\\
Cycle in $\mathcal W_\delta$ & $1$ & $2(q-1)$\\
Start from rest & As in the corresponding row & $2(q-1)+1$\\
\bottomrule
\end{tabular}
\end{center}
The converse in both cases is the same finite-prefix estimate. Appendix~\ref{app:forced} proves~\eqref{eq:box-block} by treating the change of parameters as a forcing, retaining the original convex interpolation inequalities. Appendices~\ref{app:common-wave} and~\ref{app:two-scales} give the constructions and finish Theorem~\ref{th:radii} and Corollary~\ref{cor:cycles}. Appendices~\ref{app:rest-lift} and~\ref{app:rest-conclusion} prove the bound at the initial query and conclude Corollary~\ref{cor:rest}.

\paragraph{Verification materials.}
The Lean~4.28.0 supplement (release v3.2.1) contains formal proofs of Theorem~\ref{th:cantor} and of Theorems~\ref{th:main} and~\ref{th:spectrum} at the exact golden tuning. Theorem~\ref{th:quintic} follows by specializing Theorem~\ref{th:cantor} at $\tau_*$. The general state-space criterion (Theorem~\ref{thm:A}), the finite interpolation test in Appendix~\ref{app:finite}, Section~\ref{sec:discussion} and Appendix~\ref{app:nearby} are outside the scope of this release. The source archive and checksum are available at
\url{https://github.com/peiyuan0320-sys/cantor-critical-heavy-ball-lean/releases/tag/v3.2.1}.

The separate Python and JavaScript programs described in \nolinkurl{anc/README.md} check finite enclosures and identities, including the arithmetic in Appendices~\ref{app:root}--\ref{app:even} and~\ref{app:arith} and selected algebraic identities in Appendix~\ref{app:nearby}. These computations do not prove continuation to the whole Cantor family or determine a numerical depth for the cylinder.

\clearpage
\appendix
\section{Enclosing the common physical root}\label{app:root}

Throughout this appendix $E(v)=\exp(2\pi i v)$, $\alpha=G(0)$, and $P=G/\alpha$. Write $Z$ for the integer zeros of $P$ and $S=\Z\setminus Z$. Each displayed decimal bound denotes a rational number. The finite sums below use outward error bounds. The estimates following the sums account for all omitted modes.

\subsection{Residuals and tails}
Write $r_n=\widehat{R_0}(n)$ for the Fourier coefficients of the windowed extension, $q_n=r_n/P'(n)$ on $Z$, and $D_j=\sum_{n\in Z}n^j q_n$. Pairing the positive and negative nonzeros of $P$ gives
\begin{align*}
 h_n&=-1/n+2n\sum_{k>0,\ k\in S} P(k)/(k^2-n^2)\,,\\
 \mathcal{E}&=\left(D_0,\ r_0+\sum_{n\in Z}q_n/n,\
              \sum_{k\in S}r_k-\sum_{n\in Z}q_n h_n-1\right).
\end{align*}
These are exactly the zero moment, missing lag-one coefficient and total-mass conditions. The zero Fourier mode of the kernel contributes $-1/n$ to $h_n$. Since $\alpha\ge\tau$ and $\sum G(k)=1$, we have $\sum P(k)\le1/\tau<2.618034$ and $|h_n|<3$.

Set $N=2048$, $L_{\rm cert}=4096$ and $B_0=16384$. To enclose $P(k)$ and $P'(n)$ up to $L_{\rm cert}$, form the two positive integer roots per index $j$ using $t_j=\lfloor(3j+\lfloor\sqrt{5j^2}\rfloor)/2\rfloor$ and $t_j+1$. Multiply the factors for $j\le10^4$ directly, replacing the vanishing factor at a positive root $n$ by $-2/n$. The derivative at $-n$ has the opposite sign. For larger $j$, expand the logarithm to order twelve in the inverse squared roots. Sum the twelve power tails through $H_0=2^{20}$ in blocks of 32768 indices. For the uncomputed inverse powers of order $2m$ the lower and upper integral bounds are
\begin{equation*}
 \frac{2}{q_+(2m-1)(q_+(H_0+1)+1)^{2m-1}},
 \qquad \frac{2}{q_-(2m-1)(q_-H_0-1)^{2m-1}},
\end{equation*}
where $q_-=2.6180339887498948<1/\tau<q_+=2.6180339887498949$. With $\rho=n^2/(10^4q_- -1)^2$, the omitted logarithmic terms contribute at most $2(10^4q_- -1)\rho^{13}/[325q_-(1-\rho)]$. A degree-27 exponential series on $[-1/2,1/2]$ followed by repeated squaring converts these bounds back to products.

For the remaining modes the certificate uses $1/P(k)<10^6(|k|+4)^4$ for $k\in S$ and $1/|P'(n)|<10^6(|n|+4)^4$ for $n\in Z$. One can also use the smaller global bounds derived in Appendix~\ref{app:even} without using the physical parameters. On the complex disks of radius $1/20$ around the real support of the window, $\real e>.09$ and $|\sin\pi u|>.58$. The rational formula for $R_J$ bounds its parameter derivatives of orders zero through four by $U=100,2000,10^5,6\cdot10^6,5\cdot10^8$, respectively. With $\delta=.4$, set
\begin{equation*}
 C(U)=\frac{180U(1+\delta)(1+8\delta^2)^{44}44!}
 {(2\cdot3.14159\cdot.05)^{44}}\,.
\end{equation*}
The beta window has 44 continuous derivatives across its joins. Cauchy's inequality on each piece, the bound $|y(1-y)|\le1/4+2\delta^2$ on the scaled disks, and 44 integrations by parts bound every coefficient by $C(U)|n|^{-44}$ for $n\ne0$. Aliasing at $|n|\le N$ from the $B_0$-point transform costs at most $4C(U)/(B_0-N)^{44}$ per coefficient. Each of the three linear functionals has a remaining tail at most $10^7C(U)(1+4/N)^4 N^{-39}/39$. For $D_1$ replace $N^{-39}/39$ by $N^{-38}/38$.

There is a second tail in $h_n$. Put $b_\infty=\sum_{k>L_{\rm cert}}P(k)$, where only positive indices occur. Bound it by $(2.618034-1)/2$ less the computed lower mass of the positive head. Expanding $(k^2-n^2)^{-1}$ around $k^{-2}$ before summing over the roots bounds its effect on the mass equation by
\begin{equation*}
 \frac{2b_\infty}{L_{\rm cert}^2}
 \left(\left|\sum_{n\in Z,\ |n|\le N} n q_n\right|
 +\frac{\sum_{n\in Z,\ |n|\le N}|n^3q_n|}{L_{\rm cert}^2-N^2}\right).
\end{equation*}
The common sign of the kernel tail preserves cancellation in the first sum. To control arithmetic error, compute the window by positive binomial sums and the trigonometric data by reflection and degree-49 Taylor series. The sample errors propagate as complex disks. Parseval bounds the action of their root-mean-square radii on a finite row by its Euclidean norm. For the normalized transform we assume extended precision with unit roundoff at most $2^{-63}$. The wide-precision checks require NumPy's \texttt{longdouble} to have \texttt{nmant} at least 63 and \texttt{maxexp} at least 16384; an implementation using binary64 does not suffice. Keep the assertions enabled (see \nolinkurl{anc/m1/ancillary/README.md}). Under these conditions the transform error contributes at most $5000\,2^{-63}\|\mathrm{samples}\|_\infty$ in that norm for up to fifteen butterfly stages. The aliasing error uses the row's $\ell^1$ norm.

\subsection{Contraction and physical inversion}
At the rational center $\xi_0=(.982999519082,.321811414668,1.327865594296)$, use the preconditioner
\begin{equation*}
 J_{\rm pre}=\begin{pmatrix}
 -.02680072&-1.98946796& .97304618\\
 .94510649&-1.27105389& .86860207\\
 -1.99772821&-.57174052&.58594285
 \end{pmatrix}.
\end{equation*}
With $h_b=5\cdot10^{-7}$, evaluate the derivatives through order three at $\xi_0$ and use the fourth-derivative enclosure with the factor $(3h_b)^3/6$ for the Jacobian remainder. For the finite part one may bound each fourth parameter derivative of $R_0$ on the real axis by $10^4$. Indeed on the window support $e>.31$, $s>.70$, $c<.33$ and $zR_J=(cx+\ii c^2x^2/s)/e-\ii e/s$. With $j=0,1,2$ derivatives in $c$, the bound is $(4-j)!\,\partial_c^j(c+c^2/.70)/.31^{5-j}$, and higher $c$ derivatives vanish. The three absolute row sums of $I-J_{\rm pre}\mathcal{E}'(\xi)$ on the box are less than $(.000290,.000352,.000376)$. For $\xi\mapsto\xi-J_{\rm pre}\mathcal{E}(\xi)$ the three image radii about $\xi_0$, divided by $h_b$, are less than $(.102,.323,.562)$. Thus the map takes the closed box strictly into itself and contracts it. The norm estimate makes $J_{\rm pre}\mathcal{E}'(\xi)$ invertible, hence $J_{\rm pre}$ itself is invertible and the fixed point is a zero. A second test, with $N=1536$ and $B_0=32768$, bounds $|(J_{\rm pre}\mathcal{E})_j-(\xi-\xi_0)_j|/h_b$ by $(.095460,.236946,.384946)$ on the respective pairs of faces. The opposite signs also give existence by the Poincar\'e--Miranda theorem. Both tests use the same kernel enclosures.

For the physical inversion let $f(t)=(t^2-1-2at)(1+2d_0t)-c^2t^2$. At $t=2.41397$ and $2.41400$ the eight corners of the box give strictly opposite signs, since $f$ is affine separately in $a,d_0$ and decreases with positive $c$. On this interval
\begin{equation*}
 f'(t)=(2t-2a)(1+2d_0t)+2d_0(t^2-1-2at)-2c^2t>20\,.
\end{equation*}
Comparing $1+2d_0t$ with the squares of the proposed endpoints, then bounding $ct/K_0$, gives $2.72228<K_0<2.72231$ and $.28536<m_0<.28537$. Substitution in~\eqref{eq:physical}, using $1-\beta=2/(K_0+1)$, gives $.46268<\beta<.46272$, $.0122<\mu<.0125$ and $2.6061<L<2.6068$. The three real Jury tests for this monic quadratic are $1-\beta>0$, $\ell>0$ and $2+2\beta-\ell>0$. Over the entire segment the respective margins exceed $.53728$, $.0122$ and $.31856$. Continuity of the roots as a multiset and compactness of the curvature interval give $\rho_q<1$.

\section{Positivity of the lag law and the full-circle sign}\label{app:sign}

\subsection{Positive weights}
At the root~\eqref{eq:root}, $D_0=0$ cancels the leading term of the Green correction. For every $k\in S\setminus\{0\}$,
\begin{equation*}
 k^2l_k/P(k)=k^2r_k/P(k)-\sum_{n\in Z}knq_n/(k-n)\,.
\end{equation*}
The moment enclosures, rounded outwards, give $D_1<-1.632088$, $|D_2|<.504$ and $\sum |n|^3|q_n|<7{,}853{,}905$. For $m=0,1,2,3$ the tail of $\sum |n|^m|q_n|$ past $K$ is at most
\begin{equation*}
 T_m(K)=2.00001\cdot10^6\,C_* (1+4/K)^4 K^{m-39}/(39-m),
 \qquad C_*=1.000001C(100).
\end{equation*}
For $1\le |k|\le8192$ the signed sum over $|n|\le2048$ and the error $|k|T_1(2048)$ give $k^2l_k/P(k)>.30405$. For $|k|>8192$ use $kn/(k-n)=n+n^2/k+n^3/[k(k-n)]$. The last term summed over $|n|\le|k|/2$ costs at most $2\sum |n|^3|q_n|/k^2$. The remaining terms cost at most $T_3(|k|/2)/|k|$, since $k$ and $n$ are distinct integers. With $K=8192$ we thus obtain, for every good $|k|>K$,
\[
 \frac{k^2l_k}{P(k)}\ge 1.632088-\frac{.504}K-\frac{2\cdot7{,}853{,}905}{K^2}
 -\frac{T_3(K/2)}{K}-10^6 C_*(K+4)^4K^{-42}>1.39796.
\] The same bounds yield $l_k=O(P(k)/k^2)$. This decay, $\sum P(k)<\infty$, and the exact mass equation make $\lambda_{1+2k}=l_k$ a probability with a finite second moment.

\subsection{At the two edges of the contact arc}
Write $z=\ee^{\ii \pi u}$, $\widehat H=g+\ii\sin(\pi u)$, and $\widehat S=\real[\widehat H(1-\Phi)]$. The Green identity gives $\widehat S=0$ on $J$. At either endpoint $b$ put $L_b(v)=\sum q_n \Rot(nv)/(2\pi \ii  v)$ and $L_b(0)=D_1$. Variation of constants in the Green identity gives on the exterior side
\begin{equation*}
 \widehat S=(1-W)g-4\pi^2\int_b^u\frac{B(v)}{\alpha} (u-v)
      \real[\widehat H z L_b(u-v)]\,dv .
\end{equation*}
The product $(u-v)\,dv$ has the same outward orientation at both ends. To derive the integral, solve the equation for $Y_n$ with integrating factor $\Rot(-nu)$ starting at $b$. Its homogeneous part cancels the missing mode $r_n\Rot(nu)$. The forced part contributes $-2\pi\ii\int_b^u(B(v)/\alpha)\sum_n q_n\Rot(n(u-v))\dd v$ to $\phi-R_0$, giving the displayed negative term in the slack. From $D_0=0$ we have $L_b(v)=\sum n q_n\int_0^1\Rot(nvt)\,dt$. Thus $|L_b''|\le (2\pi)^2\sum |n|^3|q_n|/3$, and uncertainty in the coefficients costs at most their absolute first-moment error. Linear interpolation on the $32768$-point grid, including the exact limiting value enclosure at zero, gives $-1.773<\real L_b<-1.6200$ and $|\imag L_b|<.0351$ for $|v|\le.03$. Here $\real(\widehat H z)<-1/3$ and $|\imag(\widehat H z)|<3/2$, so $\real(\widehat H z L_b)>1/3$.

For $\delta=|u-b|\le7/1024$ the cutoff equals one, and $B$ is positive in the open interval of integration. For $7/1024\le\delta\le.03$, the integral of $(B/\alpha)(u-v)\,dv$ increases with $\delta$. At $\delta_0=7/1024$ its value is
\begin{equation*}
 \delta_0^2/2+2\real\sum_{k>0}P(k)\Rot(k\tau)
 \frac{\Rot(-k\delta_0)-1+2\pi \ii  k\delta_0}{-4\pi^2 k^2}
 >3.76535\cdot10^{-7}\,.
\end{equation*}
The terms with $k>4096$ cost at most twice their remaining positive mass times $2/(4\pi^2\,4096^2)+\delta_0/(2\pi\,4096)$. Since $g<1.004$ and $1-W\le(16/25)^{44}$, the integral dominates the cutoff term throughout the second interval.

\subsection{The remaining outer arcs}
For $|x|\ge447/1000$ use the following certified parts of eight directed weights:
\begin{center}
\begin{tabular}{c|rrrr}
$n$&$-1$&$3$&$-7$&$9$\\
$b_n$&.82264&.16794&.00408&.00420\\[2pt]
$n$&$-17$&$19$&$-23$&$25$\\
$b_n$&.000240&.000245&.000076&.000077
\end{tabular}
\end{center}
Let $\rho=1-\sum b_n$, and set $\bar g=.98302+c_bx-1.32784x^2$ with $c_b=.32179$ on the left and $.32184$ on the right. Each row $\ell_n(g)=g(1-\cos n\theta)+\sin\theta\sin n\theta$ increases with $g$, as does the residual upper envelope $g+\sqrt{g^2+1-x^2}$. Thus an upper bound for $\widehat S$ is $-U+\rho\sqrt{\bar g^2+1-x^2}$, where $U=-\sum b_n\ell_n(\bar g)-\rho\bar g$. Chebyshev recurrence makes $U$ a rational polynomial. Exact division gives $T_{\rm B}=(U^2-\rho^2(\bar g^2+1-x^2))/(1-x)$. If $p(l+(h-l)y)=\sum_j d_jy^j$ has degree $D$, its Bernstein coefficient at $i$ is $\sum_{j=0}^i d_j\binom{i}{j}/\binom{D}{j}$. All these operations use rational numbers. The lowest Bernstein coefficients on the two full bands have the following lower bounds after multiplication by $10^{14}$:
\begin{equation*}
\begin{array}{c|rr}
 &U\ (\deg 27)&T_{\rm B}\ (\deg 53)\\ \hline
 [-1,-447/1000]&230345639878&347012417\\
 {}[447/1000,1]&1153596000&68046830
\end{array}
\end{equation*}
Positivity of $U$ justifies squaring, and positivity of $T_{\rm B}$ gives strict negativity for $x<1$. At $x=1$ the total mass is one. The two ranges overlap since $\cos(\pi(\tau-.03))>.448$. Conjugation covers the lower semicircle.

\section{Arithmetic for every even lag}\label{app:even}

For the pairing in~\eqref{eq:pairs} write $A_v=\real V(v)$, $I_v=\imag V(v)$, and $u_j=\{j\tau\}$. The functions $A_v$ and $I_v$ are even and odd, respectively, under $v\mapsto1-v$. The oriented difference that must be positive is
\begin{equation}
 \frac{Q(0)-Q(t)}{2C_{\rm G}}
 =\sum_{j\ge1}\frac{F_{\rm G}(u_j)}{j^2}
 \big[A_{u_j}(1-\cos 2\pi jt)+I_{u_j}\sin 2\pi jt\big]\,.
 \label{eq:evenarith}
\end{equation}
Here $G(j)=C_{\rm G} F_{\rm G}(u_j)/j^2$ for $j\ne0$, $C_{\rm G}=\alpha/D_{\rm G}>0$, and $F_{\rm G}(1/2)=1$. The sign of the sine term distinguishes the two directions. We derive its coefficient enclosure before bounding the two sides simultaneously.

\subsection{The exact rotation samples}
Put $L_{\rm prod}(v)=\lfloor v\rfloor\lceil v\rceil/v^2$ for $v\ne0$. Comparing the product for $P$ with Euler's product for $(\sin(\pi\tau z)/(\pi\tau z))^2$ makes $F_{\rm G}(r)$ proportional to
\begin{equation*}
 F^{\rm G}_{\rm prod}(r)=\sin^2(\pi r)\prod_{\ell\in\Z}L_{\rm prod}((\ell-r)/\tau)\,.
\end{equation*}
Indeed, evaluate the quotient at a nonzero integer $j$, separate each moved pair from its double root $m/\tau$, insert the factor $L_{\rm prod}(-j)=1$, and shift the index by $\lfloor j\tau\rfloor$. The two tails converge separately. Their logarithms have leading term $(1-2\{v\})/v$ at nonintegers and zero at integers, with $O(v^{-2})$ remainder. The partial sums of the centered sawtooth are $O(\log m)$ for the golden rotation, by the interval count below and integration over level sets. Abel summation therefore permits the shift. At integer arguments use the actual values of $L_{\rm prod}$. Thus $F_{\rm G}=F^{\rm G}_{\rm prod}/F^{\rm G}_{\rm prod}(1/2)$ on $J$. The product normalization in Appendix~\ref{app:bt:complement} differs by a constant factor before division by the value at $1/2$.

Off the active band set the products $F_{\rm G}A_v$ and $F_{\rm G}I_v$ to zero. No evaluation of $1/e$ at its poles is needed there. On $[\tau,1/2]$ sweep from right to left. A breakpoint $r=\{-j\tau\}$ has right, point and left numerators $j(j-1),j^2,j(j+1)$. Thus multiply the right value by $j/(j-1)$ at the point and by $(j+1)/(j-1)$ beyond it. At $j=-1$ retain half the right value, then set the table to zero outside the support. The logarithmic derivatives of the continuous factors in the symmetric product tend uniformly to zero between jumps, since $2\pi\cot(\pi r)+2\sum_{|\ell|\le m}(\ell-r)^{-1}=O(1/m)$. The truncated table $F_{{\rm G},m}$ with $|j|\le m$ satisfies the uniform error bound
\begin{equation}
 |\log(F_{\rm G}/F_{{\rm G},m})|\le 32(\log(\ee m)+1)/m
 \quad\text{on }[\tau,1-\tau]\,.
 \label{eq:goldjump}
\end{equation}
For a block of a continued-fraction denominator the rotation differs from a translated uniform grid by displacements of one sign and length less than one grid spacing. The count of an interval differs from its expected count by at most two. The Fibonacci expansion of any block length $n$ splits it into at most $2\log(\ee n)$ such blocks. Two reflected intervals thus have count difference at most $8\log(\ee n)$. Pair the jumps of $j$ and $-j$ and sum these count differences against successive differences of $\log((j+1)/(j-1))$, at most $2/j^2$ for $j\ge2$. Abel summation, with at most $2/m$ for a partial endpoint jump, gives~\eqref{eq:goldjump}.

An independent normalization follows from the same sweep. For any nonzero integer $n$ write $\rho=n\tau-\operatorname{round}(n\tau)$. At an integer root exactly one root pair vanishes. Differentiating its numerator gives $\operatorname{sgn}(\rho)$, and dividing out the missing denominator gives $\tau^2/\rho^2$. On $0<r<\tau$ put
\begin{equation*}
 D(r)=\frac{\tau^2\sin^2(\pi r)}{r^2 F^{\rm G}_{\rm prod}(1/2)}
       \prod_{\ell\ne0} L_{\rm prod}((\ell-r)/\tau).
\end{equation*}
Use the one-sided limits at $0,\tau$ and continue the jump recursion from $D(\tau-)=F_{\rm G}(\tau)$. Write $D_{\rm G}=D(0)$. The original product and its derivative then give $n^2P(n)=F_{\rm G}(|\rho|)/D(0)$ on $S\setminus\{0\}$ and $n^2P'(n)=\operatorname{sgn}(\rho)D(|\rho|)/D(0)$ on $Z$. With $10^6$ jumps and $2^{64}$ fixed-point scaling, the remaining relative enclosure factor from~\eqref{eq:goldjump} is $1.00052$. Exact ordering and outward recurrence yield $.70<F_{\rm G}<1.61$ on the active band, $.61<D<2.12$ and $1.277<D(0)<1.280$. In particular
\begin{equation*}
 .54<n^2P(n)<1.27\quad(n\in S\setminus\{0\}),\qquad
 .47<n^2|P'(n)|<1.67\quad(n\in Z).
\end{equation*}
Summing the first million terms of $\sum_{j>0}F_{\rm G}(u_j)/j^2$ and bounding the rest by $1.61/10^6$ gives $.768<\alpha/(1-\alpha)<.772$, since the ratio equals $D(0)/(2\sum_{j>0}F_{\rm G}(u_j)/j^2)$. The physical multiplier $4\beta/d_0$ gives $1.070<M_\nu<1.077$.

\subsection{Away from zero}
Both parameter boxes used below contain the entire cube in~\eqref{eq:root}. On the parameter box $[.981,.985]\times[.320,.324]\times[1.326,1.330]$ the active band satisfies $A_v>.72$ and $|I_v|<.61$. Hence $A_v-\sqrt{A_v^2+I_v^2}>-.24$. Beyond $n$ terms the right side of~\eqref{eq:evenarith} is bounded below by the partial sum minus $.24\sup F_{\rm G}/n$ at every phase.

Take $\ell=2,\ldots,16$ and $n=12\cdot2^\ell$. Partition $[2^{-\ell},2^{1-\ell}]$ into 64 closed cells of width $w=2^{-\ell}/64$. The jump table with index cutoff $2^{20}$ and $2^{90}$ fixed-point recursion bounds $F_{\rm G}$ by its numerical value with relative tolerance $.004$ and gives $\sup F_{\rm G}<1.605$. The coefficient enclosures must include the product of the weight and symbol errors. To see the budget directly, write $s=\sqrt{1-x^2}$, $A=e-c(1+c)x^2/e$, and $I=-(1+c)xs/e$ on the active band. Here $|x|<.365$, $e>.803$ and $|xs|<.341$. At fixed $x$, differentiation with respect to the three parameters gives
\begin{align*}
 |\partial_a A|+|\partial_c A|+|\partial_{d_0} A|
   &=(1+x^2)\left(1+\frac{c(1+c)x^2}{e^2}\right)
        +\frac{(1+2c)x^2}{e}<1.55,\\
 |\partial_a I|+|\partial_c I|+|\partial_{d_0} I|
   &=|xs|\left(\frac{1}{e}+\frac{(1+c)(1+x^2)}{e^2}\right)<1.27.
\end{align*}
The three parameters differ from the midpoint by at most $.002$ each. Thus, for the exact midpoint values $A_0,I_0$, we have $|A-A_0|<.0031$ and $|I-I_0|<.0026$. If $\widehat{F_{\rm G}}$ is the tabulated weight, then $|F_{\rm G}-\widehat{F_{\rm G}}|\le .004\,\widehat{F_{\rm G}}$, and
\begin{align*}
 |F_{\rm G}A-\widehat{F_{\rm G}} A_0|&\le \widehat{F_{\rm G}}\big(1.004\cdot.0031+.004|A_0|\big),\\
 |F_{\rm G}I-\widehat{F_{\rm G}} I_0|&\le \widehat{F_{\rm G}}\big(1.004\cdot.0026+.004|I_0|\big).
\end{align*}
The rounded midpoint evaluations $A_{\rm num},I_{\rm num}$ differ from $A_0,I_0$ by less than $10^{-7}$: the phase enclosure and trigonometric error below give errors of less than $2\cdot10^{-9}$ in $x,s$, and the sum of the absolute $x,s$ derivatives of each expression is less than $10$ on the corresponding enlarged ranges. These estimates, with the remaining slack in the displayed budgets, give the implemented errors $\widehat{F_{\rm G}}(.0035+.0041|A_{\rm num}|)$ and $\widehat{F_{\rm G}}(.0032+.0041|I_{\rm num}|)$. Let $a_j$ be the lower enclosure of $F_{\rm G}(u_j)A_{u_j}/j^2$ and $i_j\pm e_j$ the enclosure of $F_{\rm G}(u_j)I_{u_j}/j^2$. At each cell center $t_c$ evaluate
\begin{align*}
 L_c={}&\sum_{j\le n}a_j(1-\cos2\pi jt_c)
       -\left|\sum_{j\le n}i_j\sin2\pi jt_c\right|
       -\sum_{j\le n}e_j|\sin2\pi jt_c|,\\
 L_{\rm cell}={}&L_c-\pi w\sum_{j\le n}j(a_j+|i_j|+e_j)
       -.24\sup F_{\rm G}/n-\epsilon_{\rm num}\,.
\end{align*}
The computation rounds the Lipschitz constant $2\pi\sum j(a_j+|i_j|+e_j)$ upward using $6.284\sum j(a_j+|i_j|+e_j)+10^{-10}$ before multiplying by the half-width. Absolute values give a common lower bound for both orientations. The trigonometric lookup begins with a 120-bit Machin--Taylor rotation, followed by linear interpolation on $2^{16}$ cells. The interpolation error is less than $1.2\cdot10^{-9}$. The implementation deducts $3\cdot10^{-9}\sum(a_j+|i_j|+e_j)+3\cdot10^{-14}(1+\#\text{ retained terms})$, using the full precomputed coefficient sum in the first term. The lowest $L_{\rm cell}/t_c$ across 960 cells exceeds $.00781$ (the minimum of the integer floors after multiplication by $10^6$ is 7812). Since $|t|/t_c\le130/129$ in each cell, the right side of~\eqref{eq:evenarith} exceeds $.0077|t|$ for $2^{-16}\le |t|\le1/2$.

\subsection{Arbitrarily small phases}
For $K_{\rm cusp}=4{,}000{,}000$, round the jump table outward at scale $2^{58}$. The integer-part formula $\lfloor m\tau\rfloor=\lfloor(3m-\lfloor\sqrt{5m^2}\rfloor-1)/2\rfloor$ for $m>0$ orders the 944272 active events. Their keys differ by at least two fixed-point units. The state width is less than $10^{-9}$ and the largest gap in keys, rescaled to the unit interval, is below $1/300000$. On each constant piece of $F_{{\rm G},K_{\rm cusp}}$ integrate the real coefficient at the nominal parameters $(.983,.321810,1.327865)$ by the trapezoidal rule. Here $|A_v''|<150$, so a piece of width $h$ contributes quadrature error at most $150h^3\sup F_{{\rm G},K_{\rm cusp}}/12$. The directed arithmetic includes endpoint and trigonometric errors. On the box of radius $.0002$ around these parameters the uniform errors in $F_{\rm G} A_v$ and $F_{\rm G} I_v$ relative to the nominal table are $E_R=.0008$ and $E_I=.00062$.

Put $m_A=\int F_{\rm G} A_v\,dv$ and $d_I=\sum_{j\ge1}F_{\rm G}(u_j)I_{u_j}/j$. Denote by $S_R(k),S_I(k)$ the first $k$ sums of $F_{\rm G}(u_j)A_{u_j}-m_A$ and $F_{\rm G}(u_j)I_{u_j}$. Oddness gives the second summand zero mean. In the nominal table the corresponding prefix magnitudes are at most 6 and 4 up to $K_{\rm cusp}$. The nominal mean exceeds $.278-10^{-8}$. The nominal weighted drift $\sum_{j\le K_{\rm cusp}}F_{{\rm G},K_{\rm cusp}}(u_j)I^{\rm nom}_{u_j}/j$ has magnitude below $.367+10^{-7}$. For $k\ge K_{\rm cusp}$ and $s_k=\log(\ee k)$ the exact bounds are
\begin{equation*}
 |S_R(k)|\le28s_k^2+135s_k,\qquad |S_I(k)|\le17s_k^2+94s_k.
\end{equation*}
Indeed~\eqref{eq:goldjump} gives $\|F_{\rm G}-F_{{\rm G},k}\|_\infty\le60s_k/k$ and $\sup F_{{\rm G},k}<1.62$. The sum of the jump magnitudes bounds $\operatorname{Var}F_{{\rm G},k}\le6.8s_k$. Apply the interval count to $F_{{\rm G},k} A_v,F_{{\rm G},k} I_v$ by level sets, with variations of $A_v,I_v$ at most 2 and 3 on the active band. Adding back the uniform replacement error gives the two displayed prefix bounds and proves convergence of $d_I$.

Use $T_R,T_I$ for the following upper bounds on the integrals of these prefix envelopes against $x^{-2}\,dx$ on $[K_{\rm cusp},\infty)$, and $U_R,U_I$ for the endpoint bounds on $|S_R(K_{\rm cusp})|/K_{\rm cusp},|S_I(K_{\rm cusp})|/K_{\rm cusp}$. Since $\log(\ee K_{\rm cusp})<17$ one can take
\begin{align*}
 T_R&=\{28(17^2+34+2)+135(18)\}/K_{\rm cusp},
 &U_R&=6/K_{\rm cusp}+2E_R,\\
 T_I&=\{17(17^2+34+2)+94(18)\}/K_{\rm cusp},
 &U_I&=4/K_{\rm cusp}+E_I.
\end{align*}
It follows that $m_A\ge .278-E_R-10^{-8}$ and $|d_I|\le .367+17E_I+10^{-7}+U_I+T_I$.

Let $0<s=|t|\le s_0=2^{-16}$. Subtract the mean from the real coefficients and subtract $2\pi jt$ from the sine. The constant and linear parts of~\eqref{eq:evenarith} are $\pi^2m_A s(1-s)$ and $2\pi d_I t$. The remaining two kernels as functions of $x$ are $(1-\cos(2\pi xt))/x^2$ and $(\sin(2\pi xt)-2\pi xt)/x^2$. Their derivatives divided by $s$ have absolute bounds $6\pi/x^2$ and $12\pi/x^2$, and the endpoint kernel values divided by $s$ have bounds $2\pi/x$ and $4\pi/x$. Abel summation beyond $K_{\rm cusp}$ now costs at most $6\pi T_R+2\pi U_R$ and $12\pi T_I+4\pi U_I$ after division by $s$. On the finite head use the nominal prefix bounds. The two rescaled kernels, as functions of $xs$, have variation plus terminal absolute value bounded by 50 and 280. For the cosine kernel use monotonicity on $[0,1]$ and the derivative bound $2\pi/x^2+4/x^3$ beyond one. For the compensated sine kernel split at $1/(2\pi)$, using the Taylor bound $(2\pi)^3(1/2+1/3)$ on the derivative below the split and $8\pi/x^2+2/x^3$ above. Replacement of the nominal head costs at most $2\pi^2 E_R$ and $90 E_I$. The latter bound follows by splitting at $1/s$, using $(2\pi)^3js^3/6$ below and $4\pi s/j$ above, with $K_{\rm cusp}s\le62$. Including the loss from $1-s$, the two total errors after division by $s$ are at most
\begin{align*}
 B_R&=2\pi^2E_R+300s_0+6\pi T_R+2\pi U_R+2\pi^2s_0,\\
 B_I&=90E_I+1120s_0+12\pi T_I+4\pi U_I.
\end{align*}
Use $3.14159$ for $\pi$ in positive terms and $22/7$ in subtracted terms. Rational arithmetic gives the same lower bound for both signs of $t$:
\begin{equation*}
 \frac{Q(0)-Q(t)}{2C_{\rm G} s}
 \ \ge\ \pi^2 m_A-2\pi|d_I|-B_R-B_I
 \ \ge\ \frac{5568744506357443231}{49000000000000000000}>\frac1{10}\,.
\end{equation*}
The two phase ranges meet at $s=2^{-16}$. Irrationality gives $s=\|k\tau\|>0$ for every nonzero $k\in\Z$, proving strictness for both positive and negative even rows. At $k=0$ the two sides coincide.

\section{Proof of the full-state rate criterion}\label{app:criterion}
\begin{proof}[Proof of Theorem~\ref{thm:A}]
\emph{Finite separation.} Each $Q_c$ is continuous and invariant under conjugation. Symmetric probabilities form a compact convex space in the weak topology. If the intersection of the row constraints is empty, some finite subfamily already has empty intersection. Its compact convex moment image misses the closed nonnegative orthant. A strict separating normal has nonnegative coordinates, since the orthant is unbounded in every positive coordinate direction. Testing the separator on each symmetric point pair gives the pointwise bound in part~3. Integrating this bound proves the converse.

\emph{An actual trajectory.} For $\sigma\in\Sr$ use the real Hilbert space underlying $L^2(\sigma;\C)$ with inner product $\real\int\overline uv\dd\sigma$. Take $p_k=z^k$, $s_k=Xz^k$, $y_k=Yz^k$ and $v_k=Tz^k$. Add $p_\star=v_\star=0$. The cycle integrals are exactly $\sum_{i\to j}\langle v_i,p_i-p_j\rangle$. They make the data cyclically monotone. By Rockafellar's path construction~\cite[Theorem 1]{rock}, a proper closed convex function $\varphi$ satisfies $v_i\in\partial\varphi(p_i)$ at every vertex. Indeed, take the supremum of affine path sums starting at zero, with the last edge ending at the variable argument. Closing a path back to zero bounds its value at any data point, and appending a data edge gives the subgradient inequality there.

The function $\varphi+\|\cdot\|^2/(2\Delta)$ is $1/\Delta$-strongly convex. Its conjugate $h$ is globally differentiable with $\Delta$-Lipschitz gradient. Since $y_i=v_i+p_i/\Delta$, $\nabla h(y_i)=p_i$, including the minimizer. This is the quadratic shift and conjugation used in smooth strongly convex interpolation~\cite[Theorem 4]{thg}. Set $f=h+\mu\|\cdot\|^2/2$. The resolvent identity $zX=A_\mu X-B$ now gives~\eqref{eq:model} with this one $f$. If $B\ne0$, $X$ is nowhere zero, giving $\|s_N\|=r^N\|s_0\|>0$. Restrict $f$ to the real span of the $m$ initial components and the first $N$ gradients. Every query and state in the prefix stays in that span, and orthogonal projection fixes the gradients used in the recursion. This proves the dimension bound and $M_N\ge r^N$ for every $N$. If $B=0$, then $R=\rho(A)$ and the minimizer two-edge cycle alone has constant symbol $-1/\Delta$.

\emph{A strict certificate controls the full state.} Write $h=f-\mu\|\cdot\|^2/2$, $p=\nabla h(y)$, and denote multiplication at time $k$ by $r^{-k}$ with a check. The residual input is normalized as $u_k=\check p_k/\Delta$. The causal feedback on the weighted query has the form $\check y=\mathcal G u+y^0$, with scalar transfer $G(w)=\Delta Y(rw)$ and free response $y^0_k=C(A_\mu/r)^k s_0$. Stability of the entire matrix $A_\mu/r$ gives a strictly causal summable impulse response and $\|y^0\|_{\ell^2}\le c\|s_0\|$, uniformly in $d$.

For a one-sided sequence $v$ define $(\mathcal D v)_k=r^{-k}\nabla h(r^k v_k)/\Delta$. This causal map fixes zero and is nonexpansive on each prefix. Let $K=\sum_j\lambda_j K_{c_j}$. For any $v\in\ell^2$ and $u=\vartheta\mathcal D v$, $0\le\vartheta\le1$, set $h_\vartheta=\vartheta h$, $y_k=r^k v_k$, $p_k=\Delta r^k u_k=\nabla h_\vartheta(y_k)$, and $q_k=y_k-p_k/\Delta=r^k(v_k-u_k)$. The function $h_\vartheta$ is convex and $\Delta$-smooth, so the shifted conjugate $\varphi_\vartheta=h_\vartheta^*-\|\cdot\|^2/(2\Delta)$ is convex and $q_k\in\partial\varphi_\vartheta(p_k)$. Since $\nabla h_\vartheta(0)=0$, this graph also contains the minimizer vertex $(p_\star,q_\star)=(0,0)$. Fill all negative times with that vertex. Translating each cycle by an integer $t$, multiplying by $r^{-2t}$ and summing gives
\begin{equation*}
 \int_\T\real\big\langle \widehat{v-u}(w),K(w)\widehat u(w)\big\rangle_{\C^d}\,|dw|/(2\pi)\ge0\,.
\end{equation*}
Here hats denote the Fourier transform with kernel $w^{-k}$ and the complex inner product conjugates its first argument. An edge contributes the pairing at equal times times $r^{2i}$ minus the pairing at offset $j-i$ times $r^{i+j}$. All translated sums converge by Cauchy--Schwarz. This proves the integral inequality on test inputs before making any summability assertion about the feedback trajectory.

The associated Hermitian multiplier and its value on the linear graph are
\begin{equation}\label{eq:iqc}
 \Pi=\begin{pmatrix}0&K/2\\\overline K/2&-\real K\end{pmatrix},\qquad
 \binom{G}{1}^{\!*}\Pi\binom{G}{1}
 =\real[(\overline G-1)K]\le-\Delta\varepsilon\,.
\end{equation}
We include the continuation argument of~\cite[Lemma C.7]{pv1}.
Write $\kappa=\Delta\varepsilon$, $k_*=\|K\|_\infty$ and
$C_*=1+\|\mathcal G\|k_*/\kappa$. Consider the causal solution
$v=\mathcal Gu+b$, $u=\vartheta\mathcal Dv$, with $b\in\ell^2$.
Strict causality determines it recursively. Whenever $v\in\ell^2$,
the prefix bound gives $u\in\ell^2$. Substitution into the integral inequality
and~\eqref{eq:iqc} yields
$\kappa\|u\|_2^2\le \real\langle\widehat b,K\widehat u\rangle_{L^2}
\le k_*\|b\|_2\|u\|_2$, hence $\|v\|_2\le C_*\|b\|_2$.

At $\vartheta=0$ this gain holds for every forcing. Suppose it holds at
$\vartheta$ and let $v'$ be the causal solution at $\vartheta+h\le1$.
For the projection $P_N$ onto times $0,\ldots,N$, change the forcing at
$\vartheta$ to $b+h\mathcal G P_N\mathcal Dv'$. The solutions then agree
through time $N$, by recursion. Hence
$\|P_Nv'\|_2\le C_*\|b\|_2+hC_*\|\mathcal G\|\|P_Nv'\|_2$.
Choose $h$ with $hC_*\|\mathcal G\|\le1/2$. The resulting bound for all
$N$ gives square summability, and the integral inequality restores the
same gain $C_*$ at $\vartheta+h$. Finitely many increments reach one.
All constants are uniform in the objective and spatial dimension. In particular $\|\check y\|_{\ell^2}\le c_1\|s_0\|$ and $\|u\|_{\ell^2}\le\|\check y\|_{\ell^2}$. The full state has free part $(A_\mu/r)^ks_0$ and forced transfer $\Delta X(rw)$, both bounded in the corresponding energy estimate. Consequently $\sum_{k\ge0}r^{-2k}\|s_k\|^2\le K_{\rm wt}\|s_0\|^2$ for a uniform $K_{\rm wt}>1$.

Restart on the same $f$ at time $j$. The absolute weighted tail $E_j=\sum_{k\ge j}r^{-2k}\|s_k\|^2$ satisfies $E_j\le K_{\rm wt}r^{-2j}\|s_j\|^2$, whence $E_{j+1}\le(1-1/K_{\rm wt})E_j$. Taking roots gives $R\le r\sqrt{1-1/K_{\rm wt}}<r$. This completes the three implications.
\end{proof}

\section{From a boundary sign to finite cycles}\label{app:radial}
We prove the radial implication used in Section~\ref{sec:rate}. Write $K(z)=1-\Phi(z)$ and $F_{\rm tr}=D_L/D_\mu$. The inputs are the sign $\real(F_{\rm tr}K)\ge0$ on $\T$, a probability on nonzero integer steps with a finite second moment, and exterior stability of both $F_{\rm tr}$ and $F_{\rm tr}^{-1}$. Both signs of step have positive probability here, including $-1$ and $3$. We keep $F_{\rm tr}$ fixed throughout the change of radius.

\subsection{Ladder heights and the boundary quotient}
Run a walk with independent steps of law $\lambda$. Discount each step by $0<s<1$. The generating function $A_s(z)$ records the height and discounted probability of the first strict ascent above zero. The function $\widetilde B_s(z)$ records the absolute height at the first weak descent to or below zero. A path that never reaches the relevant half-line contributes zero. Split each finite path at its earliest maximum. Its initial segment ends at a strict record and factors into strict ascending ladder paths. Reverse the increments of its final segment. Its terminal height is then a weak minimum, so it factors into weak descending ladder paths, including zero-height descents. Each decomposition has a unique inverse and reversal preserves its weight. Summing over all paths and lengths yields
\begin{equation*}
 \frac{1}{1-s\Phi(z)}=\frac{1}{1-A_s(z)}\frac{1}{1-\widetilde B_s(1/z)}
 \qquad (|z|=1).
\end{equation*}
Cross-multiply and let $s\uparrow1$. The coefficient sequences of the two first-passage laws converge in $\ell^1$ by monotone convergence of their masses. Remove the possible zero-height atom from the second law, putting $c_0=1-\widetilde B_1(0)>0$, $A_{\rm lad}=A_1$, $B_{\rm lad}=(\widetilde B_1-\widetilde B_1(0))/c_0$. Then
\begin{equation}\label{eq:wh}
 K(z)=c_0(1-A_{\rm lad}(z))(1-B_{\rm lad}(1/z)),\qquad
 A_{\rm lad}(z)=\sum_{i\ge1}a_i z^i,\quad B_{\rm lad}(z)=\sum_{j\ge1}b_j z^j\,.
\end{equation}
Both coefficient sequences are nonzero subprobabilities. At least one has mass one since $K(1)=0$.

The boundary quotient needs a first moment for each ladder law. For $k>0$, coefficient comparison gives $\lambda_k/c_0=a_k-\sum_{j\ge1}a_{k+j}b_j$. Take $h_N(i)=\min(i^2,N^2)$ on $i\ge0$ and choose $b_{j_0}>0$. Multiplying by $h_N(k)$ and summing bounds
\begin{equation*}
 b_{j_0}\sum_i a_i\big[h_N(i)-h_N((i-j_0)_+)\big]\le
 c_0^{-1}\sum_n n^2\lambda_n .
\end{equation*}
Indeed $h_N$ is increasing and $\sum b_j\le1$. Fatou's lemma and $i^2-(i-j_0)^2\ge i j_0$ for $i\ge j_0$ give $\sum i a_i<\infty$. Negative coefficients give $\sum j b_j<\infty$ by interchange.

If one factor has mass below one, arrange for it to be $A_{\rm lad}$. To exchange the factors, reflect the lags, replacing $K(z)$ by $K(1/z)$, and simultaneously replace $F_{\rm tr}$ by $F_{\rm tr}^{-1}$. For a mask $M$ with real coefficients, $\real[F_{\rm tr}(rz)M(z)]=|F_{\rm tr}(rz)|^2\real[F_{\rm tr}(rz)^{-1}\overline{M(z)}]$. This identity also undoes the exchange after contraction.

When both factors have mass one, their synchronous points coincide. Indeed each ladder support has the same greatest common divisor as the step support. Every height is a sum of steps. For the converse, take any steps $p>0$ and $-q<0$. The ascent law includes $p$ and the height reached by taking $-q$ followed by sufficiently many $+p$ steps for a first strict ascent. Their common divisor divides $q$. The descent law includes $q$ and the first weak descent height after $+p$ and repeated $-q$, which likewise recovers divisibility of $p$, including when the final height is zero. Thus a mass-one factor equals one on the circle exactly at the roots corresponding to this common divisor. At $w=1$, the quotient $(1-A_{\rm lad}(w))/(1-w)$ has as coefficients the tail sums of $a_i$. They are summable, and their sum is the strictly positive first moment. The same holds for $B_{\rm lad}$. Rotation extends this cancellation to each synchronous point.

It follows that
\begin{equation*}
 W_{\rm ca}(\zeta)=F_{\rm tr}(\zeta)\frac{1-B_{\rm lad}(1/\zeta)}{1-A_{\rm lad}(1/\zeta)}
\end{equation*}
is analytic in the exterior, continuous up to its boundary, and equals one at infinity. Away from any synchronous zeros its boundary real part is $\real(F_{\rm tr}K)/(c_0|1-A_{\rm lad}|^2)\ge0$, so this sign holds everywhere by continuity. At fixed $r>1$ let $t=1/r$. The Poisson kernel of the disk at modulus $t$ is at least $(1-t)/(1+t)$ and the boundary mean is one. In particular
\begin{equation}\label{eq:poisson}
 \real W_{\rm ca}(rz)\ge(1-t)/(1+t)>0\qquad (z\in\T).
\end{equation}

\subsection{Two exponential budgets}
Form $U_t(z)=c_0(1-A_{\rm lad}(tz))(1-B_{\rm lad}(t/z))$. On the circle, $\real[F_{\rm tr}(rz)U_t(z)]=c_0|1-A_{\rm lad}(tz)|^2\real W_{\rm ca}(rz)>0$ uniformly. The constant coefficient $k_0=c_0(1+\sum_i a_i b_i t^{2i})$ is positive. To determine the other signs, write $P_t$ for multiplication of Fourier coefficient $n$ by $t^{|n|}$. Then
\begin{equation*}
 P_t K-U_t=c_0\sum_{i,j\ge1}a_i b_j(t^{|i-j|}-t^{i+j})z^{i-j}\,.
\end{equation*}
Each coefficient on the right is nonnegative. Hence $U_t/k_0=1-\sum_{n\ne0}v_n z^n$ has $v_n\ge0$. Evaluation at $r$ and $1/r$ gives
\begin{equation}\label{eq:budgets}
 \sum_n v_n r^n\le1,\qquad \sum_n v_n r^{-n}\le1\,.
\end{equation}
In each evaluation the two ladder series have arguments $1,t^2$ in some order and converge absolutely. Their factors are real nonnegative. Averaging the budgets also gives $\sum v_n\le1$.

Truncate the sequence and multiply by $1-\epsilon$ with $\epsilon>0$ small. The new deficits $d_\pm=1-\sum_n v'_n r^{\pm n}$ are strictly positive. For $N$ beyond the truncated support, add two weights
\begin{equation}\label{eq:fill}
 v''_{\pm N}=\frac{r^N d_\pm-r^{-N}d_\mp}{r^{2N}-r^{-2N}}\,.
\end{equation}
They are positive for large $N$, give equality in both budgets and have total mass tending to zero. At this fixed $r$, first choose the truncation and $\epsilon$, then $N$, to keep the total $\ell^1$ change times $\max_{|z|=1}|F_{\rm tr}(rz)|$ below the strict sign margin. We have a finite mask $M=1-\sum v_n^{\rm fin}z^n$ with $\real[F_{\rm tr}(rz)M(z)]>0$. Undo any earlier reflection by conjugating the mask as above. Both budgets remain equalities.

\subsection{Realizing the mask by directed cycles}
For an ordinary directed cycle on times, normalize its edge polynomial~\eqref{eq:edges} by the sum of $r^{2i}$ over its starting vertices, counted with multiplicities. Its coefficient at lag $n\ne0$, with the minus sign removed, is the sum of $r^{i+j}$ over edges $j-i=n$, divided by this normalizer (take cycles without self-edges). Both budgets equal one by closure: the two sums count the same vertices as destinations and as sources.

Conversely, let $v$ be finite on nonzero lags and satisfy both equalities. On its fixed support the numbers $u_n=r^n v_n$ lie in the probability simplex cut by $\sum_n u_n r^{-2n}=1$. Each extreme point has at most two positive entries, since any three admit a two-sided perturbation preserving the two equations. It needs one positive lag $p$ and one negative lag $-q$. Their weights are uniquely determined. Start at time zero and repeatedly add $p$ modulo $p+q$, using representatives in $[0,p+q)$. Up to the first return this is a finite directed cycle with exactly those two offsets. Its normalized coefficients realize the unique pair. Convex combination gives every finite two-budget sequence.

Finally apply this construction to the \emph{reflected} coefficients $v^{\rm fin}_{-n}$. The two budgets exchange roles. The normalized cycle sum is then $\overline{M(w)}$ on $\T$. Absorb the positive cycle normalizers into the weights in Theorem~\ref{thm:A}. Since $T(rw)=-F_{\rm tr}(rw)/\Delta$, the actual combination of cycle tests equals
\begin{equation*}
 \real[\overline{T(rw)}\,\overline{M(w)}]
   =-\real[F_{\rm tr}(rw)M(w)]/\Delta<0\qquad(w\in\T).
\end{equation*}
Compactness gives a uniform negative margin on this circle. The construction permits the weights, largest lag and margin to depend on $r$.

\section{The numerical transient constant}\label{app:arith}
The estimate uses the physical box and the following three bounds on the lag law.
\begin{equation}\label{eq:moments}
 -.309152<m_1<-.307439,\qquad \lambda_3>.16794,\qquad
 m_2^-:=\sum_{n<0}n^2\lambda_n<1.241.
\end{equation}
We describe the infinite sums behind these numbers and the rational calculation which turns them into a bound on states.

\paragraph{Moments of the lag law.}
Use $n=1+2k$ and the $r_k,P,q_n$ of~\eqref{eq:green-coeff}. At the exact zero of $\sum q_n$ the finite-head computation uses, for $k\in S^*$,
\[
 l_k=r_k-\frac{P(k)}{k^2}\sum_{n\in Z}\frac{kn}{k-n}\,q_n .
\]
The denominators do not vanish. For $|k|\le4096$ both moment programs use the same midpoint-radius enclosures from Appendices~\ref{app:root} and~\ref{app:sign}. For $r_k$ past the Fourier head $|k|=2048$ the disk centered at zero has radius $C_*|k|^{-44}$, with $C_*$ as in Appendix~\ref{app:sign}. In the interior sum the uncomputed $|n|>2048$ costs at most $|k|\sum |nq_n|$ over that tail. The finite signed sum carries both the disk radii and an absolute-sum rounding allowance. In particular $k=1$ gives the quoted lower weight at lag three.

For $k\in S^*$ with $|k|>4096$ expand $kn/(k-n)=n+n^2/k+n^3/[k(k-n)]$. On $|n|\le|k|/2$ the last term costs at most $2\sum |n^3q_n|/k^2$, and on the complement use the certified third absolute tail divided by $|k|$. Together with the first two signed moments of $q_n$, and the bound on $k^2r_k/P(k)$ in Appendix~\ref{app:sign}, this gives $|k^2l_k/P(k)|<4$ (the replayed envelope at the cutoff is below $2.588$). Appendix~\ref{app:even} gives $P(k)<1.27/k^2$ on the surviving indices. For $D=4096$ the negative second-moment tail therefore costs at most
\[
 \sum_{j>D}(1-2j)^2l_{-j}\le16(1.27)\sum_{j>D}j^{-2}\le16(1.27)/D .
\]
The upper head summed with weight $(1-2j)^2$ is below $1.236018619$. Including the absolute-sum roundoff allowance and tail gives an upper enclosure below $1.240980$. For the drift use $|1+2k|\le3|k|$ on both tails to bound their total contribution by $24(1.27)/(2D^2)$. Summing with signed weights and enclosing the errors gives the first interval in \eqref{eq:moments}. The ancillary programs enclose both signed moments with these tail bounds.

\paragraph{Mass missing from the ascending ladder.}
Write $b'=B_{\rm lad}'(1)$, so $\sum_jb_j=1$, $b'\ge1$, and $c_0gb'=|m_1|$. The coefficient of $z^3$ in \eqref{eq:wh} gives $c_0a_3\ge\lambda_3$. For $k\ge1$ its negative coefficients give $\lambda_{-k}/c_0=b_k-\sum_{i\ge1}a_i b_{k+i}$. Let $h_D(j)=\min(j^2,D^2)$ for $j\ge0$. Summation and change of index for the bounded weight give
\[
 \frac1{c_0}\sum_{k\ge1}h_D(k)\lambda_{-k}
 =\sum_{j\ge1}b_j\left[g h_D(j)
    +\sum_{i\ge1}a_i\big(h_D(j)-h_D((j-i)_+)\big)\right].
\]
All terms are nonnegative. Keep the $g$ and $i=3$ terms and apply Fatou as $D\to\infty$. In particular $\sum j^2b_j$ is finite since $g>0$. Jensen gives $\sum j^2b_j\ge(b')^2$, and $j^2-(j-3)_+^2\ge3j-2$ for all positive integers $j$. Thus
\[
 m_2^-\ge |m_1|b'+\lambda_3(3b'-2).
\]
Since $3b'-2>0$, the substitutions in \eqref{eq:moments} give
\begin{align*}
 b'&<\frac{1.241+2(.16794)}{.307439+3(.16794)}
 =\frac{1576880}{811259}<1.95,\\
 g&=\frac{|m_1|}{c_0b'}>\frac{.307439(811259)}{1576880}>.158 .
\end{align*}
The sharper rational bound on $b'$ is retained in computing $g$.

\paragraph{Variation of the free response.}
The quadratic $D_\mu$ is positive at zero and one and negative at $1/2$, since $D_\mu(1/2)=-1/4+(\beta+\mu)/2<0$. Its roots satisfy $0<r_-<1/2<r_+<1$. Let $u_k$ be the impulse response of $[(1-r_+\mathsf S)(1-r_-\mathsf S)]^{-1}$ and put $u_{-1}=0$. The coefficients are nonnegative and sum to $1/\mu$. Directly,
\[
 c_sA_\mu^k=(u_k,-\beta u_{k-1}),\qquad A_\mu^kb_s=(u_k,u_{k-1})^\top .
\]
Hence $H_*:=\sum_{k\ge0}\norm{c_sA_\mu^k}\le(1+\beta)/\mu<120$ and $G_*\le2/\mu<164$. For $k\ge1$ the second row of $A_\mu^k$ is $c_sA_\mu^{k-1}$. This bounds $J_*\le1+2H_*<241$.

Since $B_{\rm lad}(1)=1$, the impulse response of $(1-B_{\rm lad}(\mathsf S))/(1-\mathsf S)$ has coefficients $\sum_{j>k}b_j$ for $k\ge0$ and absolute sum $b'$. Also $(1-\mathsf S)/(1-r_+\mathsf S)$ has leading coefficient one and negative tail of absolute sum one. Consequently $\norm{(1-\mathsf S)u}_1\le2/(1-r_-)<4$. With zero fill, $y_k^0=u_k x_0-\beta u_{k-1}x_{-1}$. Cauchy--Schwarz gives
\[
 \norm{(1-\mathsf S)y^0}_1\le4\sqrt{1+\beta^2}\norm{s_0}<4.42\norm{s_0}
 \quad(s_0\ne0),\qquad \norm e_1\le1.95(4.42)\norm{s_0}.
\]
Here $\ell^1$ sums the Euclidean norms in time. With $\Delta<2.6068$ the outer rational in Proposition~\ref{prop:peak} is
\[
 241+\frac{4(2.6068)(164)(1.95)(4.42)}{.158}
 =\frac{4617841261}{49375}<\Kamp .
\]

\section{A finite interpolation test}\label{app:finite}
\paragraph{A finite test for a contraction time.}
Fix $d,n\ge1$. Use real vectors $x_{-1},\ldots,x_n\in\R^d$, impose $\norm{x_0}^2+\norm{x_{-1}}^2=1$, and for $0\le i<n$ define
\[
 g_i=(1+\beta)x_i-\beta x_{i-1}-x_{i+1},\qquad
 p_i=g_i-\mu x_i,\qquad v_i=x_i-p_i/\Delta .
\]
Adjoin $p_\star=v_\star=0$ and real potential values $\varphi_i$, with $\varphi_\star=0$. Use all ordered pairs in the interpolation inequalities, including both directions to the minimizer.
\begin{equation}\label{eq:interp}
 \varphi_j\ge\varphi_i+\ip{v_i}{p_j-p_i}\qquad
 (i,j\in\{\star,0,\ldots,n-1\}).
\end{equation}
A static objective gives these inequalities by \eqref{eq:graph}. Conversely set $\varphi(p)=\max_i(\varphi_i+\ip{v_i}{p-p_i})$. The inequalities give equality at $p_i$ for its own affine function and hence $v_i\in\partial\varphi(p_i)$. The conjugate $h=(\varphi+\norm{\cdot}^2/(2\Delta))^*$ has $\Delta$-Lipschitz gradient. The subgradient relation gives $\nabla h(x_i)=p_i$ and $\nabla h(0)=0$. Adding $\mu\norm{\cdot}^2/2$ recovers one objective realizing all steps. This is the finite-data interpolation principle of Taylor, Hendrickx and Glineur~\cite{thg} written in the shifted dual graph.

It follows that $M_{n,d}^2$ is the maximum of $\norm{x_n}^2+\norm{x_{n-1}}^2$ under \eqref{eq:interp} and the stated normalization. The feasible vectors are bounded by the common one-step Lipschitz estimate iterated $n$ times, and $0\le\varphi_i\le\ip{v_i}{p_i}$. Closedness gives compactness. On a compact neighborhood of the physical parameters with $\Delta>0$ the same bounds hold uniformly for fixed $n,d$. Maximizing along a parameter sequence and taking a convergent subsequence of feasible data proves upper semicontinuity of $M_{n,d}$ in the parameters.

A rational box containing the exact triple and entirely in $0<\mu<L$ thus permits a finite test. Clear the positive denominators and ask whether any triple in the box and any normalized interpolating data satisfy $\norm{x_n}^2+\norm{x_{n-1}}^2\ge1/4$. This is an existential sentence over the reals with rational coefficients, decidable by quantifier elimination for real closed fields. Infeasibility certifies $M_{n,d}<1/2$ at the root. Existence of a successful box and horizon follows from Theorem~\ref{th:main} and upper semicontinuity. In principle one can enumerate horizons and rational outer enclosures by interleaving the tests. The convergent product, Fourier tails and contraction for the shape root in Appendix~\ref{app:root} allow arbitrarily accurate enclosures by increasing truncation and arithmetic precision, followed by the physical inversion. Any successful horizon gives a block estimate. The present computations give no numerical value for the first successful horizon.

\section{Arithmetic and actual finite-head estimates}\label{app:bank}
All constants in this appendix may depend on the chosen exact critical tuning and fixed kernel orders, not on dimension, horizon, anchor or frequency scale. The first two subsections record the seed arithmetic; the remaining analytic and physical estimates are shared by the entire family. Only explicitly indicated constants may depend on \(A=T/Q\), and the constants used before fixing \(A\) are independent of it.

\subsection{Golden rotation and the canonical product}\label{app:bank:rotation}

Use the notation of Section~\ref{sec:qinputs}. The good indices $\mathcal{K}$ include the two endpoint labels $\pm1$; $\mathcal{Z}$ denotes the bad indices. The canonical product $P$ of~\eqref{eq:product} has simple roots at $\mathcal Z$ and $P(0)=1$. Recall $\mathscr S(z)=z^2P(z)$.

The algebraic norm of \(n\tau -m\) is a nonzero integer for \(n\ne 0\). With \(m\) nearest to \(n\tau \), its conjugate has magnitude at most \(3|n|\). Consequently \(\|n\tau \|\ge 1/(3|n|)\). A block of a continued-fraction denominator \(q\) has \(O(1)\) discrepancy in each interval: compare the \(q\) equally spaced points with the rotation, displacing each by at most \(1/q\). Splitting an arbitrary block greedily into such denominator blocks gives \(O(\log(\ee N))\) discrepancy uniformly in the initial point. For an interval of length \(O(1/R)\), split only down to denominator scale \(R\), then use separation to count the final block of length \(O(R)\). The resulting local discrepancy is \(O(1+\log^+(N/R))\). We use these estimates also for open intervals and reflected intervals; endpoints cost at most a constant.

We compare the products in two steps. First let $z=x+\ii y$ with $|y|\ge2$ and put
\[
 S_0(z)=\left(\frac{\sin(\pi\tau z)}{\pi\tau}\right)^2,\qquad
 r_m=m/\tau,\quad a_m=\lfloor r_m\rfloor,\quad t_m=1-2\{r_m\}\quad(m\ne0).
\]
The two shifts from $r_m$ to $a_m,a_m+1$ are $-\{r_m\}$ and $1-\{r_m\}$, with sum $t_m$. Since $1/\tau=3-\tau$, integration of the interval discrepancy bound above gives $\sum_{m\in B}t_m=O(\log(\ee N))$ on every block $B$ of $N$ consecutive nonzero indices. The normalization
\[
 C_0=\prod_{m\ge1}\frac{r_m^4}{a_m^2(a_m+1)^2}
\]
converges to a positive number. Indeed the logarithm of each factor is $-2t_m/r_m+O(m^{-2})$, so Abel summation applies. In the sine product each shift divided by $z-r_m$ has modulus at most $1/2$. Expanding the logarithms of the distance ratios, first for finite products with both signs of $m$, gives
\[
 \log\left|\frac{\mathscr S(z)}{S_0(z)}\right|
 =\log C_0-\real\sum_{m\ne0}\frac{t_m}{z-r_m}
   +O\left(\sum_{m\ne0}|z-r_m|^{-2}\right).
\]
On each side of $x$, list the reference points in order of increasing distance from $x$. The $j$th denominator has modulus at least $c j$, and consecutive reciprocals differ by at most $Cj^{-2}$. The partial sums of the corresponding $t_m$ are $O(\log(\ee j))$, splitting once at zero if necessary. The boundary term in Abel summation thus tends to zero, and the linear sum is bounded by $C\sum_{j\ge1}j^{-2}\log(\ee j)$. The remainder is uniformly bounded as well. This justifies the limit and gives $|\mathscr S(z)|\asymp\ee^{2\pi\tau|y|}$ for $|y|\ge2$.

For $|y|\le2$ we compare heights using only the actual zeros. Let $\Lambda$ consist of $\mathcal Z$ and two copies of $0$. If $x\in\Z+1/2$, then
\[
 0\le\log\frac{|\mathscr S(x+2\ii)|}{|\mathscr S(x+\ii y)|}
 =\frac12\sum_{\lambda\in\Lambda}
    \log\left(1+\frac{4-y^2}{(x-\lambda)^2+y^2}\right)
 \le2\sum_{\lambda\in\Lambda}\frac1{(x-\lambda)^2}\le C.
\]
The identity follows from the finite products by absolute convergence of the log differences. Thus the same exponential bounds hold on the half-integer vertical lines. At a good integer the distance to $\Lambda$ is at least one. At a bad integer $n$ apply the comparison to $\mathscr S(z)/(z-n)$, omitting $n$ from the sum. Its modulus at height $2$ is $|\mathscr S(n+2\ii)|/2$ and at height zero it is $|\mathscr S'(n)|$. We obtain
\[
 c\le \mathscr S(q)\le C\quad(q\in\mathcal K),\qquad
 c\le |\mathscr S'(n)|\le C\quad(n\in\mathcal Z).
\]
Indeed $\mathscr S$ is positive at good integers and negative between the two members of each zero pair. At a simple zero $n$, the derivative is negative for $n=a_m$ and positive for $n=a_m+1$. These signs agree with that of $n\tau-m$, the centered representative of $n\tau$. Finally $|\mathscr S(x)|\le|\mathscr S(x+2\ii)|$ on the real line by the same distance comparison. Division by $x^2$ away from zero and continuity near zero give $|P(x)|\le C/(1+x^2)$.

\subsection{Actual-point reciprocal window and full Green identities}\label{app:bank:green}

Here are the arithmetic window identities, including actual-point conventions. They are useful because applying a Fourier inversion formula to the values at a jump without its actual-point factor is incorrect.

Recall the window normalization of Appendix~\ref{app:even}. Denote its floor-product factor by $L_{\rm prod}(x)=\lfloor x\rfloor\lceil x\rceil/x^2$ for nonzero $x$, and use the following identities for the same windows:
\[
 F^{\rm G}_{\rm prod}(r)=\sin^2(\pi r)\prod_{\ell\in\Z}L_{\rm prod}((\ell-r)/\tau),
\]
set $F_{\rm G}=F^{\rm G}_{\rm prod}/F^{\rm G}_{\rm prod}(1/2)$ on $J$, and extend it by zero. On \([0,\tau ]\) use
\[
\begin{aligned}
 &D_{\rm raw}(r)=\tau^2\sin^2(\pi r)r^{-2}
 \prod_{\ell\ne0}L_{\rm prod}((\ell-r)/\tau),\\
 &\quad D=D_{\rm raw}/F^{\rm G}_{\rm prod}(1/2),\quad D_{\rm G}=D(0).
\end{aligned}
\]
The zero argument is taken by its continuous limit where applicable. These normalizations are the ones in Appendix~\ref{app:even}, so the $F_{\rm G}$ used here is exactly the $F_{\rm G}$ of~\eqref{eq:evenarith}. Use the two separate tails of the products, not a freely rearranged conditional product. Their logarithms have first-order centered-sawtooth terms and absolutely summable quadratic remainders; Abel summation as in Appendix~\ref{app:bank:rotation} gives uniform positive upper and lower bounds on their prescribed closed domains and tail errors \(O(\log(\ee H)/H)\). The continuous logarithmic derivatives of the finite factors cancel up to the vanishing cotangent tail, by the symmetric partial fraction expansion of $\pi\cot(\pi r)$. Thus the windows are uniform limits of finite jump tables on the closed domains, with actual point values distinguished from the two one-sided limits. In particular \(F_{\rm G}\) and \(D\) are regulated. Equivalently truncate by jump label \(|h|\le H\); the two truncation boundaries differ by only \(O(1)\) labels at scale \(H/\tau \). Normalizing at the same reference point fixes the limit.

Changing the product index at an integer and comparing to the squared sine product gives
\[
 \mathscr S(n)=F_{\rm G}(u_n)/D_{\rm G}\ (n\in \mathcal K),\qquad
 \mathscr S'(n)=\operatorname{sgn}(r)D(|r|)/D_{\rm G}\ (n\in \mathcal Z),
\]
where \(r\) is the centered representative of \(n\tau \). This follows by inserting \(L_{\rm prod}(-n)=1\) on \(\mathcal K\); on \(\mathcal Z\) differentiate the single zero numerator and use its reference squared denominator. In particular \(D(\tau -)=F_{\rm G}(\tau )\), since the remaining factors are the same there. At \(u_h\) the numerator in the moving factor, in order of left limit, actual value and right limit, is \(h(h-1), h^{2}, h(h+1)\), with reflection interpreted by the signed \(h\). Thus on the good window
\[
 \Delta_hF_{\rm G}=2D_{\rm G} hP(h)\qquad(h\in \mathcal K)
\]
including the two full endpoint jumps. Interior \(\log\) jumps have signed magnitudes \(\log((|h|+1)/(|h|-1))\) for \(|h|\ge 2\). These are \(O(1/|h|)\), with consecutive differences \(O(1/h^{2})\). The paired-tail discrepancy and Abel summation justify the finite jump-table approximation above; the isolated point correction is \(O(1/H)\) for an omitted label.

Define \(a_{\rm G}(v)=D_{\rm G}/D(v)\) for \(0<v<\tau \), reflect oddly, and set \(a_{\rm G}=0\) on \(J\) and at zero. At integer rotation samples \(a_{\rm G}(u_n)=d_n\), where \(d_n=1/\mathscr S'(n)\) on \(\mathcal Z\) and zero otherwise. The actual-to-midpoint identity is
\[
 a_{\rm G}(u_n)=(1-n^{-2})a_{{\rm G},{\rm mid}}(u_n)\quad(n\ne0).
\]
At \(\pm 1\) this says the actual value is zero; the midpoint values are \(\pm 1/(2P(1))\). At zero the traces are \(\pm 1\). These follow directly from the three numerator values and the endpoint identity above.

To obtain the reciprocal Fourier identity without a numerical table, integrate \(e(-zv)/\mathscr S(z)\) on the square of half-integer radius \(N+1/2\). For \(|v|<\tau \) the contour integral is bounded by \(C/(\tau -|v|)\); the double zero at zero has residue \(-2\pi \ii v\). Consequently the symmetric finite sum of \(d_n e(-nv)\), minus \(2\pi \ii v\), has this bound. For a fixed bad \(j\) put \(v=\operatorname{center}(j\tau )\). Divide the residue bound by \(2N+1\) and use equidistribution of the regulated function \(a_{\rm G}(t)e(-jt)\), with its actual values, to get its zero $j$th Fourier coefficient. The zeroth coefficient vanishes by oddness. The entire function \(W_{\rm rec}(z)=\int _I a_{\rm G}(v)e(-zv)dv\) therefore vanishes at the simple roots of \(P\) and at zero. Its quotient by $zP$ is entire, even, and \(O(H)\) on the same expanding squares, by the contour estimates and \(W_{\rm rec}=O(\ee^{2\pi \tau |\imag z|}/(1+|\imag z|))\). Cauchy's estimate implies that this quotient is constant. Differentiating \(W_{\rm rec}\) at zero yields
\[
 W_{\rm rec}(z)=-\ii\kappa_{\rm G} zP(z),\qquad
 \kappa_{\rm G}=4\pi\int_0^\tau v a_{\rm G}(v)\,dv>0 .
\]
The Fourier inverse of \(P\) is supported on $I$: shift the horizontal integration contour in the appropriate direction, using the same product bound and the real-axis integrability; outside $I$ the shifted integral tends to zero. Inversion gives its weak derivative \(-2\pi a_{\rm G}/\kappa_{\rm G} \), so on \([0,\tau ]\) the inverse is \((2\pi /\kappa_{\rm G} )\int _v^\tau  a_{\rm G}(t)dt\). It is even, continuous, positive on the interior and linearly vanishing at the edge. Its periodization, normalized to one at zero, is precisely \(B(v)=\alpha \sum  P(n)e(nv)\), with \(B=0\) on \(J\). This gives both the linear edge upper bound and positivity used in the main proof.

The full signed jumps of \(F_{\rm G}\) converge as distributions by the finite table approximation: on labels \(\le H\) the sum of jump discrepancies is \(O(\log^{2}(\ee H)/H)\), and the uniform table limit supplies the derivative. For \(n\ne 0\) take the Fourier coefficient of this derivative; use the symmetric Fourier series of \(a_{\rm G}\) and its Abel midpoint limit at \(u_n\). One obtains
\[
\begin{aligned}
 &\widehat{F_{\rm G}}(n)=-D_{\rm G} a_{{\rm G},{\rm mid}}(u_n)/(\pi\kappa_{\rm G} n),\\
 &\quad d_n=-A_*(n-1/n)\widehat{F_{\rm G}}(n),\quad A_*=\pi\kappa_{\rm G}/D_{\rm G} .
\end{aligned}
\]
In particular \(\widehat{F_{\rm G}}(\pm 1)=-1/(2A_*P(1))\), and the remaining good nonzero coefficients vanish. Since \(B*F_{\rm G}\) vanishes at \(0\) and the only common possibly nonzero coefficients are \(0,\pm 1\), we have \(\int F_{\rm G}=1/A_{*}\). Let \(O_*\) be the odd mean-zero periodic primitive of \(F_{\rm G}-1/A_{*}\), as in \eqref{eq:q41}. On \(I\), \(O_*(v)=-v/A_{*}\). 

The high-jump derivative after subtracting all genuine jumps \(|h|\le R\) has a primitive with oscillation \(C/R\) on each interval of length \(C/R\). Indeed apply the local discrepancy of Appendix~\ref{app:bank:rotation} to the paired \(\log\) jumps of label \(>R\); Abel summation gives \(O(1/R)\) on that interval. Normalize the finite staircase at an interior trace of the interval. Its mismatch with \(F_{\rm G}\) is then \(O(1/R)\) everywhere in the interval; there are only \(O(1)\) retained jumps there, and subtracting their actual full jumps costs \(O(1/R)\). The estimates use the oscillation of a signed primitive on each interval.

For \(x\) good and nonzero let
\[
 \mathcal K_x(v)=\sum_{n\in \mathcal Z}d_n e(-nv)/(x-n)
\]
in \(L^{2}\) (or Abel interpretation). With \(H_0(v)=\sum _{n\ne 0}\widehat{F_{\rm G}}(n)n^{-2}e(-nv)\), the preceding identity gives in distributions
\[
 \mathcal K_x'+2\pi \ii  x\mathcal K_x=A_*F_{\rm G}'-A_*H_0'.
\]
The derivative \(H_0'\) is uniformly bounded because \(|\widehat{F_{\rm G}}(n)|\le C/|n|\). For $|v|<\tau$, the residue integral of \(e(-zv)/[\mathscr S(z)(x-z)]\) tends to zero and gives
\[
 \mathcal K_x(v)=e(-xv)/\mathscr S(x)-1/x^{2}+2\pi \ii  v/x.
\]
At $\pm\tau$ this formula gives the trace from inside $I$. The Abel value at a jump is the average of the two traces. For \(v\in J\), write \(a=\dist(v,\partial J)\). Starting from the interior edge trace and including the bounded endpoint jump, separate labels \(\le R=\max(2,|x|)\) from the high-jump primitive. Along the edge-to-v segment, retained nonendpoint labels start at \(|h|\ge c/a\); each dyadic shell has \(O(|h|a)\) hits and absolute jump sum \(\le Ca\). The resulting sum is \(C a(1+\log(\ee +|x|a))\). For the high part subdivide into length \(\le 1/R\) intervals, subtract the starting trace, and integrate by parts against \(e(xv)\); each piece costs \(C/R\), hence \(C(a+1/R)\). The bounded \(H_0'\) term and edge trace complete
\[
 |\mathcal K_x(v)|\le C[1+a\log(\ee +|x|a)].
\]
At jumps use one-sided or Abel traces. 

For \(E_Q\subset \mathcal K\cap [Q/2,Q]\), the full vector estimate
\[
 \operatorname{ess\,sup}_v\sum_{x\in E_Q}|\mathcal K_x(v)|^{2}\le CQ
\]
follows by a smooth cutoff in \(n/Q\). On \(|n|\lesssim Q\) the discrete Hilbert transform with kernel $1/(x-n)$ has \(\ell ^{2}\) norm \(\le \pi \) (its circle Fourier multiplier is the bounded sawtooth). In the tail, write \(1/(x-n)=-1/n+x/[n(x-n)]\). The second term is absolutely summable with \(O(1)\) bound per \(x\); the first is a smooth high-pass of the bounded function \(\sum  d_n e(-nv)/n\), which equals \(-A_{*}[F_{\rm G}-\widehat{F_{\rm G}}(0)-H_0]\). The smooth cutoff has uniformly bounded convolution \(L^{1}\) norm by summation by parts twice. The smooth high-pass accounts for the complete infinite tail.

For completeness, the exact analytic continuation underlying \eqref{eq:q41} in the main text is as follows. Write \(G_j(z)=\int _I h_j(v)e(-zv)dv, \mathcal R_j(z)=\int _J h_j(v)e(-zv)dv\). On the expanding squares \(G_j/\mathscr S=O((1+|\imag z|)^{-1})\); the Cauchy kernel gives integral \(O(\log(\ee H)/H)\). The residue sum at zero and at every bad \(n\) then yields the full Mittag-Leffler formula. At \(n=j\) use \(F_j(j)=F_j(0)=a_j+\mathcal R_j(0)\), not a truncated sample. Separate the complete \(\mathcal R_j\) tail; its convergence follows either from \(\mathcal R_j(n)=O_j(1/|n|)\) or from Parseval and reciprocal-square summability. Summing the actual finite Fourier coefficients against \(d_n\) using the distribution identity above gives
\[
 \sum_n d_nF_j(n)=A_*\langle F_{\rm G}',h_j\rangle/(2\pi \ii )-2\pi \ii  A_*\int_{\mathbb T} O_*h_j.
\]
The integral on $I$ is \(-b_j\), because \(O_*=-v/A_{*}\). Isolating \(n=j\) supplies exactly the principal-jump identity used in the main text. The moving-node argument thus requires neither a numerical derivative table nor a fixed-node nondegeneracy assumption.

\subsection{Actual finite head: positive spectral and lag budgets}\label{app:bank:head}

The remaining estimates apply at the golden seed and at every fixed member of the Cantor family. For orientation, Appendix~\ref{app:bt:reciprocal} gives the reciprocal sample correction, Appendix~\ref{app:bt:complement} gives the signed jump identity and its normalization, and Appendix~\ref{app:bt:green} gives the local tail bound used by the two tests below. The only dynamical input from Appendix~\ref{app:cantorphysical} here is its arbitrary-state peak; the dimension estimate comes later. Use the exact physical symbols and reference law from Section~\ref{sec:cantor}, the arbitrary-state peak from Appendix~\ref{app:cantorphysical}, and its centered static slack~\eqref{eq:ct-slack}. Write $P=P_\tau$, $B=B_\tau$, $\alpha=\alpha_\tau$, $\mathcal{K}=\mathcal K_\tau$, $\mathcal{Z}=\mathcal Z_\tau$, $\mathscr S(z)=z^2P(z)$. The two tests use the reciprocal window $a$ and the unnormalized complementary window $F_{\rm raw}$, with $A_*=\pi\kappa$. The actual-point correction, signed reciprocal identity, and local tail estimate are stated in~\eqref{eq:bt-mid}, \eqref{eq:bt-d}, and~\eqref{eq:bt-osc}. Let $\nu_0$ be the conjugate-symmetric reference probability of Section~\ref{sec:cantor}, with $c_B=C_H/(1-\alpha)$ and $C_0(\nu_0)=c_B\alpha$. The reflected odd-row pairing gives the complex pushforward of $Hz\,d\nu_0$ as $-c_B\alpha\sum_{k\in \mathcal K}P(k)\delta_{u_k}$. The uniform peak bound and the terminal-state hypothesis give both the upper and lower bounds on every complete state. For $N\ge2$ and the \(N\) real positions \(x_0,\ldots,x_{N-1}\), reuse subscripts modulo \(N\) solely in analysis. In the normalized circular Hilbert space let \(Ux(k)=x([k+1])\); let \(\sigma \) be the DFT power measure of the actual \(x\). Its mass lies between two positive constants. For the lower bound use $2\sum_{i=0}^{N-1}\|x_i\|^2\ge\sum_{i=1}^{N-1}\|s_i\|^2$.

The reconstructed observations are \(\widetilde p=-U^{-1}D_\mu (U)x\) and \(\widetilde v=\Delta ^{-1}U^{-1}D_L(U)x\). They differ from the actual $p,v$ on at most two bounded endpoint dates. Thus their averaged \(L^{1}\) and squared \(L^{2}\) errors are \(O(\varepsilon ), \varepsilon =1/N\). Put
\[
 F^{\rm row}_l(\sigma)=\int\real[H(z)(1-z^l)]d\sigma,\quad
 q^{\rm slack}_n=\mathbb E_k b_{[k],[k-(1+2n)]}\ge0.
\]
The circular average cancels the two potentials. Plancherel, including the endpoint \(L^{1}\) error against bounded vectors, gives \(q^{\rm slack}_n=\Delta ^{-1}F^{\rm row}_{1+2n}(\sigma )+O(\varepsilon )\) uniformly, and more generally the corresponding identity for all signed \(l\). Indeed the reconstructed cross term is the real part of \(\bar b(z)a(z)z^{-l}\), equal to \(\real(H(z)z^l)/\Delta \), where \(a=-D_\mu /z,b=D_L/(\Delta  z)\). The minimizer slack gives \(\int \real H d\sigma \ge -C\varepsilon \). The true \(\lambda \) budget and original nonpositive sign then imply
\[
\begin{aligned}
 &\int\mathcal D\,d\sigma\le C\varepsilon,\\
 &\quad 
 \sum_l\lambda_l|F^{\rm row}_l(\sigma)|\le C\varepsilon,\quad
 \sum_n\lambda_{1+2n}q^{\rm slack}_n\le C\varepsilon .
\end{aligned}
\]
Here $\mathcal D=-\real[H(1-\Phi)]\ge0$. Each signed row satisfies $F^{\rm row}_l(\sigma)\ge-C\varepsilon$. Since $\lambda$ is a probability, $\sum_l\lambda_l(F^{\rm row}_l(\sigma))_{-}=O(\varepsilon)$. The dual sign gives $\sum_l\lambda_l F^{\rm row}_l(\sigma)\le0$, so $\sum_l\lambda_l(F^{\rm row}_l(\sigma))_{+}=O(\varepsilon)$ as well. This proves the defect bound and the absolute weighted estimate with one endpoint-error allowance.

Take disjoint fixed sufficiently small open neighborhoods \(V_\Gamma\) of \(\Gamma\) and \(V_1\) of \(1\), chosen inside the respective local defect estimates. Write \(\sigma|_U\) for the restriction of the measure \(\sigma\) to a measurable set \(U\), and \(\sigma_{\rm out}=\sigma|_{\mathbb T\setminus(V_\Gamma\cup V_1)}\). Partition the circle into these two tubes and their complement. Use the dual estimates in Section~\ref{sec:cantor} (or Section~\ref{sec:qinputs} at the seed) and the linear \(B\) edge to obtain
\[
\begin{aligned}
 &\sigma_{\rm out}(\mathbb T)\le C\varepsilon ,\\
 &\quad 
 \int_{V_1}|z-1|^{2}d\sigma \le C\varepsilon ,\quad
 \int_{V_\Gamma}I(u)d\sigma \le C\varepsilon ,
\end{aligned}
\]
where \(I(u)=\int _{\min(b,u)}^{\max(b,u)}B(v)|u-v|dv\) for the nearest endpoint \(b\) outside \(J\), zero in \(J\). The positive mass bound for \(\sigma \), the negativity of \(\real H\) near \(1\) and the mean bound ensure \(\sigma (V_\Gamma )\ge c>0\). The folding \(u=\operatorname{arg}(z^{2})/(2\pi )\) is used only for this spectral measure. Let \(\xi _\Gamma \) be the complex pushforward of $Hz\,d\sigma|_{V_\Gamma}$; let \(\xi _0\) be the reference pushforward just specified, and \(a_\sigma =C_0(\sigma|_{V_\Gamma})/C_0(\nu _0)\). Then \(a_\sigma \) is bounded above and below. Let \(\xi =\xi _\Gamma -a_\sigma \xi _0, \zeta =-\real \xi _\Gamma \ge 0, \zeta _0=-\xi _0\), and \(G_{\rm head}(k)=\int  e(ku)d\xi \). \(G_{\rm head}(k)\) is real by conjugate reflection but not necessarily even. The exact reference pairing gives
\[
 G_{\rm head}(k)=a_\sigma c_B B(u_k)-F^{\rm row}_{1+2k}(\sigma|_{V_\Gamma}).
\]
Synchronous errors cost \(O(\varepsilon (1+k^{2}))\), by the vanishing of the imaginary part of \(H\) at \(1\) and the second moment in the synchronous tube; the exterior errors cost \(O(\varepsilon )\). Hence
\[
\begin{aligned}
 &G_{\rm head}(k)\le CB(u_k)+C\varepsilon (1+k^{2}),\quad |G_{\rm head}(k)|\le C,\\
 &\quad 
 |G_{\rm head}(k)|\le |F^{\rm row}_{1+2k}(\sigma )|+C\varepsilon (1+k^{2})\ (k\in \mathcal K).
\end{aligned}
\]

For bad \(n\), use the integrating factor of
\(Y_n(u)=\sum _{k\notin \mathcal Z}P(k)e(ku)/(k-n)\).
The equation
\((\partial _u-2\pi in)Y_n=2\pi iB/\alpha\) and the removable-root identity on \(J\)
give, after integrating over \(\xi\),
\[
\begin{aligned}
 &P'(n)G_{\rm head}(n)=G_{\rm head}(0)/n-\sum_{k\in \mathcal K}P(k)G_{\rm head}(k)/(k-n)+E_n,\\
 &\quad 
 E_n=\int \frac{2\pi\ii}{\alpha}\int_b^u B(v)e(n(u-v))\,dv\,d\xi_\Gamma(u).
\end{aligned}
\]
Thus \(|E_n|\le C\varepsilon ^{2/3}\) by H\"older and the cubic defect. With \(L=\lceil\varepsilon^{-1/3}\rceil, |n|\le L/2\), the true good-lag budget pays the \(|k|\le L\) terms using \(P(k)/(\lambda _{1+2k}|k-n|)\le C(n^{2}+L)\); the synchronous part costs \(C\varepsilon  \log(\ee L)\), and the remaining tail \(C/L^{2}\). Dividing by \(|P'(n)|\ge c/n^{2}\) gives
\[
 |G_{\rm head}(n)-G_{\rm head}(0)/(nP'(n))|\le C(\varepsilon  n^4+\varepsilon ^{2/3}n^{2}).
\]
Choose opposite-sign continued-fraction denominator returns \(q_\pm \) at scale \(\varepsilon ^{-1/5}\), possible by the bounded ratios of successive denominators of either sign; \(n_+=q_-+1\) and \(n_-=q_+-1\) lie just outside the corresponding \(J\) edges, at distances \(O(\varepsilon ^{1/5})\). The signs in the reciprocal-window identity are the signs of the centered phases. Their $nP'(n)$ have opposite signs and magnitude comparable to \(|n|^{-1}\). Applying the one-sided bound on \(G_{\rm head}(n)\) to each proves \(|G_{\rm head}(0)|\le C\varepsilon ^{2/5}\). It follows that for every bad \(n\ne 0\),
\[
 q^{\rm slack}_n\le C[B(u_n)+\varepsilon ^{2/5}|n|+\varepsilon  n^4+\varepsilon ^{2/3}n^{2}+\varepsilon (1+n^{2})].
\]
For \(|n|>L/2\) this follows from \(q^{\rm slack}_n\le C\) and the \(\varepsilon ^{2/3}n^{2}\) term, so there is no tail omission. At \(n=0\) simply use \(q^{\rm slack}_0\le C\).

\subsection{Two exact real-even Green tests}\label{app:bank:tests}

Let \(B_s\) denote a scale parameter in this section, not the kernel \(B\). Fix a smooth nonnegative even bump \(b_0\), equal to one for \(|v|\le c_b\) and zero for \(|v|\ge 2c_b\), where $c_b>0$ is chosen small relative to the bounded-type separation constant. For a reflection-symmetric set of \(p\) good nonzero labels \(|j|\le B_s\) choose
\(\phi =\sum _j b_0(B_s(u-u_j))\).
The bumps have disjoint supports. Write \(\eta _b=\sqrt{(p/B_s)}\). Scaling and disjoint support imply \(\|\phi ^{(a)}\|_2\le C_a B_s^a \eta _b\), and Parseval's identity with a split into low and high frequencies gives \(\sum (1+|n|)^a|\widehat{\phi }(n)|\le C_a B_s^a\sqrt{p}\).

Let \(v_n=\widehat{\phi }(n)/P'(n)\) on \(\mathcal Z\) and zero elsewhere. It is odd, absolutely summable, and has sum zero. Summing the full Green identity yields
\[
\begin{aligned}
 &\int \phi \,d\xi =A_0G_{\rm head}(0)+\sum_{k\in \mathcal K}A_kG_{\rm head}(k)+\sum_{n\in \mathcal Z}v_nE_n,\\
 &\quad A_0=\widehat{\phi}(0)+\sum v_n/n,\\
 &\quad 
 A_k=\widehat{\phi}(k)-P(k)\sum v_n/(k-n).
\end{aligned}
\]
All exchanges are justified by rapid decay and \(|k-n|\ge 1\). The following two estimates serve different purposes.

\subsubsection{Batched test}\label{app:bank:batch}

The reciprocal table \(a\) approximated by its finite staircase at scale \(B_s\) costs \(O(\sqrt{p} \log(\ee B_s))\) in \(A_0\), and replacing its retained actual values by midpoint values costs \(O(\sqrt{p})\). To see the latter, retained point corrections are \(O((1+|n|)^{-1})\) and \(\sum |\widehat{\phi }(n)|\le C\sqrt{p}\); to see the former use \(\sum |n\widehat{\phi }(n)|\le C B_s\sqrt{p}\) and the uniform table error. Write its jumps \(\Delta_h^a=O((1+|h|)^{-1})\), including endpoints. Its Fourier expansion gives for each bump the paired Abel sums
\[
 I_{h,j}=\sum_{\ell\ne0}^{\mathrm{sym}}e(-hu_\ell)b_j'(u_\ell)/\ell
       =e(-hu_j)I_{0,j}+O(|h|/B_s),\quad |I_{0,j}|\le C .
\]
In fact \(b_j'\) vanishes at every label \(|\ell |\le B_s\); at the center by evenness and at the others by separation. For a function supported on that short interval, the local discrepancy of Appendix~\ref{app:bt:product} bounds the symmetric tail harmonic sum by \(C \operatorname{Var}(f)/B_s\), after the two means cancel. Apply this first to \(b_j'\) and then to \([e(-hu)-e(-hu_j)]b_j'(u)\). Their variations are \(O(B_s)\) and \(O(|h|)\), respectively. Interchanging the finite staircase Fourier sums with the rapidly decaying \(\widehat{\phi }\) is valid by boundedness of its symmetric Fourier partial sums at all points. Finally the Fej\'er large sieve gives
\[
 \sum_{|j|\le B_s}|\sum_{|h|\le B_s}\Delta_h^a e(-ju_h)|^{2}\le C B_s.
\]
Indeed expand the Fej\'er weighted square; each row of the resulting kernel has absolute sum \(O(B_s)\) by separation and the inverse-square tail. Since \(\sum |\Delta_h^a|^{2}\le C\), Cauchy--Schwarz proves the claim. The preceding error in \(I_{h,j}\) costs at most \(C(p/B_s)\sum |h\Delta_h^a|=O(p)\). Therefore \(|A_0|\le C\sqrt{(pB_s)}\).

For \(S_k=\sum  v_n/(k-n)\), Parseval and integer separation give \(|S_k|\le CB_s^{2}\eta _b\) when \(|k|\le 2B_s\). When \(|k|>2B_s\), use \(\sum v_n=0\) to write \(k^{2}S_k=k\sum  n v_n/(k-n)\), then split \(|n|\le |k|/2\) and its complement, using the fourth derivative in the latter. This gives \(\sup k^{2}|S_k|\le CB_s^{4}\eta _b\) and \(\sum _k|S_k|\le CB_s^{3}\eta _b\). Hence \(\sup_{k\in\mathcal K}|A_k|/\lambda_{1+2k}\le CB_s^{4}\eta_b,\ \sum_{k\in\mathcal K}(1+k^{2})|A_k|\le CB_s^{3}\eta _b\). Finally \(\sum v_ne(nt)=O(|t| B_s^{7/2}\eta _b)\) by the odd cancellation and the Fourier \(\ell ^{1}\) bound of third order. Insert this combined test in the Volterra integral for \(E_n\); the factor \(|t|\) pays exactly the cubic edge integral, so its cost is \(C\varepsilon  B_s^{7/2}\eta _b\). Together,
\[
 |\int \phi \,d\xi |\le C\sqrt{pB_s}\,\varepsilon ^{2/5}+C \varepsilon  B_s^{7/2}\sqrt p .
\]
The argument uses the actual finite-head measure $\sigma$ through its signed slack and mass bounds.

\subsubsection{Single interior pair}\label{app:bank:single}

For \(m\in \mathcal K\setminus\{\pm1\},\ R\le |m|<2R\), take the pair of bumps at \(u_m\) and \(-u_m\) with scale \(B_s=L_bR\) for a fixed sufficiently large \(L_b\), so that they contain no other retained jumps \(|h|\le B_s\). The exact reciprocal identity~\eqref{eq:bt-d} and $\widehat{F_{\rm raw}}(0)=1/A_*$ give
\[
 A_0=A_*\int F_{\rm raw}(\phi+\phi''/(4\pi ^{2})).
\]
On each bump \(F_{\rm raw}\) differs by \(O(1/B_s)\) from a constant plus its one full centered jump, by the local primitive bound. The staircase integral against \(\phi ''\) vanishes because the derivative of the even bump vanishes at the center and at both endpoints. Thus \(|A_0|\le C\). The cancellation uses the full Green pairing.

Write \(v_n=d_n W_s(n)\cos(2\pi nu_m)\), with \(W_s(n)=2n^{2}\widehat b_0(n/B_s)/B_s\). It is \(B_s\) times a fixed even Schwartz profile. The Cauchy commutator estimate is
\[
 |S_k|\le CB_s\min(1,B_s^{2}/k^{2})
   +C_L B_s(1+|k|/B_s)^{-L}|\mathcal K_k(u_m)| .
\]
For \(|k|\le 2B_s\) insert a smooth cutoff to \(|n|\le 4B_s\) (transition to \(8B_s\)), subtract \(W_s(k)\) in the near part, and use the mean value theorem; the sum is \(O(B_s)\), including the rapidly decaying tail. The remaining constant factor is $\real \mathcal K_k$, with $\mathcal K_k$ the complete Green kernel. The associated smooth high-pass of the Cauchy kernel is \(O(1)\) since \(1/(k-n)=-1/n+k/[n(k-n)]\) and the first term is a smooth high-pass of the bounded reciprocal primitive of Appendix~\ref{app:bt:green}. For \(|k|>2B_s\) the low \(|n|\le |k|/2\) terms pair by oddness of \(d_n\) and evenness of \(W_s(n)\cos(2\pi n u_m)\), costing \(CB_s^{3}/k^{2}\). In the near \(|n|\approx |k|\) region subtract \(W_s(k)\), use Schwartz decay of its derivative and a smooth cutoff; the far tail is of the same order. The constant factor again uses \(\mathcal K_k\) and the smooth reciprocal high-pass. This proves the displayed estimate in both signs. With \(h_m=\dist(u_m,\partial J)\) and \(D=1+h_m \log(\ee +B_s h_m)\), the local complete kernel estimate~\eqref{eq:bt-klocal} gives \(\sup k^{2}|S_k|\le CB_s^{3}D\) and \(\sum |S_k|\le CB_s^{2}D\). Consequently the combined good-lag, synchronous, and Volterra costs are \(C\varepsilon  B_s^{3}D\); the constant term costs \(C\varepsilon ^{2/5}\). Here the Volterra factor has derivative sum \(O(B_s^{3})\) and vanishes at zero exactly.

The reference mass on the two bumps is \(O(R^{-2})\). For \(|k|\lesssim R\) only the two centers hit; for distant shells \(L\) the interval count \(O(1+L/B_s)\) times \(L^{-2}\) sums to \(O(B_s^{-2})\). Since $-\real\xi_\Gamma$ is positive and comparable to the folded \(\sigma|_{V_\Gamma}\), this gives the single-pair folded spectral bound \(C[R^{-2}+\varepsilon ^{2/5}+\varepsilon  R^{3}(1+h_m \log(\ee +Rh_m))]\).

\subsection{Strict positive phase calendar, exact physical observations}\label{app:bank:calendar}

Choose a fixed calendar order \(s\ge 3\) and \(b_s\) the $2s$-fold convolution of the indicator of $[-1/2,1/2]$. Set
\[
 \omega_l=\frac{\sinc(l/M)^{2s}}{M b_s(0)},\quad
 F_M(t)=\sum_l\omega_l e(lt).
\]
Fourier inversion of the compactly supported spline gives \(F_M(t)=b_s(Mt)/b_s(0)\) on the centered interval, zero outside \(|t|\le s/M\); evaluating at zero proves normalization. Thus \(\omega \ge 0\), even, with \(\omega _l\le C M^{-1}(1+|l|/M)^{-2s}\). Its autocorrelation \(\rho _n=\sum _l\omega _l\omega _{l-n}\) has the same bound, by splitting at \(|n|/2\), and \(\rho _n\le CM^{3}/(1+|n|)^{4}\). Also \(0\le 1-F_M(t)^{2}\le C \min(1,M^{2}\|t\|^{2})\) by even \(C^{2}\) regularity.

Use a strictly positive phase polynomial \(K_T\) of averaged Fej\'er-power form (fixed order \(s_K\ge3\)). For integers \(a\in[\lceil T/2\rceil,T]\), average the individually normalized kernels \((\sin(\pi av)/\sin(\pi v))^{2s_K}\). Each normalization is comparable to \(a^{2s_K-1}\). This has mean one and bandwidth \(H_b\le C T\). It satisfies
\[
 K_T(v)\asymp T(1+T\|v\|)^{-2s_K},\quad |K_T'(v)|\le CTK_T(v).
\]
Indeed at \(\|v\|\lesssim 1/T\) the rescaled average of the positive numerator powers is comparable to \((T\|v\|)^{2s_K}\), including the continuous zero limit; on bounded rescaled annuli this follows from the positive integral over \(a/T\in [1/2,1]\) and uniform Riemann approximation. At larger \(\|v\|\), the average \(\sin^{2}\) over the consecutive values of \(a\) is bounded below by a constant from the geometric-sum bound, and Jensen supplies the lower bound for the higher power. The upper bound is immediate. Differentiating the numerator and denominator gives \(|K_T'|\le CT\) times the same pointwise upper envelope (near zero use smoothness or the sine quotient); the lower envelope proves the relative derivative bound. The finitely many small \(T\) can be avoided by the fixed initial scale threshold. Define \(\check K_T(v)=K_T(-v)\), and use the periodic convolution \((a*b)(v)=\int_{\mathbb T}a(v-u)b(u)\,du\) with normalized Haar measure. For \(\nu_T=K_T*\check K_T\), the positive convolution and splitting according to which argument is far from zero give \(\nu _T(v)\le CT(1+T\|v\|)^{-2s_K}\); its integrated tail is at most \(C(1+Ta)^{-(2s_K-1)}\). All constants are independent of \(T\) and \(A\).

Fix \(M/T\) sufficiently large once and for all, so the response bands of \(F_M\) centered at \(n\tau \) for \(|n|\le H_b\) are disjoint and fit within the required narrow bump plateaus. Bounded-type separation gives this simultaneously for all these \(n\); for bad \(n\) the band stays at distance \(\ge \gamma _n/2\) from \(\{0\}\cup J\). Since \(\widehat K_T\) is zero outside \(H_b\) and \(F_M(n\tau )=0\) for all nonzero \(|n|\le H_b\), the exact identity
\[
 W(t)=\sum_l\omega_l K_T(t-l\tau)=1
\]
holds. Hence the positive two-time kernel in Appendix~\ref{app:cantorphysical} (and in the golden proof) has the exact unsymmetrized factorization \(a_V(t)+\Psi(u)-V(t)\cdot P^{\rm obs}(u)\), with the two vector observations using actual odd and even positions. This proves \eqref{eq:q31}, including the two-vector rank bound after symmetrization. Boundedness of the actual observations and positive normalized weights gives the anchorwise total Fourier energy bound by Parseval.

For arbitrary circular \(y\) let \(T_n y(k)=\sum _l\omega _l e(-nl\tau )y([k+2l])\). Its DFT multiplier is \(F_M(\operatorname{arg}(z^{2})/(2\pi )-n\tau )\). Disjoint support and \(|F_M|\le 1\) imply the bank Bessel inequality \(\sum _{|n|\le H_b} \mathbb E\|T_n y\|^{2}\le \mathbb E\|y\|^{2}\). Applied to the endpoint errors, the same inequality bounds the total reconstructed-to-actual bank error by $O(\varepsilon)$. On the bad bands the physical cubic defect is at least \(c\gamma _n^{3}\). Thus Plancherel with the bounded reconstruction symbols and disjoint band supports, followed by the endpoint Bessel bound, gives \(\sum_{\substack{n\in\mathcal Z\\ |n|\le H_b}}\gamma _n^{3} \mathbb E\|w_n\|^{2}\le C\varepsilon \). Restricting to \(|n|\le R\) and using \(\gamma _n\ge c/(1+|n|)\) proves \eqref{eq:q32}.

For a good band with \(|n|\sim R\) and \(n\ne \pm 1\), the actual reconstruction mass is dominated by the flat single-pair bump of Appendix~\ref{app:bank:single} on \(V_\Gamma \); possible synchronous leakage costs \(C\varepsilon R^{2}\) by its second moment, exterior leakage \(C\varepsilon \), and the actual bank endpoint error \(C\varepsilon \). These are absorbed in the single-pair bound, giving \eqref{eq:q33}. For the full good shell with \(|n|\sim R\ge Q/8\) use instead the symmetric batched test of Appendix~\ref{app:bank:batch} with scale \(B_s\) proportional to \(R, p\le CR\). The reference mass over the union is \(O(1/R)\): near labels contribute \(O(R)\) weights of order \(R^{-2}\); distant shells \(L\) have at most \(O(\min(L,p(1+L/B_s)))\) hits, and their \(L^{-2}\) weights sum to \(O(1/R)\). The batched error is \(C[R\varepsilon ^{2/5}+\varepsilon R^{4}]\). Disjoint observation bands are covered by the positive test (no multiplying a common spectral mass by the number of labels). The synchronous and exterior contributions are bounded by \(C\varepsilon R^{2}+C\varepsilon \) per shell, and the endpoint Bessel bound is global. Summing shells up to \(C T\) and adding bad high-band energy \(\le C\varepsilon T^{3}\) proves
\[
 \mathbb E Y_{\rm hi}^{2}\le C[Q^{-1}+T\varepsilon ^{2/5}+\varepsilon T^{4}+\varepsilon T^{2}+\varepsilon \log(\ee T)+\varepsilon T^{3}]\le C_A/Q
\]
at \(T=AQ\) and \(\varepsilon \le Q^{-5}\). This is \eqref{eq:q34}. The batched test covers the whole shell with one endpoint error bound.

\subsection{Full calendar mass and the weighted window}\label{app:bank:mass}

Define $g,m,w$ as in the main text. The symmetrized positive kernel has \(|\partial _v b(t,v)|\le CTb(t,v)\), since each derivative acts on one positive phase factor. Uniform circular averaging over the integer anchors $k\in\{0,\ldots,N-1\}$ gives the exact unsymmetrized identity \(\mathbb E g(v)=\sum _n\rho _n q^{\rm slack}_n \nu _T(v+u_n)\). Symmetrizing replaces \(a^{\rm cal}_n\) by \((\rho _n q^{\rm slack}_n+\rho _{-n}q^{\rm slack}_{-n})/2\) in
\[
 \mathbb E g(v)=\sum_{n\in\Z} a^{\rm cal}_n\nu_T(v-u_n).
\]
Reflection preserves the classes. The total active mass is at most $C\varepsilon M^3$ by the single $\lambda$ budget in Appendix~\ref{app:bank:head}. Every term of the weighted sum reuses the observed dates.

For the inactive weight let \(a(u)=\dist(u,J)\). On bad labels \(q^{\rm slack}_n\) has the bound of Appendix~\ref{app:bank:head}; the weight \(a^{\rm cal}_n\) has envelope \(\rho _n q^{\rm slack}_n\) and its reflection. For \(|n|\le L\), the number at distance \(\le h\) from the \(J\) edges is \(O(1+Lh)\). Consequently, for \(p\ge 3\),
\[
\begin{aligned}
 &\sum_{\substack{|n|\le L\\n\in \mathcal Z}}(1+Ta(u_n))^{-p}\le C(1+L/T),\\
 &\quad 
 \sum_{\substack{|n|\le L\\n\in \mathcal Z}}a(u_n)(1+Ta(u_n))^{-p}\le C(T^{-1}+L/T^{2}).
\end{aligned}
\]
Use the first estimate for powers \(|n|^r\) with \(r=0,1,2,4\) and the second for \(B(u_n)\le Ca(u_n)\). Weighting by the calendar envelope and summing the dyadic shells beyond \(M\) gives bounds \(C(M^{r-1}+M^r/T)\) and \(C((MT)^{-1}+T^{-2})\), respectively \((2s\ge 6)\). The \(n=0\) term is \(O(M^{-1}T^{-3})\), since \(a(0)=\tau \). At the fixed \(M/T\) ratio this gives
\[
 \sum_{n\notin \mathcal K}a^{\rm cal}_n(1+T\,\dist(u_n,J))^{-3}
 \le C[T^{-2}+\varepsilon ^{2/5}+\varepsilon T^{3}+\varepsilon ^{2/3}T]=C\Gamma_0.
\]
Using the integrated \(\nu _T\) tail and the active bound similarly yields \(\mathbb E w\le C\Gamma _0\). The pointwise alias bound and integrated window bound thus follow from separate counts.

Lastly direct averaging cancels the potentials in \(m\) and yields
\[
 \mathbb E m=\Delta^{-1}\real\int H(z)
 [1-zF_M(\operatorname{arg}(z^{2})/(2\pi ))^{2}]\,d\sigma (z)+O(\varepsilon ).
\]
This follows by applying the reconstruction only to bounded cross terms, costing \(O(\varepsilon )\) in \(L^{1}\). In \(V_\Gamma , F_M=0\) and \(\real H\) is uniformly positive. In \(V_1\), the real part of \(H(z)(1-z)\) is \(O(|z-1|^{2})\), and \(1-F_M^{2}\le CM^{2}|z-1|^{2}\); the synchronous contribution costs \(CM^{2}\varepsilon \). The exterior has mass \(O(\varepsilon )\). Therefore \(\mathbb E m\ge m_{\rm bank}-CM^{2}\varepsilon \) with \(m_{\rm bank}>0\). All constants in this section are independent of $A$, since \(M/T\) and both kernel orders were fixed before $A$. This is the exact bank and window lemma \eqref{eq:q35}.

\section{Permanent matching constructions from rational spectra}\label{app:qlower}
\subsection{Rational positive kernels within the exact contact arc}\label{app:qlower:kernel}

Fix a rotation and its exact physical triple constructed in Section~\ref{sec:cantor}, including the golden seed. The construction below uses that triple and the established spectral estimates. Choose an upper continued-fraction convergent \(\rho=p/q>\tau\) in lowest terms and put \(\delta=\rho-\tau\). The bounded-type inequalities give \(c/q^2\le\delta\le1/q^2\), and the ratios of successive upper denominators are bounded. The rational contact interval \(J_\rho =[\rho ,1-\rho ]\) is contained in the original exact \(J\).

Take $q$ large enough that $p/q<1/2$. We use the finite Tur\'an polynomial of Ivanov and Ivanov~\cite[Lemma~1 and Theorem~1, pp.~226--228]{ivanov}. With period $q$ and normalization $P_q(0)=1$, their zero set gives the equivalent sine product
\[
\begin{aligned}
 &P_q(x)=\prod_{m=1}^{p-1}
 \frac{\sin(\pi(x-a_m)/q)\sin(\pi(x-a_m-1)/q)}
      {\sin(\pi a_m/q)\sin(\pi(a_m+1)/q)},\\
 &\quad  a_m=\lfloor mq/p\rfloor.
\end{aligned}
\]
Indeed, for $p>1$ the $2(p-1)$ residues $a_m,a_m+1$ are distinct since $q/p>2$. Multiplication by $e((p-1)x/q)$ turns a trigonometric polynomial of degree at most $p-1$ into a polynomial of degree at most $2(p-1)$ in $e(x/q)$. These zeros and the value at zero therefore determine it uniquely; for $p=1$ the product is empty. The cited result gives nonnegative Fourier coefficients and the following support on representatives $0\le j<q$: \(P_q(j)>0\) precisely when \(j\equiv0\pmod q\) or \(\{j\rho \}\in J_\rho \), zero at the other residues. In particular all nonzero retained sample locations belong to the original arc. Define
\[
\begin{aligned}
 &G_q(j)=P_q(j)/\sum_{i=0}^{q-1}P_q(i),\\
 &\quad 
 B_q(v)=\sum_{j\bmod q}G_q(j)e(jv),\\
 &\quad  v\in q^{-1}\mathbb Z/\mathbb Z .
\end{aligned}
\]
The finite Fourier transform has nonnegative coefficients in the dual grid, is zero outside \(\|v\|\le (p-1)/q\), and satisfies \(B_q(0)=1\) and \(0\le B_q\le 1\) on the grid. Indeed the polynomial has Fourier degree $p-1$ and the quoted coefficients are nonnegative. Put \(\alpha _q=G_q(0)\). Finite inversion gives \(\alpha _q=q^{-1}\sum _v B_q(v)\le (2p-1)/q\). Thus the retained nonzero mass \(W_q=1-\alpha _q\) is bounded below by \(0.2\) for large \(q\).

The following estimates are uniform over the rational grids:
\[
\begin{aligned}
 &B_q(v)\le C\operatorname{dist}(v,J_\rho),\\
 &\quad 
 Q_q(0)-Q_q(v)\ge c\|v\|\quad(v\in q^{-1}\mathbb Z/\mathbb Z),
\end{aligned}
\]
where \(Q_q\) is the even-lag symbol defined in Appendix~\ref{app:qlower:even}. They are proved next.

\subsection{Uniform rational window estimates}\label{app:qlower:window}

Define \(b_q(x)=\sin(\pi \lfloor x\rfloor/q)\sin(\pi \lceil x\rceil/q)\), extended evenly and $q$-periodically. Set
\[
 T_q(u)=\prod_{m=0}^{p-1}b_q((m-u)/\rho),\qquad
 F_{q,\mathrm{rat}}(u)=T_q(u)/T_q(1/2)
\]
on \(J_\rho \), zero elsewhere. Changing the product index by an integer rotation, with the factor \(m=0\) supplying the missing sine square, gives for each nonzero residue
\[
 G_q(j)=\gamma_q F_{q,\mathrm{rat}}(u'_j) w_q(j),\qquad
 u'_j=\{j\rho\},\quad w_q(j)=\frac1{q^{2}\sin^{2}(\pi j/q)}.
\]
All quantities here use the genuine integer sample values; no one-sided limit replaces a retained sample. Use centered labels \(n\in[-q/2,q/2)\cap\Z\); for even \(q\) count the half-period residue only once. At each interior jump with label \(n\) the signed \(\log\) ratio of the two traces is the signed version of \(\log|\sin(\pi (n+1)/q)/\sin(\pi (n-1)/q)|\). For \(2\le |n|<q/2\), this is \(O(1/|n|)\) with consecutive differences \(O(1/n^{2})\), uniformly in \(q\). The endpoint actual value relative to its inner trace is \(\sin(\pi /q)/\sin(2\pi /q)\). At even \(q\) the possible central isolated value correction is \(O(q^{-2})\). These formulas use the three products at the left trace, the actual sample, and the right trace. Exactly one moving factor carries the centered label.

Every block of at most \(q\) rational rotation samples differs from the corresponding irrational block with the same initial point by at most \(1/q\). Bounded-type separation and discrepancy therefore give uniform \(O(\log(\ee N))\) interval discrepancy for any such block of length \(N\). The paired signed jumps of labels \(>R\) then have uniform tail \(O(\log(\ee R)/R)\) by Abel summation, since the centered log-jump magnitudes have inverse-linear bounds and inverse-square differences. This works up to the last centered label and includes its possible isolated point correction. Normalization at \(1/2\) supplies uniform upper and lower bounds for \(F_{q,\mathrm{rat}}\) on \(J_\rho \). Its truncation at \(R\) has total variation \(O(\log(\ee R))\) including the endpoint jumps and has uniform error \(O(\log(\ee R)/R)\) on that interval. For any fixed label \(j\), the rational sample \(F_{q,\mathrm{rat}}(u'_j)\) converges to the actual sample \(F_\tau(u_j)\) of Section~\ref{sec:cantor}; at all nonjump locations the normalized windows converge as well, since every finite table converges and the remaining tails have the stated uniform bound.

If \(W\) is a fixed smooth or Lipschitz multiplier on an interval containing \(J\) and its reflection, the sequence \(F_{q,\mathrm{rat}}(u'_k)W(u'_k)\) has centered partial sums \(O(\log^{2}(\ee N))\), for \(N\le q/2\), uniformly in \(q\). In fact approximate by the table cut at \(R\approx N\): its variation is \(O(\log(\ee N))\), and discrepancy pays its centered sum by \(O(\log^{2}(\ee N))\); the \(N\) times uniform approximation error is \(O(\log(\ee N))\). For a fixed jump cutoff \(H\), uniform grid quadrature bounds the difference between the mean of the finite rational table and its circle integral by \(O(\log(\ee H)/q)\). As \(q\to\infty\) the finite rational table converges almost everywhere to the corresponding finite irrational table, with a uniform bound. Restoring the omitted jumps changes the grid mean and the limiting circle integral by at most \(O(\log(\ee H)/H)\) each. Thus, first sending \(q\to\infty\) at fixed \(H\) and then \(H\to\infty\), the complete grid mean converges to \(\int F_\tau W\). For odd \(W\) under reflection the grid mean is exactly zero. We shall use these conclusions with the exact original multipliers \(A(u), I_1(u)\), and \(\sin(2\pi u)\).

On \(1\le x\le q/2, w_q(x)\le C/x^{2}, |w_q'(x)|\le C/x^{3}\), and for each fixed positive \(x, w_q(x)\to 1/(\pi ^{2}x^{2})\). Since \(F_{q,\mathrm{rat}}\) is uniformly bounded, the nonzero mass identity and \(G_q(1)>0\) with \(F_{q,\mathrm{rat}}(\rho )\) bounded below show \(c\le \gamma _q\le C\). This follows respectively from \(W_q\ge c\) and \(\sum _{j\ne 0}w_q(j)\le C\), and from \(G_q(1)\le 1\) and the uniform lower bound on its factor.

\subsection{Uniform even-row gap}\label{app:qlower:even}

All physical symbols in this section are evaluated at the chosen exact common root of Section~\ref{sec:cantor}. Use the even-lag pairing from Section~\ref{sec:construction}, with the real smooth coefficients $A$ and $I_1$ defined by $V=A+\ii I_1$ in Section~\ref{sec:cantor}. Define
\[
 Q_q(v)=\sum_{j\ne0}G_q(j)\{A(u'_j)\cos(2\pi jv)-I_1(u'_j)\sin(2\pi jv)\}.
\]
The convention for $I_1$ is the original paired convention, so that \(Q_q(0)-Q_q(v)\) is the weighted sum of \(A(1-\cos)+I_1 \sin\). Replacing $I_1$ by its negative is equivalent to reflecting \(v\); the proof controls both signs. Let \(m_{A,q}=q^{-1}\sum _{j\bmod q}F_{q,\mathrm{rat}}(u'_j)A(u'_j)\) (the \(F_{q,\mathrm{rat}}\) value at zero is zero). Put
\[
 d_{I,q}=\sum_{k=1}^{\lfloor(q-1)/2\rfloor} k w_q(k)F_{q,\mathrm{rat}}(u'_k) I_1(u'_k).
\]
The centered sums from Appendix~\ref{app:qlower:window}, Abel summation, and \(|(xw_q(x))'|\le C/x^{2}\) show that the part beyond \(K\) is \(O(\log^{2}(\ee K)/K)\), uniformly in \(q\). Thus \(d_{I,q}\to d_I/\pi ^{2}\), with \(d_I=\sum _{k\ge 1}F_\tau(u_k)I_1(u_k)/k\) in its paired orientation. Also \(m_{A,q}\to m_A=\int F_\tau A\).

The exact finite identity on the grid is
\[
 \sum_{k=1}^{q-1} w_q(k)(1-\cos(2\pi km/q))
       =2m(q-m)/q^{2} .
\]
It is the squared finite geometric sum identity (sum its modulus squared over the roots of unity of order $q$ and subtract the term at the root $1$). Subtract \(m_{A,q}\) from the coefficients of $A$ in the even difference. For \(s=\|v\|>0\), choose the centered representative \(v\in[-1/2,1/2)\). The rescaled functions
\[
 w_q(x)(1-\cos(2\pi xv))/s,\qquad w_q(x)\sin(2\pi xv)/s
\]
have magnitudes \(\le C/x\) and derivatives \(\le C/x^{2}\) on $[1,q/2]$, uniformly in \(s\). The same derivative estimate applies when the sine is replaced by \(\sin(2\pi xv)-2\pi xv\). Apply Abel summation to the mean-zero centered $A$ sequence and to the mean-zero $I_1$ sequence. The tail after \(K\) has bound \(C \log^{2}(\ee K)/K\) after division by \(s\). The fixed initial centered $A$ contribution tends to zero as \(s\to 0\); subtracting the linear sine term has the same property. The unpaired central index when \(q\) is even costs \(O(1/q)\) after division by \(s\ge 1/q\). The exact identity above therefore gives, uniformly along \(q\to \infty \) and \(s\to 0\),
\[
 \frac{Q_q(0)-Q_q(v)}{\gamma_q s}
 =2m_{A,q}(1-s)\ + 4\pi (v/s)d_{I,q}+o(1).
\]
Here \(v\in[-1/2,1/2]\) is taken with the endpoint convention above. The strict continued cusp margin of Section~\ref{sec:cantor} gives \(\pi ^{2}m_A-2\pi |d_I|>0\). Hence the limiting lower bound in this formula is strictly positive.

For \(s\) bounded away from zero, dominated convergence using the uniform inverse-square weight envelope and actual-sample convergence proves uniform convergence of the differences to the original continuous-phase even symbol, up to the fixed positive normalization. On compact subintervals away from zero the limiting gap is strictly positive. Combining the two regimes (or taking a contradicting sequence of grid points and passing to a subsequence) gives
\[
 Q_q(0)-Q_q(v)\ge c\|v\|
\]
for all nonzero grid \(v\) and sufficiently large \(q\). The strict cusp margin controls phases approaching zero. On compact phase sets away from zero, the positive gap follows from the continuous-phase estimate~\eqref{eq:ct-even}.

To bound \(B_q\) at the exterior of \(J_\rho \) take the nearest endpoint \(t\in \{\rho ,1-\rho \}\), put \(h=v-t\) with the shortest signed displacement. Both are grid points and \(B_q(t)=0\). Expand \(B_q(t+h)-B_q(t)\) into its cosine and sine differences. The cosine difference is bounded by \(C\sum w_q(k)(1-\cos(2\pi kh))\le C|h|\) by the exact finite identity. In the sine term the coefficient \(F_{q,\mathrm{rat}}(u'_k)\sin(2\pi kt)=\pm F_{q,\mathrm{rat}}(u'_k)\sin(2\pi u'_k)\) has mean zero and \(O(\log^{2}(\ee N))\) partial sums. The rescaled sine kernel \(w_q(k)\sin(2\pi kh)/|h|\) has the derivative and magnitude bounds just used. Abel summation gives a uniform \(O(1)\) bound, including the possible central index. Therefore \(B_q(v)\le C|h|\). On \(J_\rho \) it vanishes exactly.

\subsection{A uniform bound for all signed odd lags}\label{app:qlower:odd}

Use the paired weight \(b_X(x)=(1+c)x/(a-d_0x^2)\) from Section~\ref{sec:cantor}, evaluated at \(x=\cos\theta\). Write $K=\mathcal{K}_\tau$ and use the actual lag law~\eqref{eq:ct-lag}. For each nonzero residue \(j\) with \(G_q(j)>0\), assign mass \(G_q(j)(1-b_X(\cos \pi u'_j))\) to \(z_j=\exp(\ii\pi u'_j)\). Average this measure with its conjugate reflection. The original bound \(|b_X|<0.7\) makes these masses positive; pairing \(j\) and \(-j\) proves that their total is \(W_q\). If \(q\) is even the self-paired residue has \(b_X=0\) and the same formula holds without double counting. Divide by \(W_q\) to get a probability. Before this final normalization, and in the original paired symbol units, the exact rows are
\[
 C'_{1+2k}=\alpha_q-B_q(k\rho),\qquad C'_{2k}=Q_q(k\rho).
\]
These pointwise identities hold on the rational grid, including its self-paired point, by the same algebra as~\eqref{eq:pairs}. Every point is in the exact original contact arc. Consequently the original true signed law, supported on \(l_{k}=\lambda _{1+2k}\), gives
\[
 C'_0=\sum_k l_k C'_{1+2k}=\alpha_q-E_q,\qquad
 E_q=\sum_{k\in K}l_k B_q(k\rho)\ge0.
\]
All even rows satisfy \(C'_0-C'_{2k}\ge 0\) by Appendix~\ref{app:qlower:even}. Each odd row has slack at least \(-E_q\). The next estimate, $E_q\le Cq^{-5}$, sums leakage over the full signed lag law.

The labels \(\pm 1\) have \(B_q(k\rho )=0\). For any other good \(k\) with \(B_q(k\rho )>0\), the displacement of \(k\tau \) to \(k\rho \) and of the endpoints is at most \((|k|+1)\delta \). But the original good label has edge distance at least \(c/(|k|+1)\) by bounded-type separation. Thus leakage is possible only for \(|k|\ge cq\). For a dyadic shell \(N\le |k|<2N\) the number of such labels is at most \(C(1+N^{2}\delta )\), by bounded-type separation in the two short edge strips; this bound remains valid even when the strips cover the circle. The rational edge bound gives \(B_q(k\rho )\le C N\delta \) (or the smaller bound one). With the original \(\lambda _{1+2k}\le CN^{-4}\), the entire shell contributes at most
\[
 C N^{-4}(1+N^{2}\delta )N\delta =C(\delta/N^{3}+\delta^{2}/N).
\]
Summing shells starting at $cq$ and using \(\delta \le q^{-2}\) proves \(E_q\le Cq^{-5}\). After normalization by \(W_q\) and conversion to the physical \(H\) symbol the same order holds. This is a bound on the entire signed law.

\subsection{Compensating the lag error by decreasing the radius}\label{app:qlower:radius}

Let
\[
\begin{aligned}
 &a_*=1+\beta-(L+\mu)/2,\quad b_*=(L-\mu)/2,\\
 &\quad P_r=r+\beta/r,\quad Q_r=r-\beta/r,\\
 &\quad m_r(\theta)=\frac{P_r\cos\theta-a_*+\ii Q_r\sin\theta}{b_*},\\
 &\quad g_r=1-|m_r|^{2},\quad s_r=\imag m_r.
\end{aligned}
\]
These use the chosen physical \(\beta , \mu , L\), without retuning. The signed unit-radius physical \(H\) equals \(b_{*}^{2}(g_1+2\ii s_1)\) in the convention of the original pairing. For \(r\in [\sqrt{\beta },1]\), on the original arc \(|\cos \theta |<0.4\) the original physical rational bounds give \(g_r>0.5\). One can use the upper bounds \(|P_r \cos\theta -a_{*}|\le 0.4(1+\beta )+|a_{*}|\) and \(|Q_r \sin\theta |\le 1-\beta \) together with the original root box. Furthermore
\[
 \partial_{\log r}g_r=-2 Q_r(P_r-a_*\cos\theta)/b_*^{2}\le0.
\]
With \(c_r=Q_r/(1-\beta ), 1-c_r=(1-r)(1+\beta/r)/(1-\beta )\ge 1-r\). Thus \(g_r-c_rg_1\ge (1-r)/2\). For every signed integer \(n\),
\[
 \mathcal{L}_{n,r}^{\pm}=g_r[\cosh(n\log r)-\cos(n\theta)]\pm2s_r\sin(n\theta)
\]
satisfies the pointwise decomposition
\[
 \mathcal{L}_{n,r}^{\pm}
 =c_r\mathcal{L}_{n,1}^{\pm}+(g_r-c_rg_1)(1-\cos(n\theta))
       +g_r[\cosh(n\log r)-1].
\]
Under the positive rational spectrum, the unit-radius odd rows have integrated slack \(\ge -Cq^{-5}\), the even rows \(\ge 0\). For odd \(n\), reflection and \(|b_X|<0.7\) give \(\int (1-\cos(n\theta ))\ge 0.3\): the unpaired cosine contributions from the two branches cancel and the normalized asymmetry is bounded in absolute value by \(0.7\). Take
\[
 r=1-A_0q^{-5}
\]
with fixed sufficiently large \(A_0\), independent of \(q\). For large $q$ the radius lies in $[\sqrt{\beta},1)$. The radial payment makes every integrated odd and even row nonnegative, in both signs and for every integer $n$. The hyperbolic term gives strict slack at nonzero multiples of $q$.

\subsection{One static function for infinitely many actual dates}\label{app:qlower:static}

Let \(O\) be the real orthogonal direct sum of rotations at the retained angles, and choose \(x_0\) in the planes with squared amplitudes equal to the normalized masses, so \(\|x_0\|=1\). The real dimension is at most $2(q-1)$. Define \(x_i=r^i O^i x_0\) for all \(i\ge -1\). Only \(i\ge 0\) are gradient-query dates. Define at those dates
\[
\begin{aligned}
 &p_i=(1+\beta-\mu)x_i-\beta x_{i-1}-x_{i+1},\\
 &\quad v_i=x_i-p_i/\Delta,\quad
 \psi_i=\tfrac12\langle p_i,v_i\rangle,\qquad \Delta=L-\mu .
\end{aligned}
\]
In each plane \(p_i=b_{*}(1-m_r)x_i, v_i=(1+m_r)x_i/2\) in complex notation. Consequently the exact scaled slack \(b_{ij}=\psi _j-\psi _i+v_i\cdot (p_i-p_j)\), divided by the positive factor \(b_*r^{i+j}/2\), is the integrated signed expression of Appendix~\ref{app:qlower:radius}, with the sign determined by $j-i$. Indeed the two diagonal terms contribute \(g_r \cosh((j-i)\log r)\) and the cross term contributes \(g_r \cos((j-i)\theta )\) plus or minus \(2s_r \sin((j-i)\theta )\). The comparisons to the minimizer are also nonnegative, since \(p_\star=v_\star=0\) and \(\psi_\star=0\) there and \(\psi _i=(p_i\cdot v_i)/2\ge 0\). Thus every actual pair and both minimizer directions satisfy the static convex interpolation inequalities.

With \(\mathbb N_0=\{0,1,2,\ldots\}\), define on the dual variable \(p\)
\[
\begin{aligned}
 &\varphi(p)=\sup_{i\in\{\star\}\cup\mathbb N_0}
       \{\psi_i+\langle v_i,p-p_i\rangle\},\\
 &\quad 
 f(x)=\frac\mu2\|x\|^{2}+
      [\varphi+\|\cdot\|^{2}/(2\Delta)]^*(x).
\end{aligned}
\]
The slopes and offsets are bounded \((r<1)\), so \(\varphi \) is finite and closed convex. All comparisons imply \(\varphi (p_i)=\psi _i\) and \(v_i\in \partial \varphi (p_i)\). Adding the quadratic yields \(x_i\in \partial [\varphi +\|\cdot \|^{2}/(2\Delta )](p_i)\). This function is \(1/\Delta\)-strongly convex; its conjugate is everywhere differentiable with \(\Delta\)-Lipschitz gradient. Thus $f$ is globally $C^{1,1}$, $\mu$-strongly convex, and $L$-smooth, with \(f(0)=0\), \(\nabla f(0)=0\) and \(\nabla f(x_i)=\mu x_i+p_i\). In particular the heavy-ball update at every query date is exactly the prescribed \(x_{i+1}\). The dual supremum includes the minimizer and every query date. The resulting single static objective realizes the whole prescribed trajectory.

Because the two components of the complete state each have exact radial scaling, \(\|(x_i,x_{i-1})\|=r^i\|(x_0,x_{-1})\|\) for every \(i\ge 0\). Extend the function by adding the lower quadratic on the orthogonal complement and the orbit by zero coordinates to reach any larger dimension. Select the largest upper denominator with \(2(q-1)\le d\); bounded consecutive ratio gives \(q\ge cd\) for all sufficiently large \(d\). This proves
\[
 R_d\ge1-Cd^{-5},\qquad Q_d\ge c d^5
\]
in the complete-state normalization and half-time definition, using the \emph{same permanent orbit}. For the rate take every \(N\) in the actual gain definition; for half-time every \(N\le \log(1/2)/\log r\) has actual gain at least \(1/2\). Both conclusions follow directly from the norms on this orbit.

\section{Bounded-type rotation arithmetic and moving-node recovery}\label{app:bt}
This appendix establishes the arithmetic and analytic estimates for the family theorem. Throughout, $\tau\in(0,1/2)$ is a fixed irrational with partial quotients bounded by $A_0$. Write $e(t)=\exp(2\pi\ii t)$, $u_n=\{n\tau\}$, $I=[-\tau,\tau]$, $J=[\tau,1-\tau]$ on the circle,
$\mathcal K=\{n\ne0:u_n\in J\}$, $\mathcal Z=\{n\ne0:u_n\notin J\}$.
Use the unnormalized product $P=P_\tau$, $\mathscr S(z)=z^2P(z)$ from Section~\ref{sec:cantor}. In this appendix the unnormalized positive window is denoted $B_0$; thus the normalized kernel of the main text is $B_\tau=B_0/B_0(0)$. All fixed constants may depend on $\tau$ or on $A_0$ and a fixed interval of rotation numbers bounded away from $0,1/2$.

\subsection{Discrepancy and complex product bounds}\label{app:bt:product}
For the convergents $p_l/q_l$ the signs of $q_l\tau-p_l$ alternate and
\[
 (q_l+q_{l+1})^{-1}<|q_l\tau-p_l|<q_{l+1}^{-1},
 \quad q_{l+1}\le(A_0+1)q_l,\quad q_{l+2}\ge2q_l .
\]
Best approximation of the second kind gives
$\|n\tau\|_\T\ge c_0/|n|$ for every nonzero $n$. In a block of $q_l$ consecutive indices, compare the rotation to a translated grid of mesh $1/q_l$: its points move by at most $1/q_l$, so the count in any circular interval differs from $q_l$ times its length by a bounded constant. A greedy decomposition of an arbitrary block into convergent-denominator blocks uses at most $A_0+1$ per level and $O(\log(\ee N))$ levels. For an arc $U$ with $|U|\le c_2/R$, first decompose only into denominators at least $R$. The remainder has length $O(R)$ and contains $O(1)$ points in $U$ by separation. Thus, for any starting index and either direction,
\begin{equation}\label{eq:bt-local}
 |\#\{u_n\in U\}-N|U||\le C_{c_2}[1+\log^+(N/R)] .
\end{equation}
The global version costs $O(\log(\ee N))$. Integration of interval discrepancies against a bounded-variation test gives the same bound for centered sawtooth block sums. The fractional part of $1/\tau$ has the same partial-quotient bound, so these estimates also apply to the product labels.

The positive roots of $P$ are the disjoint neighboring pairs
$a_l=\lfloor l/\tau\rfloor$, $b_l=a_l+1$, $l\ge1$, exactly the positive bad labels. Indeed $|n\tau-l|<\tau$ means $n$ lies between $l/\tau-1$ and $l/\tau+1$; $\pm1$ are good endpoints. The product converges normally on compact sets, and $\mathscr S$ has a double zero at $0$ and simple zeros at the bad labels. At positive good integers there are an even number of preceding simple positive roots, so $\mathscr S(n)>0$ there and by evenness at negative good integers.

For the comparison with $S_0(z)=(\sin(\pi\tau z)/(\pi\tau))^2$ put
$C_0=\prod_{l\ge1}(l/\tau)^4/(a_l^2b_l^2)$.
The proof in Appendix~\ref{app:bank:rotation} uses the golden identity $1/\tau=3-\tau$ only to bound block sums of $1-2\{l/\tau\}$. The discrepancy estimate above provides exactly this bound here. The reference points are equally spaced, and the actual simple zeros are distinct integers. Thus the normalization again converges to a positive number, and the two comparisons in that proof give
$|\mathscr S(z)|\asymp\exp(2\pi\tau|\imag z|)$ for $|\imag z|\ge2$ or $\real z\in\Z+1/2$, as well as
\begin{equation}\label{eq:bt-samples}
 c\le \mathscr S(k)\le C\ (k\in\mathcal{K}),\qquad
 c\le |\mathscr S'(n)|\le C\ (n\in\mathcal{Z}).
\end{equation}
The maximum modulus principle between the vertical lines gives
$|P(z)|\le C\exp(2\pi\tau|\imag z|)/(1+|z|^2)$ globally. In the Fourier transform $B_0(v)=\int_\R P(x)e(xv)\,dx$, a contour shift to height $Y$ gives a bound $Ce^{-2\pi(v-\tau)Y}/Y$ for $v>\tau$; the lower shift treats $v<-\tau$. Vertical sides vanish by the global bound. Fourier inversion and periodization show $B_0(v)=\sum_nP(n)e(nv)$ on the centered circle, with zero on $J$.

\subsection{The reciprocal window}\label{app:bt:reciprocal}
Take convergents $\rho=p/q\to\tau$ with $0<\rho<1/2$. Define
\begin{align*}
 P_q(z)&=\prod_{m=1}^{p-1}
 \frac{\sin(\pi(z-A_m)/q)\sin(\pi(z-A_m-1)/q)}
      {\sin(\pi A_m/q)\sin(\pi(A_m+1)/q)},\\
 A_m&=\lfloor mq/p\rfloor,\qquad
 S_q(z)=(q/\pi)^2\sin^2(\pi z/q)P_q(z).
\end{align*}
The $q$-periodic even trigonometric polynomial $S_q$ has degree $p$ in $e(z/q)$, with double root $0$ and simple bad integer roots modulo $q$, and $S_q=z^2+O(z^4)$ at zero. Reflection pairs $m,p-m$, since $A_{p-m}=q-A_m-1$, yielding two factors of the form $1-\sin^2(\pi z/q)/\sin^2(\pi A/q)$. If $p$ is even, the central pair is self-reflected ($q$ odd) and gives one such factor. For $m\le p/2$ each sine denominator is at least $cm/q$. On compact $z$-sets the log tail beyond $m=H$ is $O_z(\sum_{m>H}m^{-2})$. Fixed floors stabilize and $S_q\to \mathscr S$, $P_q\to P$ locally uniformly, including derivatives.

Let $b_q(x)=\sin(\pi\lfloor x\rfloor/q)\sin(\pi\lceil x\rceil/q)$, with the actual squared sine at integer $x$. Write
\[
 R_q(v)=\prod_{m=1}^{p-1} b_q((m-v)/\rho),\qquad
 a_q(v)=\frac{\pi R_q(0)}{q\sin(\pi/q)R_q(v)}
 \quad(0<v<\rho).
\]
Extend $a_q$ oddly to $(-\rho,0)$ and set it zero elsewhere, including the three endpoint values. The factors of $R_q$ are positive. Including the zero double root in the cyclic list of root pairs, shift the list by $\lfloor n\rho\rfloor$ at a bad integer $n$. The unique pair containing $n$ contributes derivative
$\operatorname{sgn}(r)(\pi/q)\sin(\pi/q)$, where $r$ is the centered phase of $n\rho$; the remaining pairs are exactly $R_q(|r|)$. The two sine signs cancel on wrapping a pair. Consequently
\begin{equation}\label{eq:bt-rsample}
 a_q(\{n\rho\})=1/S_q'(n)\quad(n\text{ bad modulo }q).
\end{equation}

To pass to the limit, compare a rational block of length $N\le q$ with the irrational block from the same starting phase. The drift is at most $1/q$ and separation of the irrational block bounds the count affected at each interval endpoint by $O(1)$. Thus the rational interval discrepancy is $O(\log(\ee N))$. At a nonzero centered jump label $h$ with $2\le |h|\le q/2$, the magnitude of the full logarithmic jump of the reciprocal product is determined by
$g_q(h)=\log(\sin(\pi(h+1)/q)/\sin(\pi(h-1)/q))$ for $h>0$.
The cotangent formula and its derivative give $|g_q(h)|\le C/h$, $|g_q'(h)|\le C/h^2$.
The negative label has the opposite jump. When $q$ is even the central point has no full jump and its point correction is $O(q^{-2})$. These facts follow by using the left, actual and right values of $b_q$ at an integer. For jumps between $0$ and $v$ the paired interval-count means cancel. Abel summation bounds the high-label log tail past $H$ by $C\log(\ee H)/H$ uniformly in $v,q\ge2H$, and the actual point correction by $C/H$. Fixed labels converge, their ratios tending to $(h+1)/(h-1)$, and $a_q(0+)=\pi/(q\sin(\pi/q))\to1$. Therefore $a_q$ is uniformly bounded above and away from zero on its positive support. The finite jump tables define a regulated odd limit $a$ with the same bounds on $(0,\tau)$, zero on $J$ and at $0$. At every continuity point of $a$ the uniform tail bound gives $a_q(v)\to a(v)$, hence convergence almost everywhere. Values at moving sample points are treated separately below. Truncate to fixed $H$, take the rational-grid limit of each finite step approximation (the finite jump and point errors are $O_{H,j}(1/q)$ for Fourier test $e(-jv)$), and then take $H\to\infty$. This proves
\[
 q^{-1}\sum_{n\bmod q}a_q(\{n\rho\})e(-jn\rho)\longrightarrow\widehat a(j).
\]
At each fixed bad $n$ the finite jump ordering and actual-value correction converge, so~\eqref{eq:bt-rsample} gives $a(u_n)=d_n=1/\mathscr S'(n)$. Write $d_n=0$ on good labels and at zero. At an interior bad $u_h$, the left, actual and right inverse-product values have ratios $h/(h-1),1,h/(h+1)$. Therefore
\begin{equation}\label{eq:bt-mid}
 a(u_h)=(1-h^{-2})a_{\rm mid}(u_h)\quad(h\ne0),
\end{equation}
where the midpoint is the mean of the two traces. For $\pm1$ the actual value is zero and the midpoint is a half-trace; for internal good points both vanish. At zero the traces are $\pm1$ and the actual value is zero.

For $|k|<p$ integrate $e(-kz/q)/S_q(z)$ on a period rectangle. The vertical edges cancel, and the horizontal integrals vanish as their heights grow because the top and bottom trigonometric coefficients of $S_q$ are nonzero. The double-pole residue at zero is $-2\pi\ii k/q$. Thus
\[
 \sum_{n\ {\rm bad}\bmod q}\frac{e(-kn/q)}{S_q'(n)}
 =2\pi\ii k/q.
\]
For any fixed bad $j$, choose $k$ to be the centered representative of $jp\bmod q$, so $|k|<p$ eventually. Divide by $q$ and pass to the limit with~\eqref{eq:bt-rsample}. It gives $\widehat a(j)=0$; $\widehat a(0)=0$ by oddness. Let
$A(z)=\int_I a(v)e(-zv)\,dv$.
Then $zA(z)/\mathscr S(z)=A(z)/(zP(z))$ is even entire. On half-integer square boundaries of size $H$, the product bound and the estimate $|A(z)|\le C\exp(2\pi\tau|\imag z|)/(1+|\imag z|)$ give a bound $CH$ for the quotient. Cauchy's derivative estimates force degree at most one, and evenness forces a constant. Its value at zero follows by differentiation:
\begin{equation}\label{eq:bt-recip}
 A(z)=-\ii\kappa zP(z),\qquad
 \kappa=4\pi\int_0^\tau v a(v)\,dv>0.
\end{equation}
It follows that $B_0'=-(2\pi/\kappa)a$ weakly. Integrating from either endpoint, $B_0$ is even, nonnegative, Lipschitz, zero precisely on $J$ and comparable to distance to $J$ on $I$.

\subsection{Complementary positive window and its jumps}\label{app:bt:complement}
Define $K_0(x)=\lfloor x\rfloor\lceil x\rceil/x^2$ for nonzero $x$, with its actual value $1$ at integers. On $J$ define the unnormalized complementary window
\[
 F_{\rm raw}(v)=\frac{C_0}{(\pi\tau)^2}\sin^2(\pi v)
       \prod_{l\in\Z}K_0((l-v)/\tau).
\]
It is zero outside $J$ and takes its actual half-value at the two endpoints. Dividing the product $\mathscr S(n)$ by $S_0(n)$ separates the normalization $C_0$ and the factors $K_0(l/\tau-n)$. Inserting the factor $K_0(-n)=1$ and shifting the labels by $\lfloor n\tau\rfloor$ gives $F_{\rm raw}(u_n)=\mathscr S(n)$ at each good label. Both tails converge separately: for large noninteger $x$, $\log K_0(x)=(1-2\{x\})/x+O(x^{-2})$, and the reciprocal sawtooth discrepancy and Abel summation bound the tail by $C\log(\ee H)/H$ uniformly on $J$. A fixed $v$ has at most one exceptional integer factor. Finite factors are positive and separated from zero (the arguments have modulus at least $1$), and $\sin^2(\pi v)$ is bounded below. Thus $F_{\rm raw}$ has positive two-sided bounds on $J$ and is reflection-even.

On an interval without jumps, the log derivative of a symmetric finite product is $2\pi\cot\pi v+2\sum_{|l|\le H}(l-v)^{-1}=O(1/H)$, by the symmetric cotangent expansion. At an internal actual node $u_h$, the factor from $x=-h$ gives ratios $(h-1)/h,1,(h+1)/h$ for the left, actual and right values. For the endpoints $\pm1$ the outside value is zero and the inside value is twice the actual value. In all cases the full jump is
\begin{equation}\label{eq:bt-jump}
 \Delta_hF_{\rm raw}=2F_{\rm raw}(u_h)/h=2hP(h)\quad(h\in\mathcal{K}).
\end{equation}
Normalize finite log-jump step tables at $1/2$, keeping the jumps for $|h|\le H$, including the two full endpoint jumps. The paired jump coefficients $\log((h+1)/(h-1))$ have modulus $O(1/h)$ and derivative $O(h^{-2})$ for $h\ge2$. Positive and negative interval-count means cancel. Abel summation and the continuous-derivative estimate give uniform relative error $O(\log(\ee H)/H)$, including actual point corrections $O(1/H)$. The sum of absolute retained jumps is $O(\log(\ee H))$; hence their accumulated amplitude error relative to the true jumps tends to zero. Distributional differentiation therefore gives
\begin{equation}\label{eq:bt-fprime}
 F_{\rm raw}'=\lim_{H\to\infty}\sum_{\substack{h\in\mathcal{K}\\|h|\le H}}
             2hP(h)\delta_{u_h}\quad\hbox{in }\mathcal D' .
\end{equation}
We use the limit in the distributional sense; a finite total-variation bound is unnecessary. Fourier testing,~\eqref{eq:bt-recip}, and Abel convergence to the midpoint of a regulated function yield, for $n\ne0$,
\[
 2\pi\ii n\widehat{F_{\rm raw}}(n)=2\lim_H\sum_{|h|\le H}hP(h)e(-nh\tau),
 \qquad \widehat{F_{\rm raw}}(n)=-\frac{a_{\rm mid}(u_n)}{\pi\kappa n}.
\]
The first identity establishes the symmetric convergence used in the second; the Abel limit agrees with it. By~\eqref{eq:bt-mid}, $\widehat{F_{\rm raw}}(n)=0$ at internal good labels, and at bad labels it equals $-1/[\pi\kappa n(n^2-1)P'(n)]$.

The entire function $G_{\rm raw}(z)=\int_J F_{\rm raw}(v)e(-z(v-1/2))\,dv$ satisfies
$|G_{\rm raw}(z)|\le C\exp(2\pi(1/2-\tau)|\imag z|)/(1+|\imag z|)$.
The quotient
$G_{\rm raw}(z)z(z^2-1)P(z)/\sin\pi z$
is even entire: at bad integers the factor $P$ cancels the zero, at internal good integers the Fourier coefficient vanishes, and at $0,\pm1$ the polynomial factor suffices. On the half-integer square contours the quotient is $O(H)$ by the complex product estimate. Cauchy's inequalities and evenness make it constant, with value $-1/(\pi^2\kappa)$ by evaluating a removable bad point using the formula for $\widehat{F_{\rm raw}}(n)$. In particular,
\begin{align}
 G_{\rm raw}(z)&=-\frac{\sin\pi z}{\pi^2\kappa z(z^2-1)P(z)},\notag\\
 \widehat{F_{\rm raw}}(0)&=\frac1{\pi\kappa},\qquad
 \widehat{F_{\rm raw}}(\pm1)=-\frac1{2\pi\kappa P(1)},\notag\\
 (B_0*F_{\rm raw})(v)&=\frac{1-\cos(2\pi v)}{\pi\kappa}.\label{eq:bt-convolution}
\end{align}
The last formula holds because the common nonzero integer Fourier modes are only $0,\pm1$. In the notation $A_*=\pi\kappa$, the reciprocal sample identity becomes
\begin{equation}\label{eq:bt-d}
 d_n=-A_*(n-1/n)\widehat{F_{\rm raw}}(n)\quad(n\ne0).
\end{equation}

\subsection{Local jump tails and the complete Green kernel}\label{app:bt:green}
Set $L_R(v)=F_{\rm raw}(v)-\sum_{h\in\mathcal{K},\,0<|h|\le R}
 \Delta_hF_{\rm raw}\,{\bf1}_{u_h<v}$ on the periodic representative. The total of retained jumps is zero by reflection. Take side traces at retained jumps and let $D_R=L_R'$. For a subinterval of $J$ of length at most $1/R$, the high-label logarithmic increment is $O(1/R)$: use~\eqref{eq:bt-local} for the two reflected arcs, subtract their equal expected counts, and sum by parts with $\int_R^\infty(1+\log(t/R))t^{-2}\,dt=2/R$. Match the finite jump table to the true right trace at the left endpoint. Low jumps then have the same ratios and their amplitude errors on this interval are $O(1/R)$. There are only $O(1)$ low labels in the interval by separation. Subtracting their full actual jumps yields
\begin{equation}\label{eq:bt-osc}
 \operatorname*{ess\,osc}_{U}L_R\le C/R\quad(|U|\le1/R,\ U\subset J),
\end{equation}
including side traces from inside $U$. The endpoint jumps have been removed, so $L_R$ is continuous there. Partitioning $J$ into $O(R)$ intervals shows that both $L_R$ and the low-jump step table have bounded oscillation on all of $J$.

For $x\in\mathcal{K}$ define the complete $L^2$ kernel
\[
 \mathcal K_x(v)=\sum_{n\in\mathcal{Z}}\frac{d_n e(-nv)}{x-n}.
\]
Integration of $e(-zv)/[\mathscr S(z)(z-x)]$ around half-integer contours, for $|v|<\tau$, has vanishing remainder by the complex product bounds (horizontal edges decay, vertical integrals are $O_v(1/H)$). Including the double pole at zero yields
\begin{equation}\label{eq:bt-kin}
 \mathcal K_x(v)=e(-xv)/\mathscr S(x)-1/x^2+2\pi\ii v/x\quad(v\in I^\circ).
\end{equation}
The symmetric sums agree with the $L^2$ kernel there. Put
$G_{\rm sm}(v)=\sum_{n\ne0}\widehat{F_{\rm raw}}(n)n^{-2}e(-nv)$.
Its derivative is uniformly bounded by Cauchy--Schwarz. By~\eqref{eq:bt-d},
\begin{equation}\label{eq:bt-ode}
 \mathcal K_x'+2\pi\ii x\mathcal K_x=A_*F_{\rm raw}'-A_*G_{\rm sm}'.
\end{equation}
Thus $\mathcal K_x-A_*F_{\rm raw}$ has an absolutely continuous representative on the circle, and its trace at the left endpoint of $J$ is bounded using~\eqref{eq:bt-kin} and the full jump of $F_{\rm raw}$.

Consider a positive return $k$ with $0<\delta=u_k\le C/r$ and
$s=\sigma(1+k)\in\mathcal{K}$, $\sigma\in\{-1,1\}$, $r=|s|\ge2$. Solve~\eqref{eq:bt-ode} from the left endpoint of $J$ to $v\in J$. In the low-jump sum $|h|\le r$, replace $e(su_h)$ by $e(\sigma u_h)$: the discrepancy is bounded by $C\sum_{|h|\le r}|\Delta_hF_{\rm raw}||h|\delta\le Cr\delta$. The slow weighted jump sum is bounded by integration by parts against the bounded-oscillation step table. For the high tail $D_r$, partition into intervals of length at most $1/r$ and subtract the left trace of $L_r$ on each. By~\eqref{eq:bt-osc}, integration against the fast exponential costs $O(1/r)$ per interval, including both endpoints, and hence $O(1)$ in total. Artificial partition points may avoid the countable jumps, and the original endpoint jumps are retained in the trace connection. The term involving $G_{\rm sm}'$ is bounded directly. This proves the uniform moving-node bound
\begin{equation}\label{eq:bt-kmoving}
 \operatorname*{ess\,sup}_{v\in J}|\mathcal K_s(v)|\le C ,
\end{equation}
including the required side traces. The constant may depend on the fixed bound on $r\delta$.

For any $E_Q\subset\mathcal{K}\cap[Q/2,Q]$ we also have
\begin{equation}\label{eq:bt-kvector}
 \operatorname*{ess\,sup}_{v\in\T}\sum_{x\in E_Q}|\mathcal K_x(v)|^2\le CQ.
\end{equation}
Indeed take the cutoff $\chi(n)=2(1-|n|/(4Q))_+-(1-|n|/(2Q))_+$, equal to one up to $2Q$ and zero past $4Q$. Its convolution kernel has $L^1$ norm at most three as a difference of Fej\'er kernels. The low sequence $d_n\chi(n)e(-nv)$ has $\ell^2$ norm $O(\sqrt Q)$. The integer Hilbert transform with coefficients $1/k$ for $k\ne0$ has bounded $\ell^2$ norm (its Abel Fourier multiplier has modulus at most $\pi$), giving the same output bound. In the high part use
$1/(x-n)=-1/n+x/[n(x-n)]$.
The first term is the high-pass of
$\sum d_n e(-nv)/n=-A_*[F_{\rm raw}-\widehat{F_{\rm raw}}(0)-G_{\rm sm}]$,
a bounded function; the second is absolutely bounded by
$C\sum_{|n|>2Q}Q/n^2$. Thus each high output is $O(1)$, and~\eqref{eq:bt-kvector} follows.

For a general good nonzero $x$ and $v\in J$, put $h=\dist(v,\partial J)$ and $R=\max(2,|x|)$. Solve~\eqref{eq:bt-ode} from the nearer interior edge trace. Nonendpoint retained jumps along that segment have labels $|l|\ge c/h$ by separation; each dyadic shell of size $L$ contains at most $CLh$ such labels and has absolute jump mass at most $Ch$. The low jumps thus cost $Ch(1+\log(\ee +Rh))$. For the high tail subtract its starting trace on each of $O(1+Rh)$ intervals of length at most $1/R$ and integrate by parts with the exponential;~\eqref{eq:bt-osc} costs $C/R$ per interval. The bounded derivative of the reciprocal primitive and the edge trace cost a constant. Consequently
\begin{equation}\label{eq:bt-klocal}
 |\mathcal K_x(v)|\le C[1+h\log(\ee +|x|h)]
\end{equation}
for the one-sided or Abel traces at jumps. This is the kernel estimate needed by the single-interior-band test; the stronger moving-node estimate is used in the matrix recovery.

\subsection{Difference shells and moving return nodes}\label{app:bt:returns}
The return geometry is shown in Figure~\ref{fig:folded-window}.

Choose a fixed interval $J_{\rm nar}\Subset J$ of length
$\ell<\min(\tau/4,(1-2\tau)/4,c_0/(j_{\rm nar}+1))$, where $j_{\rm nar}$ is large enough that $j_{\rm nar}\inf_{n\in\mathcal{Z}}|d_n|\ge8$. Set
$E_Q=\{q\in[Q/2,Q]\cap\Z:u_q\in J_{\rm nar}\}$.
Discrepancy gives $|E_Q|\asymp Q$. If $p\ne q$ are in $E_Q$, write $j=q-p$ and $\theta_j=u_q-u_p$ as a centered phase. Then $j\in\mathcal{Z}$, $0<|\theta_j|\le\ell$ and $|j|\ge j_{\rm nar}$. Use a smooth nonnegative dyadic partition $\chi_h^\sigma(\theta)$ of the nonzero difference phases, with sign $\sigma\in\{-1,1\}$, dyadic scale $h$ and support $\sigma\theta\in[h/2,2h]$. Each sampled smooth multiplier has Fourier $\ell^1$ bound independent of $h$ (rescale a $C^2$ bump, with coefficient bound $C\min(h,1/(hn^2))$). A nonempty layer has $h\ge c/Q$, contains at most $CQh$ labels, and its labels and their differences have modulus at least $c/h$ by separation; in particular $\sum |j|^{-2}\le Ch^2$ on the layer.

Choose the smallest positive-return convergent denominator $k\ge L\max(h^{-1},\sqrt Q,j_{\rm nar},20)$, for a sufficiently large fixed $L$. The ratio of successive denominators on the positive-return side is bounded, so, with $s=\sigma(1+k)$ and $r=|s|$,
\begin{equation}\label{eq:bt-return}
 r\asymp\max(h^{-1},\sqrt Q,1),\quad
 0<\delta=u_k\asymp r^{-1},\quad \delta<h/16,\quad r\le CQ.
\end{equation}
Choose $L$ also to ensure $\delta<\min(\tau,1-2\tau)/16$. Then $s\in\mathcal{K}$ at edge distance $\delta$. Let
$\gamma_n=\dist(u_n,\{0\}\cup J)$ on the circle. The centered phase of $j-s$ is $\sigma(|\theta_j|-\tau-\delta)$, giving $j-s\in\mathcal{Z}$ and $\gamma_{j-s}\ge ch$. The two exceptional roots $n_0=s-\sigma$, $n_1=s-2\sigma$ are nonzero bad labels with $\gamma_{n_i}=\delta$. Their partners have phases $\sigma(|\theta_j|-\delta)$ for $j-n_0$ (bad and nonzero), and $\sigma(\tau+|\theta_j|-\delta)$ for $j-n_1$ (internal good, edge distance at most $2h$, $|j-n_1|\ge2$). There is no root at $s$ itself.

The near-root sum, excluding exactly those two exceptions, satisfies
\begin{equation}\label{eq:bt-near}
 \sum_{\substack{n\in\mathcal{Z},\,|n|\le2r\\ n\ne n_0,n_1}}
       \frac{\gamma_n^{-3}}{(s-n)^2}\asymp r
\end{equation}
for large $r$. For the upper bound put $v=s-n$. The distances from $u_n$ to $0,\tau,-\tau$ are respectively the circle distances of
$(\sigma-v)\tau+\sigma\delta$, $-v\tau+\sigma\delta$, and $(2\sigma-v)\tau+\sigma\delta$ (the latter two can be ordered according to sign). If $|v|\le c_1r$ and $v\ne\sigma,2\sigma$, all three integer coefficients are nonzero. The bounded-type estimate, with small enough $c_1$, gives $\gamma_n\ge c/(1+|v|)$. In a dyadic shell $|v|\asymp B$, separation is at least $c/B$ and the $m$th ordered distance to the three target points is at least $cm/B$. Thus the sum of inverse cubes is $O(B^3)$ and dividing by the squared denominators costs $O(B)$. Summing to $c_1r$ costs $O(r)$. For $|v|\ge c_1r$, all $|n|\le2r$ have separation $c/r$ and nonzero distance at least $c/(1+|n|)$, so the inverse cubes cost $O(r^3)$ and the denominator pays $r^2$. A positive-return denominator $n\asymp r$ with $0<n\le r/4$ gives the lower bound since $\gamma_n\asymp r^{-1}$ and $|s-n|\le5r/4$. Each excluded exception would instead cost order $r^3$. The scale sums used below follow from~\eqref{eq:bt-return} and geometric summation on either side of $Q^{-1/2}$:
\begin{equation}\label{eq:bt-scales}
 \sum_h r\le CQ,\quad \sum_h r^{3/2}\le CQ^{3/2},\quad
 \sum_h r^{5/2}h\le CQ^{3/2},\quad
 \sum_h h^{-3/2}\le CQ^{3/2}.
\end{equation}

\subsection{Full recovery and a joint Schur estimate}\label{app:bt:recovery}
Let $b(t,v)$ be a nonnegative smooth two-time kernel, whose Fourier coefficients in $t$ are $h_j(v)=\int_\T b(t,v)e(-jt)\,dt$. Symmetry under exchange of the times gives $h_j(-v)=e(-jv)h_j(v)$ and
$F_j(n)=\int_\T h_j(v)e(-nv)\,dv=F_j(j-n)$. These Fourier data are the entries of the observation matrix. We use only $j\in\mathcal{Z}\cup\{0\}$ below, so no nonzero good evaluation node coincides with the separate root $j$. Assume the Fourier data have finite band. Put
\begin{align*}
 \mathcal R_j(x)&=\int_J h_j(v)e(-xv)\,dv,\qquad
 G_j(z)=\int_I h_j(v)e(-zv)\,dv,\\
 a_j&=G_j(0),\quad b_j=G_j'(0),\quad c_j=d_j(a_j+\mathcal R_j(0)),\\
 U_j(x)&=\sum_{\substack{n\in\mathcal{Z}\\n\ne j}}\frac{d_nF_j(n)}{x-n},
 \quad U_j=\sum_{\substack{n\in\mathcal{Z}\\n\ne j}}d_nF_j(n),\\
 T_j(x)&=\sum_{n\in\mathcal{Z}}\frac{d_n\mathcal R_j(n)}{x-n}.
\end{align*}
The last series includes all roots, since $\mathcal R_j(n)=O_j(1/|n|)$.
By integrating $G_j(z)/[\mathscr S(z)(z-x)]$ on the half-integer contours, the remainder tends to zero ($O_j(\log H/H)$ by the product bounds). The double pole at zero contributes both $a_j/x^2$ and $b_j/x$. The root $j$ contributes the separately retained residue, since $F_j(j)=F_j(0)$. For $x\in\mathcal{K}$ this gives
\begin{equation}\label{eq:bt-recov0}
 F_j(x)/\mathscr S(x)=a_j/x^2+b_j/x+c_j/(x-j)+U_j(x)-T_j(x)+\mathcal R_j(x)/\mathscr S(x).
\end{equation}
For $j=0$, $b_0=c_0=0$ and $a_0=m-w$, where
$m=\int_{\T^2}b$, $w=\int_J\int_\T b(t,v)\,dt\,dv$.
Let $O_{\rm raw}$ be the mean-zero periodic primitive of $F_{\rm raw}-1/A_*$. On $I$ it equals $-v/A_*$ by oddness. Applying~\eqref{eq:bt-d} to the entire smooth test yields
\begin{equation}\label{eq:bt-w}
 b_j+c_j=-U_j+W_j,\qquad
 W_j=\frac{A_*}{2\pi\ii}\langle F_{\rm raw}',h_j\rangle
          -2\pi\ii A_*\int_J O_{\rm raw}(v)h_j(v)\,dv .
\end{equation}
Indeed the sum over all $d_nF_j(n)$ is the first distributional term minus $2\pi\ii A_*\int_\T O_{\rm raw}h_j$; its $I$ part is exactly $-b_j$. The distributional term is paired on the full circle with the smooth function $h_j$; the restricted integral uses the ordinary primitive.

For a difference $j=q-p\ne0$ in a layer use its moving node $s$. Set
\[
 C_{j,s}=1+\frac{sjd_j}{s-j},\quad
 H_{pq}=\frac{\mathscr S(q)}{q^2}+\frac{\mathscr S(q)jd_j}{qp},\quad
 M^s=H_{pq}/C_{j,s},\quad L^s=\mathscr S(q)/q-sM^s .
\]
Since $\min(|s|,|j|)\ge j_{\rm nar}$, $|sjd_j/(s-j)|\ge4$, and
$|1/C_{j,s}|\le C(1/r+1/|j|)$.
Multiplying~\eqref{eq:bt-recov0} at $s$ by $s^2$, eliminating $a_j$ and substituting~\eqref{eq:bt-w}, gives exactly
\begin{align}
 F_j(q)={}& M^ss^2[F_j(s)/\mathscr S(s)-U_j(s)+T_j(s)-\mathcal R_j(s)/\mathscr S(s)]\notag\\
 &-L^s U_j+\mathscr S(q)U_j(q)+L^s W_j\notag\\
 &+(M^s-P(q))\mathcal R_j(0)-\mathscr S(q)T_j(q)+\mathcal R_j(q).\label{eq:bt-recov}
\end{align}
In the coefficient of $\mathcal R_j(0)$ one uses
$M^s(1-C_{j,s})+\mathscr S(q)jd_j/(qp)=M^s-P(q)$.
The diagonal is $(m-w)P(q)+\mathscr S(q)U_0(q)-\mathscr S(q)T_0(q)+\mathcal R_0(q)$.
An identity useful for summing the layers is
\begin{equation}\label{eq:bt-sm}
 sM^s=\frac{\mathscr S(q)}{qp}\left[s-j+\frac{j(1-s/q)}{C_{j,s}}\right].
\end{equation}

For a finite difference sequence $z_j$ the Toeplitz matrix on $E_Q$ has trace norm at most $|E_Q|\norm{z}_{\ell^2}$, and its Schur multiplier on trace class has norm at most $\norm{z}_{\ell^2}$. This follows by inverse Fourier integration of rank-one matrices and unitary diagonal conjugations followed by Parseval. Sampled smooth layer cutoffs have uniformly bounded multiplier norm. On each layer, $a_h(j)=\chi_h^\sigma(\theta_j)/C_{j,s}$ on the actual difference set (zero elsewhere) has
$\norm{a_h}_{\ell^2}\le C(\sqrt{Qh}/r+h)\le C(\sqrt h+h)$, and the sum over layers is bounded. In~\eqref{eq:bt-sm} the first term costs $C\sum r/Q^2\le C/Q$. Combine the $-j$ term across layers before estimating it, using $\sum\chi=1$ and $j=q-p$ to separate rows and columns; its cost is $C/Q$. The remaining term costs at most $C(1+r/Q)\norm{a_h}_{\ell^2}/Q$ per layer. Thus with $\overline L=\sum\chi L^s$ and $\norm{\cdot}_{\mathrm{Schur}}$ the trace-class multiplier norm,
\begin{equation}\label{eq:bt-schur}
 \begin{split}
 \norm{\sum\chi sM^s}_{\mathrm{Schur}}+\norm{\overline L}_{\mathrm{Schur}}&\le C/Q,\\
 \norm{\chi M^ss^2}_{\mathrm{Schur}}&\le Cr/Q,\qquad
 \norm{\chi M^s}_{\mathrm{Schur}}\le C/(Qr).
 \end{split}
\end{equation}
Removing the diagonal costs at most a factor two. The common terms are paid after combining their layer multipliers; this uses the smooth multiplier bound for the chosen layers.

\subsection{The physical-band trace estimate}\label{app:bt:trace}
Let $T=AQ$, $A\ge1$, and fix $M/T$. Expectations are over the anchors of one actual finite head. For the nonnegative symmetric kernel of the preceding subsection suppose its band is at most $C_sT$, its physical vectors are $w_n=(V_n,P_n^{\rm obs})$, with $\sum_n\|w_n\|^2\le C$, and
\[
 F_j(n)=-\tfrac12(V_{j-n}\cdot P_n^{\rm obs}+V_n\cdot P_{j-n}^{\rm obs})
 \quad(n,j-n\ne0).
\]
The vector factorization is used only if $n$ and $j-n$ are both nonzero. The double pole at zero and, for $j\ne0$, the separate residue at $n=j$ remain in the recovery identity. Let $\varepsilon\le Q^{-5}$. Suppose
\begin{align}
 \mathbb E\sum_{n\in\mathcal{Z}}\gamma_n^3\|w_n\|^2&\le C\varepsilon,\label{eq:bt-ass1}\\
 \mathbb E\|w_n\|^2&\le C[R^{-2}+\varepsilon^{2/5}
 +\varepsilon R^3(1+h_n\log(\ee +Rh_n))],\label{eq:bt-ass2}\\
 \mathbb E\sum_{|n|>Q/8}\|w_n\|^2&\le C_A/Q,\label{eq:bt-ass3}
\end{align}
where the second estimate is for internal good labels $R\le|n|<2R$,
$h_n=\dist(u_n,\partial J)$, and the first uses
$\gamma_n=\dist(u_n,\{0\}\cup J)$ for nonzero bad labels. Suppose also
\begin{align}
 \Gamma&=T^{-2}+\varepsilon^{2/5}+\varepsilon T^3+\varepsilon^{2/3}T,\notag\\
 \mathbb Ew&\le C\Gamma,\qquad |\partial_v b|\le CTb,\label{eq:bt-ass4}\\
 \mathbb Eh_0(v)&=\sum_{n\in\Z}a^{\rm cal}_n\nu_T(v-u_n),\quad a^{\rm cal}_n\ge0,\notag\\
 0\le\nu_T(v)&\le CT(1+T\|v\|_\T)^{-p_0},\quad p_0\ge6,\notag\\
 \sum_{n\in\mathcal{K}}a^{\rm cal}_n&\le C\varepsilon M^3,\notag\\
 \sum_{n\in\mathcal{Z}\cup\{0\}}a^{\rm cal}_n(1+T\dist(u_n,J))^{-3}
 &\le C\Gamma.\label{eq:bt-ass5}
\end{align}
Constants without subscript $A$ are independent of $A$ at the fixed ratio $M/T$. The two bad-label distances in these assumptions are intentionally different.
\begin{lemma}[Joint physical-band estimate]\label{lem:bt-trace}
For the narrow output set $E_Q$,
\begin{equation}\label{eq:bt-trace}
\begin{split}
 \mathbb E\|[F_{q-p}(q)]_{p,q\in E_Q}
       -\operatorname{diag}_{q\in E_Q}((m-w)P(q))\|_*
 &\le C_A(\sqrt\varepsilon Q^{3/2}+\varepsilon Q^4)\\
 &\quad+CT(\Gamma+\varepsilon M^3).
\end{split}
\end{equation}
Here $\|\cdot\|_*$ is trace norm.
\end{lemma}
\begin{proof}
Write $X_R^2=\sum_{n\in\mathcal{Z},\,|n|\le R}\|w_n\|^2$, with $X$ the value over the full band. Separation and~\eqref{eq:bt-ass1} give $\mathbb EX_R^2\le C\varepsilon(1+R)^3$. For the internal good edge strip $h_n\le2h$ write $Y_h^2$ for its squared vector mass. A shell of size $R$ contains at most $CRh$ such labels and requires $R\ge c/h$. Its cost is at most
\[
 C[h/R+\varepsilon^{2/5}Rh+\varepsilon R^4h+
       \varepsilon R^4h^2\log(\ee +2Rh)].
\]
Summing to $C_sT$ gives $\mathbb EY_h^2\le C_Ah^2$ using $h\ge c/Q$ and $\varepsilon\le Q^{-5}$. The moving node $s$ with edge distance $\delta\asymp r^{-1}$ satisfies $\mathbb E\|w_s\|^2\le C/r^2$, or is zero outside the band.

Every matrix is estimated before anchor averaging. A difference Toeplitz matrix costs at most $CQ$ times the $\ell^2$ norm of its sequence. For a genuine rectangular convolution of the two physical vector sequences on fixed index sets, the cost with coefficient $a_n$ is at most $CQ\sup|a_n|$ times the two vector $\ell^2$ norms. Indeed the Fourier transform of the convolution is the inner product of their Fourier sums, whose $L^1$ norm is bounded by their $L^2$ norms; the Toeplitz matrix is its integral against rank-one phase matrices. This argument applies to both terms of $F_j(n)$ only at nonzero indices.

For the moving value in~\eqref{eq:bt-recov}, the partners $j-s$ are bad, injective and satisfy $\gamma_{j-s}\ge ch$. Its sequence norm is bounded by $C\|w_s\|(\sum_j\|w_{j-s}\|^2)^{1/2}$. The layer multiplier and Cauchy--Schwarz give cost $C\sqrt\varepsilon h^{-3/2}$.
For near roots $|n|\le2r$ other than $n_0,n_1$, the fixed-$n$ difference sequence has norm at most $C\|w_n\|$. The near-root sum and the weighted bank yield
\[
 \mathbb E\sum_{\substack{n\in\mathcal{Z},\,|n|\le2r\\ n\ne n_0,n_1}}
 \frac{\|w_n\|}{|s-n|}\le C\sqrt{\varepsilon r},
\]
so its layer cost is $C\sqrt\varepsilon r^{3/2}$. A far shell $R>2r$ costs $CrX_{2R}/R$ by the convolution bound; expectation and shell summation yield $C\sqrt\varepsilon r\sqrt T$. The exceptional $n_0$ has a bad partner, at cost $Cr\mathbb EX^2\le C\varepsilon rT^3$. The exceptional $n_1$ has an internal good edge-strip partner, at cost
$Cr(\varepsilon r^3)^{1/2}(C_Ah^2)^{1/2}$.
Summing these layer costs using~\eqref{eq:bt-scales} gives
$C_A(\sqrt\varepsilon Q^{3/2}+\varepsilon Q^4)$.

The common $U_j$ costs $CQX$ before multiplication and $CX$ after it. For $\mathscr S(q)U_j(q)$, split into $|n|\le Q/8$, then $|n|>Q/8, |j-n|\le Q/8$, and the double-high terms. Expand $(q-n)^{-1}$ in powers of $n/q$ in the first part and $(p+(j-n))^{-1}$ in powers of $-(j-n)/p$ in the second; each ratio is at most $1/4$. Separation of row or column factors and the convolution bound give $CX$ for each. For the double-high term let $Y_{\rm hi}^2=\sum_{|n|>Q/8}\|w_n\|^2$. The discrete Hilbert transform in $q$ for each $j$ and the injection $(p,q)\mapsto(j,q)$ bound the squared Frobenius norm by $CX^2Y_{\rm hi}^2$. Trace norm costs at most $\sqrt{|E_Q|}$ times Frobenius norm. Hence all common finite terms have expectation at most $C_A\sqrt\varepsilon Q^{3/2}$. The diagonal is included; the separated root $n=j$ never uses a zero-index factorization.

For complete window tails, $T_j(s)=\int_Jh_j(v)\mathcal K_s(v)\,dv$ by the $L^2$ identity. The matrix of $h_j(v)$ is positive semidefinite with trace $|E_Q|h_0(v)$, since $b\ge0$. The moving kernel bound gives cost $CQw$ before the layer multiplier. Multiplication by $Cr/Q$ and summation over layers, with $\sum r\le CQ$, give $CQw$. The $\mathcal R_j(s)/\mathscr S(s)$ terms obey the same bound. For $\mathcal R_j(0)$ the total multiplier cost is $C/Q$, and $\mathcal R_j(q)$ costs $CQw$ by a rank-one integral. Direct $\mathscr S(q)T_j(q)$ uses the row phase vector of norm $\sqrt{|E_Q|}$ and the column kernel vector of norm at most $C\sqrt Q$ by the full vector kernel bound; it costs $CQw$. 

For the derivative of the high jump tail $L_Q$, partition $J$ into $O(Q)$ comparable intervals of length at most $1/Q$. Subtract the left trace in each interval and use the oscillation bound $C/Q$. Integration by parts against the positive phase matrices gives cost bounded by
\[
 C\left[\sum_i h_0(v_i)+\int_J\int_\T|\partial_v b(t,v)|\,dt\,dv\right].
\]
Use endpoints away from jumps except the arc endpoints, at which the full endpoint jumps have already been removed. The derivative estimate implies each endpoint value is at most $C(T+Q)$ times its inward integral of length $c/(T+Q)$; these intervals have bounded overlap. After the common multiplier, the high-jump cost is at most $C(1+T/Q)w$. The primitive term costs $Cw$.

The paired low jumps, by the exact jump distribution and reflection, have the form of a constant times
\[
 \sum_{\substack{l\in\mathcal{K}\\1\le l\le Q}}
 lP(l)(1-e(-l\theta_j))h_j(u_l).
\]
This retains the full endpoint jump. The phase difference is a difference of unitary diagonal conjugations. After the common multiplier the cost is at most $C\sum_l lP(l)h_0(u_l)$. Separation and $T\ge Q$ imply $\sum_l\nu_T(u_l-u_n)\le CT$, and for bad or zero labels this is at most
$CT(1+T\dist(u_n,J))^{-(p_0-1)}$ since all $u_l$ are in $J$.
The weights $lP(l)$ are bounded. Tonelli and~\eqref{eq:bt-ass5} therefore bound the expected low-jump cost by $CT(\Gamma+\varepsilon M^3)$. The other window terms are bounded by $CT\mathbb Ew$. Adding the estimates proves the assertion.
\end{proof}

\section{Physical realization and dimension estimates throughout the family}\label{app:cantorphysical}
Fix $\tau$ in the cylinder constructed in Section~\ref{sec:cantor}. All estimates below concern the actual heavy-ball recursion at its own exact physical triple. Constants may depend on this member, but not on dimension or horizon.

\subsection{Uniform peak for arbitrary complete initial states}\label{app:peak-family}
Write $\Delta=L-\mu$. Translate the minimizer to zero and subtract the objective constant there. For the centered static potential $h=f-\mu\|\cdot\|^2/2$ let
\[
 p_i=\nabla h(x_i),\quad v_i=x_i-p_i/\Delta,\quad
 \psi_i=(h^*-\|\cdot\|^2/(2\Delta))(p_i).
\]
Convexity of the shifted conjugate gives every directed inequality, including the minimizer $\star$,
\begin{equation}\label{eq:ct-slack}
 b_{ij}=\psi_j-\psi_i+v_i\cdot(p_i-p_j)\ge0,\qquad
 0\le\psi_i\le v_i\cdot p_i .
\end{equation}
For the ladder moment estimate in Appendix~\ref{app:radial} and the orientation argument in Section~\ref{sec:fixed}, we use a lag law with finite second moment and strictly negative signed drift. Indeed, by~\eqref{eq:ct-lag},
\[
 \sum_n n^2\lambda_n=\sum_k(1+2k)^2l_k
 \le C\sum_{k\in\Z}(1+|k|)^{-2}<\infty .
\]
This gives finite first moments for the two ladder factors. The signed drift $\sum_n n\lambda_n$ remains strictly negative by weighted $\ell^1$ continuity at the golden member, as shown after~\eqref{eq:ct-lag}. Thus
\[
 K(z)=1-\Phi(z)=c_0(1-A_{\rm lad}(z))(1-B_{\rm lad}(z^{-1})),
 \quad g=1-A_{\rm lad}(1)>0,\quad B_{\rm lad}(1)=1.
\]
Both factors have nonnegative positive-index coefficients with mass at most one. The proof of Lemma~\ref{lem:hard} applies without a numerical lower bound on $g$: for the lower shift $\mathsf S$ let $L_A=I-A_{\rm lad}(\mathsf S)$ and $L_B=I-B_{\rm lad}(\mathsf S)$. The off-diagonal entries of $L_B^\top L_A$ are the negative lag weights divided by $c_0$, minus nonnegative truncation tails, and row and column sums are nonnegative. Adjoining $\star$ balances every vertex of the directed graph. Weighting~\eqref{eq:ct-slack} by these edges cancels the potential differences and gives $\sum_{i=0}^t(L_Bv)_i\cdot(L_Ap)_i\ge0$ for every actual prefix.

Strict Schur stability at $\mu$ makes the free complete-state response $y^0$ absolutely summable. With $F_{\rm tr}=D_L/D_\mu$, $w=L_Ap$, $e^0=L_By^0$, the forced causal identity is $L_Bv=e^0-W_{\rm ca}w/\Delta$, where
\[
 W_{\rm ca}(z)=F_{\rm tr}(z)\frac{1-B_{\rm lad}(z^{-1})}{1-A_{\rm lad}(z^{-1})},\qquad
 q(z)=\real W_{\rm ca}(z)=\frac{\real(F_{\rm tr}K)}{c_0|1-A_{\rm lad}(z^{-1})|^2}\ge0.
\]
The sign follows from~\eqref{eq:ct-defect} and the same symbol relation as in~\eqref{eq:q}. The inverse has absolutely summable coefficients of total absolute mass $1/g$; $W_{\rm ca}$ is causal and absolutely summable with constant coefficient one, so $\int_\T q=1$. For $P_t(z)=\sum_{k=0}^tw_kz^{-k}$ let $E_t=\int q\|P_t\|^2$ and $E_{-1}=0$. Truncating the input through $t$ and using the directed prefix inequality in Parseval gives
\[
 E_t\le\Delta\|e^0\|_{\ell^1}X_T,\quad
 X_T=\max_{0\le k\le T}\|w_k\|,\qquad 0\le t\le T .
\]
The difference of two adjacent prefixes is a monomial of weighted norm $\|w_t\|$. Thus $X_T\le2\sqrt{\Delta\|e^0\|_{\ell^1}X_T}$, or $X_T\le4\Delta\|e^0\|_{\ell^1}$. Recover $p$ by the causal inverse and apply variation of constants to the original stable state matrix as in Proposition~\ref{prop:peak}. This proves
\begin{equation}\label{eq:ct-peak}
 M_{N,d}\le K_\tau<\infty \qquad(N\ge0,\ d\ge1).
\end{equation}
The cap in~\eqref{eq:ct-peak} depends on the fixed tuning; Proposition~\ref{prop:peak} gives the numerical cap at the seed.

\subsection{Finite heads and actual positive kernels}\label{app:kernel-family}
For $N\ge2$, suppose an actual prefix has $\|s_0\|=1$, $\|s_N\|\ge1/3$, and set $\varepsilon=N^{-1}$. By~\eqref{eq:ct-peak}, applied also to each tail of this trajectory, $1/(3K_\tau)\le\|s_i\|\le K_\tau$ for all $0\le i\le N$. All observations and sampled potentials are bounded. Apply the real circular DFT and lag-budget proof of Appendix~\ref{app:bank:head}, with the continued symbol and probability. It uses the actual positions and only the two bounded endpoint errors; the circular indexing reuses actual dates. In particular the common spectral budget and all directed lag slacks are paid once. The exact Green identity of Section~\ref{sec:cantor} and Appendix~\ref{app:bt} supply its folded-measure argument. The two opposite-sign convergent returns at scale $\varepsilon^{-1/5}$ replace the two golden returns. Their centered phases at opposite exterior edges have opposite signs and the bounded-type product estimate controls their derivatives. Therefore the constant-mode bound, the bad-lag envelope and both tests of Appendix~\ref{app:bank:tests} apply.

For clarity, fix the nonnegative sinc weights $\omega_l$ and the positive averaged Fej\'er-power polynomial $K_T$ of Appendix~\ref{app:bank:calendar}; choose $M/T$ sufficiently large depending on this $\tau$ before fixing $A=T/Q$. At each integer anchor $k\in\{0,\ldots,N-1\}$, with brackets denoting reduction modulo $N$, define
\[
\begin{split}
 \mathcal{B}_0(t,u)=\sum_{l,l'\in\Z}\omega_l\omega_{l'}
     K_T(t-l\tau)K_T(u-l'\tau)
     b_{[k+2l+1],[k+2l']},\\
 \mathcal{B}=(\mathcal{B}_0+\mathcal{B}_0^{\mathsf T})/2,\qquad
 b(t,v)=\mathcal{B}(t,t+v).
\end{split}
\]
Here brackets denote indices modulo the $N$ actual dates. All terms in the original calendar are nonnegative. The identity $\sum_l\omega_l K_T(t-l\tau)=1$ is exact by disjoint response bands and the compact support of $F_M$; bounded-type separation is sufficient. In particular the unsymmetrized kernel is
$a_V(t)+\Psi(u)-V(t)\cdot P^{\rm obs}(u)$, where the two vectors average respectively the actual odd-date $v$ and even-date $p$ observations, and the scalar terms average their potentials and diagonal pairings. Set
\[
 h_j(v)=\int_\T b(t,v)e(-jt)\,dt,\quad
 F_j(n)=\int_\T h_j(v)e(-nv)\,dv,\quad
 m=\int_\T h_0,\quad w=\int_Jh_0 .
\]
For $n,j-n\ne0$ the Fourier coefficient is exactly the two-vector factorization in Lemma~\ref{lem:bt-trace}. This follows by changing variables from $(t,v)$ to $(t,u)$ in the two Fourier integrals. The rank of $[F_{q-p}(q)]$ is at most $2d$ at each anchor, where the rank comparison is applied.

The two Green tests and the actual Bessel argument of Appendix~\ref{app:bank:calendar} establish~\eqref{eq:bt-ass1}--\eqref{eq:bt-ass3}. Here the complete reciprocal identity~\eqref{eq:bt-d}, actual-point factor~\eqref{eq:bt-mid}, local tail estimate~\eqref{eq:bt-osc} and local kernel bound~\eqref{eq:bt-klocal} give respectively the odd cancellation, centered staircase test and single-interior-pair commutator estimate. The batch test controls the whole high-frequency band with one estimate. Every response band lies away from its bad-label boundary by a fixed fraction of the actual distance; all endpoint errors are paid by one Bessel estimate. The complete signed alias sum of Appendix~\ref{app:bank:mass} supplies~\eqref{eq:bt-ass4}--\eqref{eq:bt-ass5}, with its nonnegative coefficients and the separate zero alias. Its counting uses distance to $J$, whereas the physical bank uses distance to $\{0\}\cup J$. That same appendix gives $\mathbb E m\ge m_{\rm bank}-CM^2\varepsilon$ with $m_{\rm bank}>0$. All constants in these window and mass estimates are independent of $A$. This establishes every physical hypothesis of Lemma~\ref{lem:bt-trace} using the one actual static source.

\subsection{The finite-dimensional obstruction}\label{app:rank-family}
Take the narrow set $E_Q$ of Appendix~\ref{app:bt:returns} and choose $Q$ a sufficiently large fixed multiple of $d+3$ so that $|E_Q|\ge4d$. Write $\mathcal A_{\rm obs}=[F_{q-p}(q)]$ and $\mathcal D_{\rm ref}=\operatorname{diag}((m-w)P(q))$ on that set. Since $m-w\ge0$, the trace distance to a rank-at-most-$2d$ matrix is at least the sum of the smallest $|E_Q|-2d$ singular values of $\mathcal D_{\rm ref}$ (the standard singular-value rank approximation inequality). By~\eqref{eq:bt-samples}, each is at least $c(m-w)/Q^2$. Hence
\[
 \mathbb E\|\mathcal A_{\rm obs}-\mathcal D_{\rm ref}\|_*\ge c'/Q
\]
for large scales using the positive mass bound and $\mathbb Ew\le C\Gamma$. On the other hand, multiply~\eqref{eq:bt-trace} by $Q$ and suppose $\varepsilon\le\eta Q^{-5}$:
\[
 Q\mathbb E\|\mathcal A_{\rm obs}-\mathcal D_{\rm ref}\|_*
 \le C_A(\sqrt\eta+\eta)
 +C[A^{-1}+A\eta^{2/5}+A^4\eta+A^2\eta^{2/3}Q^{-1/3}].
\]
Take $A$ large first, $\eta>0$ small next, and the minimum $Q$ large last. The right side is less than $c'$, a contradiction. Thus there is no true head with terminal norm at least $1/3$ at length $N=\lceil\eta^{-1}Q^5\rceil$. The supremum defining $M_{N,d}$ is at most $1/3$, so $Q_d\le C_\tau(d+3)^5$. Submultiplicativity, using true tails of the same objective, gives $R_d\le3^{-1/N}$ and $1-R_d\ge c_\tau(d+3)^{-5}$.

\subsection{Permanent lower bound and conclusion}
Appendix~\ref{app:qlower} proves the rational-window, grid cusp, all-signed leakage, radius payment and static interpolation steps for any fixed member of this family. In detail the upper rational convergents $\rho=p/q>\tau$ satisfy $\rho-\tau\asymp q^{-2}$ and $J_\rho\subset J_\tau$. Bounded type gives bounded ratios of their denominators. The exact finite positive window gives $B_q\le C\dist(\cdot,J_\rho)$ and the continued cusp estimate gives the strict even-row gap on the full grid. The actual signed law~\eqref{eq:ct-lag} pays all odd leakage with total $O(q^{-5})$. The original rational physical box makes $g_r>1/2$ and $g_r-c_rg_1\ge(1-r)/2$ throughout the physical arc. The all-signed hyperbolic identity therefore pays the remaining odd error with $r=1-A_0q^{-5}$, for a fixed sufficiently large $A_0$. The dual supremum of affine functions in Appendix~\ref{app:qlower:static} realizes the entire prescribed trajectory on one globally $\mu$-strongly convex, $L$-smooth static function in dimension at most $2(q-1)$, with complete-state norms exactly $r^i\|s_0\|$ for every $i\ge0$.

Choose the largest allowed upper denominator with $2(q-1)\le d$, so $q\ge c_\tau d$ for all sufficiently large $d$. Extend by zero coordinates with the lower quadratic if needed. For this one permanent orbit $M_{N,d}\ge r^N$ for every $N$, giving $R_d\ge r$ and $Q_d\ge\lfloor\log(1/2)/\log r\rfloor+1$. Combining with the upper estimate proves both matching orders. The finitely many smaller dimensions are absorbed by changing the positive constants, since $R_d<1$ and $Q_d\ge1$. Monotonicity under zero-coordinate extension gives the dimension-price inversion $D(\epsilon)\asymp_\tau\epsilon^{-1/5}$. For each $N$ and $d$, $M_N\ge M_{N,d}$, so the root limits give $R\ge R_d$. The permanent lower bounds give $\sup_d R_d=1$, while the uniform peak bound gives $R\le1$. Consequently $R=\sup_d R_d=1$, without interchanging the supremum and the root limit. Together with Section~\ref{sec:cantor}, this completes Theorem~\ref{th:cantor}.

\section{Nearby parameters and initialization}\label{app:nearby}
Throughout this appendix $P$ is the fixed member of Section~\ref{sec:radius}. Two estimates remain useful under perturbations. A prefix of length $N$ tolerates a bounded sum of forcing errors. A rational spectrum of denominator $q$ has a possible deficit of order $q^{-5}$ in its odd lag inequalities. We first use the prefix estimate to exclude low-dimensional obstructions, then use the spectra to construct trajectories.

\subsection{A contraction block for the whole parameter box}\label{app:forced}
Write $\epsilon=\|P'-P\|_\infty$, $\Delta'=L'-\mu'$ and $\Delta=L-\mu$. Normalize a member of the new objective class as
\[
 f'(x)=\tfrac12\mu'\|x\|^2+\Delta'G(x),\qquad G(0)=0,\qquad \nabla G(0)=0.
\]
Subtracting the lower quadratic and rescaling gives a convex $G$ with $1$-Lipschitz gradient. Evaluate the base potential $h=\Delta G$ at the actual positions of the new trajectory, and use $p_i=\Delta\nabla G(x_i)$, $v_i=x_i-p_i/\Delta$ and $\psi_i$ from Appendix~\ref{app:peak-family}. In particular~\eqref{eq:ct-slack} holds for all these observations. The change in the dynamics is exactly
\begin{equation}\label{eq:force}
 \begin{aligned}
 x_{i+1}&=(1+\beta-\mu)x_i-\beta x_{i-1}-p_i+e_i,\\
 e_i&=(\beta'-\beta)(x_i-x_{i-1})-(\mu'-\mu)x_i
                  -(\Delta'-\Delta)\nabla G(x_i),\\
 \|e_i\|&\le5\epsilon\|s_i\|.
 \end{aligned}
\end{equation}
The last bound uses $\|\nabla G(x_i)\|\le\|x_i\|$.

\paragraph{A bound on every segment.}
For any given forcing in the first line of~\eqref{eq:force}, we claim that
\begin{equation}\label{eq:forced-peak}
 \max_{0\le i\le N}\|s_i\|
 \le K\Big(\|s_0\|+\sum_{i=0}^{N-1}\|e_i\|\Big)
\end{equation}
with $K\ge1$ depending only on $P$. Extend the forcing by zero. The transfer function $Z(z)=z/D_\mu(z)$ has a strictly causal, absolutely summable impulse response by Schur stability. In Appendix~\ref{app:peak-family} the free position response becomes $y^0+Ze$. With $w=L_Ap$ the identity is now
\[
 L_Bv=L_B(y^0+Ze)-W_{\rm ca}w/\Delta.
\]
The directed prefix inequality $\sum_{i=0}^t(L_Bv)_i\cdot w_i\ge0$ uses only~\eqref{eq:ct-slack}, so it still holds for every $t<N$. The same adjacent-prefix subtraction gives
\[
 \max_{i<N}\|w_i\|\le 4\Delta\|L_B(y^0+Ze)\|_{\ell^1}
       \le C(\|s_0\|+\|e\|_{\ell^1}).
\]
Recovering $p$ with the summable causal inverse of $L_A$ and applying variation of constants to~\eqref{eq:force} proves~\eqref{eq:forced-peak}. The estimate holds from any starting date.

Suppose $10KN\epsilon\le1$. On each segment of length at most $N$, the forcing term on the right of~\eqref{eq:forced-peak} is at most half the peak on the left. Thus the peak on that segment is at most $2K$ times its initial norm. Normalize $\|s_0\|=1$ by rescaling the objective together with the positions. If $\|s_N\|\ge1/3$, restarting at each $i$ gives
\begin{equation}\label{eq:forced-two-sided}
 (6K)^{-1}\le\|s_i\|\le2K\quad(0\le i\le N),\qquad
 \sum_{i<N}\|e_i\|\le10KN\epsilon\le1 .
\end{equation}

\paragraph{Circular reconstruction.}
Let $N\ge2$. Use the $N$ positions with indices $0,\ldots,N-1$, and denote reduction modulo $N$ by brackets. In the notation of Appendix~\ref{app:bank:head}, reconstruct $\widetilde p,\widetilde v$ with the base symbols. For $0\le i<N$ the errors are
\[
 \begin{aligned}
 E_i^p=\widetilde p_i-p_i
  &=-e_i+\beta(x_{-1}-x_{N-1})\mathbf1_{\{i=0\}}
                +(x_N-x_0)\mathbf1_{\{i=N-1\}},\\
 E_i^v=\widetilde v_i-v_i&=-E_i^p/\Delta .
 \end{aligned}
\]
Indeed, circular reconstruction substitutes $x_{[i-1]},x_{[i+1]}$ for the neighbors in the first line of~\eqref{eq:force} and drops the forcing. All observations, reconstructions and potentials are bounded by~\eqref{eq:ct-slack} and~\eqref{eq:forced-two-sided}. The position power is bounded above and has the lower bound
\[
 \frac1N\sum_{i=0}^{N-1}\|x_i\|^2
 \ge\frac1{2N}\sum_{i=1}^{N-1}\|s_i\|^2
 \ge\frac{N-1}{72K^2N}.
\] With $\varepsilon=1/N$ and $\mathbb E$ denoting the uniform average over the $N$ dates,
\begin{equation}\label{eq:recon-errors}
 \mathbb E\big(\|E_i^p\|+\|E_i^v\|+\|E_i^p\|^2+\|E_i^v\|^2\big)
 \le C\varepsilon .
\end{equation}
The first and second powers are needed at different steps. We check the inputs of Lemma~\ref{lem:bt-trace} in turn.

\paragraph{Lag inequalities.}
For every signed lag $l$, the potential difference in $\mathbb E b_{[i],[i-l]}$ sums to zero. Replacing the bounded vectors in the remaining products costs at most $C\mathbb E(\|E_i^p\|+\|E_i^v\|)$, uniformly in $l$, by invariance of circular averaging. Thus for the circular power measure $\sigma$ of Appendix~\ref{app:bank:head},
\[
 \mathbb E b_{[i],[i-l]}=\Delta^{-1} F_l^{\rm row}(\sigma)+O(\varepsilon),
 \qquad \int\real H\dd\sigma\ge-C\varepsilon.
\]
The second comparison follows in the same way from $v_i\cdot p_i\ge0$. Every row is bounded below by $-C\varepsilon$ and the $\lambda$-average of the rows is nonpositive. Since $\lambda$ is a probability, the absolute weighted sum, the integrated dual defect and the weighted sum of actual slacks are each $O(\varepsilon)$. From this point the folding, constant-mode estimate and the two tests of Appendices~\ref{app:bank:head} and~\ref{app:bank:tests} use only these bounds, the power bounds and the base rotation and symbols. In particular the return labels do not change with $P'$.

\paragraph{All response bands.}
Form the positive kernel of Appendix~\ref{app:kernel-family} from the actual observations. Let $\widetilde w_n$ denote the two Fourier vectors together, computed instead with the reconstructions. For $y_i=(E^v_{[i+1]},E_i^p)$, the operators of Appendix~\ref{app:bank:calendar} give
\[
 \widetilde w_n-w_n=\widehat K_T(n)T_n y,\qquad
 \sum_{|n|\le H_b}\mathbb E\|\widetilde w_n-w_n\|^2
 \le\mathbb E\|y_i\|^2\le C\varepsilon .
\]
Indeed, $|\widehat K_T(n)|\le1$ and the response bands of $F_M$ are disjoint. This is one Bessel bound for all the errors. Applying $\|a+b\|^2\le2\|a\|^2+2\|b\|^2$ on the bad bands, on a single good band and on the union of the high bands gives~\eqref{eq:bt-ass1}--\eqref{eq:bt-ass3} from the same spectral tests as in Appendix~\ref{app:kernel-family}. At each anchor the energy bound $\sum_n\|w_n\|^2\le C$ follows from positivity, normalization of the averaging weights and Parseval.

\paragraph{The window and its mass.}
The alias identity in Appendix~\ref{app:bank:mass} averages actual comparisons. Its coefficients remain nonnegative and the preceding lag estimates give the same active and inactive bounds, including the separate term $n=0$. This count uses distance to $J$, while the bad response bands use distance to $\{0\}\cup J$. The derivative bound follows from the positive kernel as before. These are~\eqref{eq:bt-ass4}--\eqref{eq:bt-ass5}. For the mass formula only bounded cross terms are replaced. The first powers in~\eqref{eq:recon-errors} give $O(\varepsilon)$ after averaging against the normalized weights. Thus $\mathbb E m\ge m_{\rm bank}-CM^2\varepsilon$ with $m_{\rm bank}>0$ as in Appendix~\ref{app:bank:mass}.

\paragraph{Rank and choice of constants.}
At each anchor the actual two-vector factorization still has rank at most $2d$. Fix $M/T$ as in Appendix~\ref{app:bank:calendar}. Choose an integer $B_0$ large enough that $Q=B_0D_d$ gives $|E_Q|\ge4d$, and take $T=AQ$. For $\varepsilon\le\xi Q^{-5}$, $0<\xi\le1$, the rank comparison of Appendix~\ref{app:rank-family} gives
\[
 Q\mathbb E\|\mathcal A_{\rm obs}-\mathcal D_{\rm ref}\|_*\ge c'>0
\]
at large $Q$. Here the rank comparison precedes averaging, and $\mathbb E(m-w)$ is bounded below by a fixed positive constant once $Q$ is large for the chosen $A$. On the other hand, by~\eqref{eq:bt-trace} the same quantity is at most
\[
 C_A(\sqrt\xi+\xi)+C\big[A^{-1}+A\xi^{2/5}
      +A^4\xi+A^2\xi^{2/3}Q^{-1/3}\big].
\]
Choose $A$ large, then $\xi$ small and finally $d$ sufficiently large. This contradicts the lower bound. Taking $C_0=B_0^5/\xi$ and $0<\alpha\le[10K(C_0+1)]^{-1}$ ensures both $\varepsilon\le\xi Q^{-5}$ and $10KN_d\epsilon\le1$ at $N=N_d$ throughout $\mathcal B_d$. No normalized trajectory there ends with norm at least $1/3$. Taking the supremum gives~\eqref{eq:box-block} without any attainment assumption.

\subsection{A common rational spectrum for two parameter regimes}\label{app:common-wave}
Let $q$ run through the denominators of the upper convergents to the fixed $\tau$. Fold the probability of Appendix~\ref{app:qlower} onto $[0,\pi]$, combining conjugate masses, and call it $\nu_q$. Its support consists of at most $q-1$ angles $j\pi/q$ with $|\cos\theta|\le .4$. Write
\[
 a=1+\beta-(L+\mu)/2,\qquad b=(L-\mu)/2,\qquad
 z=r\ee^{\ii\theta},\qquad m_r=(z+\beta/z-a)/b,\qquad g_r=1-|m_r|^2 .
\]
Use primes for the same quantities at $P'$. For $e\in\{-1,1\}$ put
\[
 \mathcal L^e_{n,r}
 =g_r\big(\cosh(n\log r)-\cos(n\theta)\big)
       +2e\,\imag m_r\sin(n\theta).
\]
For every integer $n$ the estimates of Appendices~\ref{app:qlower:even}--\ref{app:qlower:radius} give, for large $q$,
\begin{equation}\label{eq:wave-base}
 \int\mathcal L^e_{n,1}\dd\nu_q\ge
 \begin{cases}0& n\ \text{even},\\ -Cq^{-5}&n\ \text{odd},\end{cases}
 \qquad
 \int(1-\cos(n\theta))\dd\nu_q\ge .3\quad(n\ \text{odd}).
\end{equation}
The key point is that $k=b(r-\beta'/r)/(b'(1-\beta))$ is independent of $\theta$. Since $\imag m'_r=k\imag m_1$,
\begin{equation}\label{eq:wave-both}
 \mathcal L^{\prime e}_{n,r}
 =k\mathcal L^e_{n,1}
   +(g'_r-kg_1)(1-\cos(n\theta))
   +g'_r\big(\cosh(n\log r)-1\big).
\end{equation}
Consequently it suffices to have, throughout the support,
\begin{equation}\label{eq:wave-margin}
 0<k\le2,\qquad g'_r>0,\qquad g'_r-kg_1\ge C_1q^{-5},
 \qquad .3C_1\ge2C .
\end{equation}
All signed lag integrals are then nonnegative and the comparisons with the minimizer hold. Only the coefficient $g'_r-kg_1$ needs a perturbation bound uniform in frequency. A bound on the variation of the entire row would have to deal with unbounded $\cosh(n\log r)$ when $r<1$.

\paragraph{Slow trajectories.}
For $.99\le r\le1$, Appendix~\ref{app:qlower:radius} gives $g_r>1/2$ and $g_r-c_rg_1\ge(1-r)/2$, where $c_r$ is $k$ at $P'=P$. On a fixed compact neighborhood, $b'$ stays away from zero. Smooth dependence, uniformly on the arc and this range of radii, gives
\[
 g'_r-kg_1\ge (1-r)/2-C_2\epsilon,\qquad
 \epsilon=\|P'-P\|_\infty.
\]
Choose $A_0$ so that $A_0/2\ge\max(C_1,C_2)$ and take
\begin{equation}\label{eq:wave-slow}
 r=1-A_0(\epsilon+q^{-5}).
\end{equation}
For small $\epsilon$ and large $q$ we have $r\ge .99$, $0<k\le2$ and~\eqref{eq:wave-margin}.

\paragraph{Cycles.}
Take $r=1$ and first set $P'=P_h$ with $h=h_*-\delta$ in~\eqref{eq:height-path}. The real part of $m_{1,h}$ is independent of $h$, and its imaginary part is $k\imag m_1$ with $k=h/h_*$. It follows that
\begin{equation}\label{eq:wave-height}
 g_{1,h}-kg_1=(1-k)g_1+(1-k^2)(\imag m_1)^2\ge\frac{\delta}{2h_*}.
\end{equation}
The comparison is with the old row multiplied by $k$. Individual rows need not increase. The function $P'\mapsto g'_1-kg_1$, with $k$ evaluated at $P'$, has bounded derivatives on the same compact neighborhood, uniformly in $\theta$. Fix $\eta>0$ sufficiently small. For all small $\delta>0$ and all $P'\in\mathcal W_\delta$, the left side with the new parameters is at least $\delta/(4h_*)$, and $0<k\le2$. Hence~\eqref{eq:wave-margin} holds whenever
\begin{equation}\label{eq:wave-size}
 q\ge A_1\delta^{-1/5},\qquad A_1^5\ge4h_*C_1.
\end{equation}
The same $\nu_q$ works throughout $\mathcal W_\delta$. The objective may depend on $P'$.

\paragraph{Realization.}
For a probability with $J$ angles, use $J$ real rotation planes and a unit vector $W$ whose squared amplitudes are the masses. In each plane write $W_j=z^j W$, so $\|W_j\|=r^j$. Appendix~\ref{app:qlower:static}, with the current parameters, now gives a single static objective generating these positions from the pair $(W_0,W_{-1})$. The construction applies at $r=1$ as well, since the data there repeat after $2q$ steps. The support excludes $0$ and $\pi$, so the resulting cycle is nonconstant. Its period divides $2q$ and its position dimension is at most $2(q-1)$.

\subsection{Deducing the two distance bounds and the cycle scales}\label{app:two-scales}
\begin{proof}[Proof of Theorem~\ref{th:radii}]
By~\eqref{eq:box-block}, $Q_d(P')\le N_d$ and $R_d(P')\le 3^{-1/N_d}$ throughout $\mathcal B_d$. In particular $a_d\ge\alpha D_d^{-5}$ and $1-R_d(P')\ge cD_d^{-5}$ there. Choose the largest upper denominator satisfying $2(q-1)+1\le d$, reserving one coordinate for later use. The bounded ratios of successive upper denominators give $q\asymp_P D_d$. For each $P'\in\mathcal B_d$,~\eqref{eq:wave-slow} gives $0<1-r\le C D_d^{-5}$. The complete state of the resulting trajectory scales exactly by $r^j$ in norm. Adding zero coordinates and the lower quadratic on their span if necessary, we obtain $R_d(P')\ge r$ and $Q_d(P')\ge \lfloor\log(1/2)/\log r\rfloor+1$.

With this same $q$ take $\delta=A_1^5q^{-5}$. By~\eqref{eq:wave-size} there is a cycle in dimension at most $d$ at $P_{h_*-\delta}$. The path is smooth, so
\[
 a_d\le b_d\le\|P_{h_*-\delta}-P\|_\infty\le C\delta\le C' D_d^{-5}.
\]
This proves both comparisons.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cycles}]
Given $\delta$, choose the first upper denominator with~\eqref{eq:wave-size}. Then $q\asymp_P\delta^{-1/5}$. The cycle just constructed supplies both upper bounds for every $P'\in\mathcal W_\delta$.

For the converse, $\|P'-P\|_\infty\le C\delta$ throughout this box. Choose $c_P$ sufficiently small that $C\delta\le\alpha(d+3)^{-5}$ whenever $d\le c_P\delta^{-1/5}$ and $\delta$ is small. Equation~\eqref{eq:box-block} excludes every failure of geometric convergence in this range for $d$ above its fixed dimensional cutoff. All smaller dimensions embed at that cutoff by adjoining zero coordinates and the lower quadratic. This proves the dimension lower bound. If a cycle has period $K$, restrict the objective to the linear span of its $K$ positions. The recurrence puts each queried gradient in this span, so the restriction preserves the cycle in dimension at most $K$. Hence $K\ge d_{\rm cyc}(P')$, proving the period lower bound.
\end{proof}

\subsection{One additional coordinate for a start from rest}\label{app:rest-lift}
We give the details of the initial comparison because a small change in the amplitude affects the half-contraction time. In this subsection omit primes on the current parameters. Set $B=\beta$, $\ell=B-a=(L+\mu)/2-1$ and use the normalization of~\cite[Lemmas~A.1 and A.3, Theorem~A.2 and Lemma~A.8]{pv2},
\[
 f(X)=\frac{L+\mu}{4}\|X\|^2-b\Psi(X),\qquad
 \sigma=\nabla\Psi,\qquad X_{j+1}=aX_j-BX_{j-1}+b\sigma_j .
\]
The bounds of Section~\ref{sec:cantor} leave room for all sufficiently small perturbations in
\begin{equation}\label{eq:start-box}
 .462<B<.463,\quad .309<\ell<.310,\quad 1.296<b<1.298,
 \qquad .99\le r\le1,\quad |\cos\theta|\le .4 .
\end{equation}
We use real Euclidean inner products, also when writing a rotation plane in complex notation.

\paragraph{Interpolation test.}
For all queried data prescribe $\Psi_i=\langle\sigma_i,X_i\rangle/2$ and include the zero datum at the minimizer $\star$. Write
\[
 4R_{ij}=\|X_j-X_i\|^2-\|\sigma_j-\sigma_i\|^2,\qquad
 T_{ij}=\Psi_j-\Psi_i-\tfrac12\langle\sigma_j+\sigma_i,X_j-X_i\rangle .
\]
It suffices to prove $4(R_{ij}-eT_{ij})\ge0$ for $e=\pm1$ and every pair. Indeed, setting $p_i=b(X_i-\sigma_i)$, $v_i=(X_i+\sigma_i)/2$ and $\psi_i=\langle p_i,v_i\rangle/2$ makes the two directed slacks in~\eqref{eq:ct-slack} equal to $b(R_{ij}\pm T_{ij})$. For bounded data the supremum construction in Appendix~\ref{app:qlower:static} interpolates the entire set, including countably many dates. It gives the stated values as well, since the shifted conjugate takes value $\psi_i$ at $p_i$. See also~\cite[Theorem~1.3]{azagra} for arbitrary-set convex interpolation.

Start with a wave of Appendix~\ref{app:common-wave}, with $m=m_r$ acting plane by plane. For $X_i=W_i$ and $\sigma_i=m W_i$ the two expressions are
\[
 4(R_{ij}-eT_{ij})=2r^{i+j}\int\mathcal L^e_{j-i,r}\dd\nu_q,\qquad
 4(R_{i\star}-eT_{i\star})=r^{2i}\int g_r\dd\nu_q .
\]
In particular both are nonnegative before changing the initial gradient. The bounds in~\eqref{eq:start-box} alone would not imply this feasibility.

\paragraph{The initial gradient.}
Set
\[
 u=(z+\ell)/b,\qquad Y^2=2.97,\qquad \lambda=\ell/b,\qquad
 t_{-1}=t_0=1,\qquad t_{j+1}=B(t_j-t_{j-1})\quad(j\ge0).
\]
Use the following positions and normalized gradients in one additional real dimension,
\[
 \begin{aligned}
 X_{-1}=X_0&=(W,Y), &\sigma_0&=(uW,\lambda Y),\\
 X_j&=(W_j,t_jY), &\sigma_j&=(m W_j,\lambda t_jY)\quad(j\ge1).
 \end{aligned}
\]
The value at date zero is computed from the new $\sigma_0$ by the same half-inner-product formula. There is no query at $-1$. The update holds because $a-B+bu=z$, $a-B/z+bm=z$ and $a+b\lambda=B$.

\paragraph{Loss on the rotation planes.}
All comparisons avoiding date zero follow by addition of the wave and a scalar quadratic. For $j\ge1$, consider $4(R_{j0}-eT_{j0})$ on the planes. Its change when $mW$ is replaced by $uW$ is exactly
\begin{equation}\label{eq:start-change}
 -\|uW\|^2+\|mW\|^2+2\langle(u-m)W,(m-e)W_j\rangle .
\end{equation}
For $j=\star$ use $W_j=0$. This follows by expanding $2T_{j0}=\langle\sigma_0,X_j\rangle-\langle\sigma_j,X_0\rangle$. Both directions are included by varying $e$.

Use $2|\langle v,w\rangle|\le(8/3)\|v\|^2+(3/8)\|w\|^2$ and $r^j\le1$. The loss in~\eqref{eq:start-change} is at most the weighted average of
\begin{align*}
 &|u|^2+\tfrac83|u-m|^2-|m|^2+\tfrac38|m-e|^2\\
 &\qquad=|u|^2+\tfrac83|u-m|^2+\tfrac35
        -\tfrac58\big[(\real m+3e/5)^2+(\imag m)^2\big].
\end{align*}
For $x=\cos\theta$ a direct expansion gives
\[
 b^2\big(|u|^2+\tfrac83|u-m|^2\big)
 =r^2+\ell^2+\tfrac83 B^2(1+r^{-2})+2(r\ell-\tfrac83 B^2/r)x .
\]
The coefficient of $x$ is negative throughout~\eqref{eq:start-box}. Hence
\begin{align*}
 |u|^2+\tfrac83|u-m|^2
 &\le\frac{1+.310^2+\tfrac83 .463^2(1+.99^{-2})
       +.8(\tfrac83 .463^2/.99-.99\cdot.309)}{1.296^2}<1.470,\\
 (\imag m)^2&\ge .84\,\frac{(.99-.463/.99)^2}{1.298^2}>.135 .
\end{align*}
The loss is therefore less than $1.470+.6-(5/8)\cdot.135<2$.

\paragraph{Gain on the scalar coordinate.}
The first five terms after $t_0$ are
\[
 0,\quad -B,\quad -B^2,\quad B^2(1-B),\quad B^3(2-B).
\]
The last two have absolute value below $.153$, and $2B<1$ propagates this absolute bound from them. Thus $t_j\le .153$ for every $j\ge1$. Since $0<\lambda<.24$, the scalar contribution to either directed comparison with date zero is
\[
 (1-\lambda^2)Y^2(1-t_j)^2
 \ge(1-.24^2)\,2.97\, (.847)^2=2.007976137552>2,
\]
also for $j=\star$ with $t_\star=0$. This exceeds the upper bound on the total loss on the rotation planes, so all comparisons hold. The interpolation test gives one global static objective.

Finally $\|X_0\|^2=3.97$, and the norm on the planes is $r^j$. For $j\ge1$ the plane components at $j$ and $j-1$ have combined squared norm $r^{2j}+r^{2j-2}\ge2r^{2j}$. This proves~\eqref{eq:rest-bound} for the resulting trajectory at every time, including $j=0$.

\clearpage
\subsection{Half-contraction and limiting cycles from rest}\label{app:rest-conclusion}
\begin{proof}[Proof of Corollary~\ref{cor:rest}]
For $P'\in\mathcal B_d$, the reserved coordinate in the proof of Theorem~\ref{th:radii} gives~\eqref{eq:rest-bound} with~\eqref{eq:wave-slow}. Taking roots gives $R^v_d(P')\ge r$ for both gains. Neither ratio is below $1/2$ at any integer time up to
\[
 \frac{\log(2/\sqrt{3.97})}{-\log r}\ \ge\ c_P D_d^5 .
\]
Conversely $A^s_{n,d}\le M_{n,d}(P')$ and $A^x_{n,d}\le\sqrt2 M_{n,d}(P')$. Taking upper root limits gives $R^v_d(P')\le R_d(P')$, and~\eqref{eq:box-block} gives $Q^v_d(P')\le N_d$ since $\sqrt2/3<1/2$. This proves the two orders. At $P$ itself one may extend the estimates to all $d\ge1$ by adjusting constants for the finitely many smaller dimensions, using $R_d(P)<1$.

For $P'\in\mathcal W_\delta$ apply Appendix~\ref{app:rest-lift} with $r=1$ and the denominator in the proof of Corollary~\ref{cor:cycles}. The dimension is at most $2(q-1)+1$. Both ratios stay above $1/2$. The roots of the scalar recurrence are conjugate with modulus $\sqrt B<1$, so $t_j\to0$. If the wave has period $K$, then
\[
 X_{nK+i}\longrightarrow (W_i,0)\qquad(0\le i<K).
\]
Passing to the limit in the update along each residue class, including both neighboring dates, gives the heavy-ball recurrence for these limit positions by continuity of the gradient of the same objective. This yields a nonconstant cycle, even though the start from rest need not lie on it. The low-dimensional conclusion of Corollary~\ref{cor:cycles} excludes every nonconvergent start from rest in the indicated smaller dimensions. This gives the matching lower bound for both requirements.
\end{proof}

\phantomsection\addcontentsline{toc}{section}{Use of generative AI}
\paragraph{Use of generative AI.}
GPT assisted with proof development, preparation and checking of computational certificates, literature searches, and manuscript drafting and revision. The author takes responsibility for the content.

\clearpage
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup\small\raggedright
\bibliographystyle{plain}
\bibliography{references}
\endgroup
\end{document}